\documentclass[10pt,letterpaper,onecolumn]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,top=1in,bottom=1in,left=1.1in,right=1.1in,headheight=14pt,headsep=15pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype}
\usepackage{booktabs,array,enumitem,graphicx,xcolor,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{fancyhdr}
\usepackage{titlesec}
\definecolor{ink}{HTML}{152D41}
\definecolor{sea}{HTML}{006560}
\definecolor{plum}{HTML}{80365A}
\definecolor{quiet}{HTML}{506177}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Ex Ante Fairness over EF1 and Pareto-Optimal Allocations},pdfauthor={},pdfsubject={Fair division of indivisible goods}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2ex plus .6ex minus .3ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.5ex plus .5ex minus .3ex}{.55ex}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newtheoremstyle{res}{6pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{res}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}{Claim}[section]
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}

\newcommand{\one}{\mathbf 1}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\eps}{\varepsilon}
\setlist{nosep,topsep=4pt,leftmargin=1.6em}
\usetikzlibrary{arrows.meta,calc,positioning}
\title{Ex Ante Fairness over EF1 and\\[3pt] Pareto-Optimal Allocations}
\author{}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
  \vspace*{.1in}
  {\fontsize{21}{25}\selectfont\bfseries\color{ink}\@title\par}
  \end{center}
  \medskip}
\makeatother
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Ex Ante Fairness over EF1 and Pareto-Optimal Allocations}{cover}
\maketitle
\begin{abstract}
For indivisible goods with nonnegative additive valuations, can a lottery eliminate envy in expectation if every outcome must be envy-free up to one good (EF1) and Pareto optimal (PO)? We answer this question of Freeman, Shah, and Vaish in the negative. For every $n\ge5$, a counterexample exists even when agents agree arbitrarily closely on the value of each good. Identical small goods allow exact compensation after a reassignment of sixteen other goods. Integral PO then leaves only four assignments of those goods when utilities are near a common level. Two can offset a deficit around a cycle. Each requires a utility gap that other envy comparisons make too costly in expectation. The impossibility persists under Transfer EF1. We also determine how much realized envy one must allow to retain ex ante envy-freeness and ex post PO. The value of one good in the envied bundle plus the agent's shortfall from her expected utility suffices. Neither coefficient can be reduced below one even if the other is an arbitrarily large fixed constant.

On the same counterexamples, one EF1 and PO allocation gives everyone strictly more than her proportional share. For three agents we prove that proportionality in expectation is always attainable over EF1 and PO allocations. Three outcomes suffice, each giving every agent at least $9/10$ of her maximin share (MMS) and at least two agents their full MMS. The support bound and the fraction $9/10$ are tight. A parity argument on the Pareto frontier also yields a preservation theorem for three agents. Any feasible vector of utility lower bounds up to the respective MMS values remains feasible under EF1 and PO.
\end{abstract}
\vspace{.05in}
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{3.2pt}\begingroup
  \bfseries\@dottedtocline{1}{0em}{1.85em}{#1}{#2}%
  \endgroup}
\makeatother
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{sec:intro}
Consider $n$ agents with equal claims to a set of indivisible goods. Partition the goods into $n$ bundles and assign them by a uniformly random cyclic shift. Each agent receives each bundle with probability $1/n$, so no one envies anyone else in expectation. A particular shift can leave one agent empty-handed while another receives several goods that the first agent values. It may also leave room for a mutually beneficial trade.

For nonnegative additive valuations, ex ante envy-freeness (EF) is compatible with either of two requirements on the realized allocation. One can make every outcome \emph{envy-free up to one good} (EF1), so that any envy disappears upon removing a single good from the envied bundle \citep{FSV20,Aziz20,AFSV24}. Alternatively, one can make every outcome \emph{Pareto optimal} (PO) by rounding an equal-income market equilibrium \citep{AFSV24}. The two ex post requirements are also compatible. Maximizing Nash welfare, with the usual convention for zero utilities, yields both \citep{CKMPSW19}.

\citet[Section~8 of the full version]{FSV20} ask whether a lottery over EF1 and PO allocations can always be envy-free in expectation. They also ask whether one can at least guarantee each agent her proportional share, a $1/n$ fraction of her value for all the goods, in expectation (ex ante PROP). Both questions restrict the lottery to the same set of \emph{eligible} allocations, those that are EF1 and PO. In testing PO we allow all complete reallocations of whole goods, including those that violate EF1. We answer the first question in the negative for general populations and the second in the affirmative for three agents.

\subsection{Main results}
When agents have identical valuations, it suffices to start with any EF1 allocation and rotate its bundles as above. Every rotation remains EF1, and every allocation is PO because total welfare is fixed. In fact, agreement on the ranking of all bundles suffices (Appendix~\ref{app:fpo}). Agreement to arbitrary precision on the value of each good, however, does not suffice.

\begin{theorem}[Ex ante envy-freeness can fail]\label{th:main}
For every integer $n\ge5$ and every $\eps>0$, there is an instance of $n$ agents with strictly positive integer additive values satisfying
\begin{equation}\label{eq:ratio}
 \max_i v_i(g)\le(1+\eps)\min_i v_i(g)\qquad\text{for every good }g
\end{equation}
for which no lottery over EF1 and PO allocations is ex ante EF.
\end{theorem}

On these same instances, a single eligible allocation gives every agent strictly more than her proportional share (Proposition~\ref{th:separation}). An agent may value her own bundle above the average and still envy a particular rival. Our second theorem guarantees this average comparison for every three-agent instance.

\begin{theorem}[Ex ante proportionality for three agents]\label{th:three-prop}
For three agents with arbitrary nonnegative additive valuations, there exists an ex ante proportional lottery over EF1 and globally Pareto-optimal allocations. One can use at most three outcomes, each giving every agent at least $9/10$ of her maximin share and at least two agents their full maximin shares. Both the support bound and the uniform fraction $9/10$ are tight.
\end{theorem}

An agent's \emph{maximin share} (MMS) is the most she can guarantee herself by partitioning the goods into $n$ bundles and choosing last. For two agents, ex ante EF and PROP coincide because the two bundles exhaust the goods. The EF question remains open for three and four agents and the PROP question for four or more.

\lead{Why randomization can fail}
Imagine giving each of three agents the bundle of her successor on a cycle. If the exchange increases welfare in every draw, their three expected envy comparisons cannot all hold. Yet a few draws with the opposite sign could eliminate the deficit. We use identical small goods to control which exchanges Pareto optimality allows. Because these goods cancel on the cycle, we can vary utilities without changing the cycle sum. Near a reference utility, PO leaves just four assignments of the other goods. The two with the opposite sign require different agents to be unusually rich or unusually poor. A fifth agent's comparison and one proportional share bound the frequencies of those assignments. Combining the three comparisons gives a strict inequality that also covers draws far from the reference utility (Section~\ref{sec:negative}).

\pagebreak[3]
\lead{The sharp bound on realized envy}
Keep ex ante EF and ex post PO. Once an agent removes her favorite good from the envied bundle, how much envy can remain? The proof of \citet[Theorem~7]{AFSV24} bounds it by her shortfall from expected utility. Write $d_{ij}$ for the value of that good to $i$ and $D_i$ for the positive part of her shortfall. For fixed finite $C,\beta\ge0$, every instance admits an ex ante EF lottery $\mu$ over PO allocations satisfying
\begin{equation}\label{eq:intro-sharp}
 v_i(A_j)-v_i(A_i)\le C d_{ij}+\beta D_i\qquad(i\ne j,\ A\in\operatorname{supp}\mu)
\end{equation}
if and only if $C\ge1$ and $\beta\ge1$ (Theorem~\ref{th:boundary}). The rounding permits a smaller shortfall coefficient on each fixed instance. Using the same sixteen original goods as in Section~\ref{sec:negative}, we show that no uniform reduction is possible, even with complete freedom to change the lottery. Corollary~\ref{cor:concave} extends this conclusion to concave allowances.

\lead{The cost of proportionality}
For three agents, imposing EF1 and PO preserves every feasible vector of utility guarantees up to the agents' respective MMS values (Theorem~\ref{th:preservation}). In particular, the optimal deterministic MMS fraction remains $39/40$ (Corollary~\ref{cor:det}), using the computer-assisted existence bound of \citet{LZH26} and the upper bound of \citet{FST21}. Requiring proportionality in expectation lowers this fraction to $9/10$. Even if we drop both ex post requirements, no larger fraction can be guaranteed in every draw (Proposition~\ref{prop:upper}).

For the preservation result, start from an allocation meeting the prescribed bounds up to MMS. A Pareto improvement preserves these bounds but can destroy EF1. Transferring a good to eliminate envy may then push its owner below her bound. Suppose every PO allocation meeting the bounds violates EF1. The envious agent may vary across allocations. A parity argument on the Pareto frontier and exchanges between allocations identify one such agent who already maximizes her utility subject to the bounds. We can improve her bundle while leaving an entire part of another agent's MMS partition intact. The other two agents can then both receive full MMS, contradicting maximality.

To attain proportionality we designate each agent in turn to receive full MMS. An agent who receives her MMS in one role needs an average of half the remaining value in the other two roles. This target can exceed her MMS. If the three targets are infeasible even without EF1 or PO, the two remaining agents must agree on the unique acceptable part of the designated agent's MMS partition. Otherwise they could choose distinct parts and leave the third for her. Their agreement persists when we set aside a rejected part and repartition the rest. Two such cuts give complementary utility bounds. The frontier argument in Sections~\ref{sec:three-prop} and~\ref{sec:feasibility} implements these bounds in eligible allocations. Section~\ref{sec:pair-proof} constructs the pairs, proves the matching upper bound, and combines the six positions into a lottery of support at most three.
\subsection{Related work}\label{sec:related}
The two questions of \citet{FSV20} also appear in \citet[Section~6]{AFSV24} and \citet[p.~7]{ABLMSTW26}. For two agents, \citet[Theorems~4--5]{AFSV24} show that EF1 and PO can conflict with stochastic dominance envy-freeness, a strengthening of ex ante EF. They also show that testing PO against fractional reallocations (fPO) can preclude even ex ante PROP under EF1. Under integral PO, \citet[Theorems~4--5]{Aziz26} obtains ex ante EF for two agents even with EFX, which requires envy to vanish after deletion of \emph{any} positively valued good. The three-agent counterexample in the same paper requires EFX. \citet[pp.~5, 9]{Shah26} identifies as open the question of whether ex ante EF can coexist with ex post EF1 and integral PO for three or more agents. Theorem~\ref{th:main} gives a negative answer for every $n\ge5$, even when the envious agent can choose which good to delete.

In the one-to-one assignment model, \citet[Theorem~1]{Ireland26} constructs a matrix for 19 agents that is envy-free under stochastic dominance, yet in every decomposition some agent envies another with probability at least $68/135>1/2$. Ireland uses the prescribed marginals to bound a weighted sum of envy probabilities. We derive a weighted inequality for differences in bundle values that holds for every EF1 and PO allocation in our instance, leaving the marginals unrestricted.

To keep ex ante EF and efficiency, \citet[Theorems~7--8]{AFSV24} round a fractional market equilibrium and allow both a deletion from the envied bundle and an addition to the envious agent's bundle. Their proof of Theorem~7 gives \eqref{eq:intro-sharp} with $C=\beta=1$. We show that both coefficients are necessary even when the lottery can use any integrally PO outcome and is evaluated against its own expectations.

For ex ante PROP, \citet[Corollary~9]{BEF22} guarantee half the truncated proportional share in every outcome together with PO. \citet[Theorem~1.1]{BF26} obtain the three-agent MMS guarantees of Theorem~\ref{th:three-prop} with ex ante PROP and epistemic EFX. Under epistemic EFX, each agent may certify her bundle using a different repartition of the remaining goods. We retain their averaging over roles but require EF1 for the bundles actually assigned and global PO. Simply taking Pareto improvements can destroy EF1 even starting from EFX \citep[Appendix~B]{Aziz26}. Our upper bound of $9/10$ adapts the bundle argument of \citet[Lemmas~1--2]{BFtruth} to a single valuation profile.

Table~\ref{tab:landscape} compares the main guarantees. Appendix~\ref{app:landscape} covers other valuation domains and relaxations of EF1.
\clearpage
\section{Model and preliminaries}\label{sec:model}
Let $n\ge1$ and let $N=\{1,\ldots,n\}$ be a set of agents with equal entitlements and $M$ a set of $m$ indivisible goods. Agent $i$ has a nonnegative additive valuation $v_i(S)=\sum_{g\in S}v_i(g)$ for $S\subseteq M$. There are no payments.

An allocation $A=(A_1,\ldots,A_n)$ partitions $M$ into labeled, possibly empty bundles. A fractional allocation $x$ satisfies $x_{ig}\ge0$ and $\sum_i x_{ig}=1$ for every good $g$. A lottery $\mu$ is a probability distribution on complete integral allocations. Its marginals $x_{ig}=\Pr_{A\sim\mu}[g\in A_i]$ form a fractional allocation, with $v_i(x_j)=\sum_g x_{jg}v_i(g)=\E_\mu v_i(A_j)$. Write
\[
 u_i(A)=v_i(A_i),\qquad U_i=\E_{A\sim\mu}u_i(A),\qquad T_i=v_i(M)/n.
\]

\subsection{Fairness and efficiency}
We follow \citet[Sections~2 and~5]{AFSV24} and \citet[Section~3]{Aziz26}.

\begin{definition}[Envy-freeness and proportionality]\label{def:ef}
An allocation is \emph{envy-free} (EF) if $u_i(A)\ge v_i(A_j)$ for all $i,j$, and \emph{proportional} (PROP) if $u_i(A)\ge T_i$ for all $i$. Both definitions extend to fractional allocations.
\end{definition}

\begin{definition}[Ex ante and ex post guarantees]\label{def:lottery}
A lottery is \emph{ex ante} EF or PROP if its marginal allocation is EF or PROP, respectively. Thus ex ante EF requires $U_i\ge\E v_i(A_j)$ for all $i,j$, and ex ante PROP requires $U_i\ge T_i$ for all $i$. A property holds \emph{ex post} if it holds at every allocation in the support.
\end{definition}

\begin{definition}[Pareto optimality]\label{def:po}
An allocation $B$ dominates $A$ if it gives every agent weakly higher utility and some agent strictly higher utility. An integral allocation is \emph{Pareto optimal} (PO) if no integral allocation dominates it, and \emph{fractionally Pareto optimal} (fPO) if no fractional allocation dominates it.
\end{definition}
In particular, fPO implies PO. A dominating allocation may violate EF1 and need not belong to the support.

\begin{definition}[One-good relaxations of EF]\label{def:onegood}
Write $d_{ij}(A)=\max_{g\in A_j}v_i(g)$ and $d_i^{\rm out}(A)=\max_{g\notin A_i}v_i(g)$, with empty maxima equal to zero. Each requirement bounds $v_i(A_j)-u_i(A)$ for every $i\ne j$ by the quantity in the last column.
\begin{center}
\begin{tabular*}{.975\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Requirement & Hypothetical change for the comparison & Envy bound\\
\midrule
EF1 & Delete one good from $A_j$ & $d_{ij}$\\
Transfer EF1 & Transfer one good from $A_j$ to $A_i$ & $2d_{ij}$\\
$\mathrm{EF}_1^1$ & Delete from $A_j$ and add to $A_i$ & $d_{ij}+d_i^{\rm out}$\\
\bottomrule
\end{tabular*}
\end{center}
\end{definition}
For $A_j\ne\varnothing$ the indicated change must eliminate $i$'s envy of $j$ for some choice of goods, which may depend on the pair. Under $\mathrm{EF}_1^1$ the added good may be the deleted good or any other good outside $A_i$, including one held by a third agent \citep{BK19,AFSV24}. Transfer EF1 is $\mathrm{WEF}(1,1)$ at equal entitlements \citep[Definition~1]{HSV24}. Since $d_{ij}\le d_i^{\rm out}$ for $i\ne j$, EF1 implies Transfer EF1, which implies $\mathrm{EF}_1^1$. PROP1 requires $u_i(A)+d_i^{\rm out}(A)\ge T_i$ for each $i$.

\begin{definition}[Maximin share]\label{def:mms}
Agent $i$'s maximin share is $\mu_i=\max_{(P_1,\ldots,P_n)}\min_h v_i(P_h)$ over all partitions of $M$ into $n$ possibly empty parts. An allocation is $\gamma$-MMS if $u_i(A)\ge\gamma\mu_i$ for all $i$. An agent receives full MMS if she receives at least $\mu_i$.
\end{definition}

\begin{example}[Integral and fractional improvements]\label{ex:twogood}
Two agents value two goods at $(1,1-2\eps)$ and $(1,1-\eps)$, respectively, where $0<\eps<1/2$. Both ways of giving one good to each agent satisfy EF1 and PO. Indeed, exchanging the goods hurts the holder of the first good, and giving both to one agent hurts the other. Mixing the two splits uniformly gives ex ante EF.

Suppose agent~2 receives the first good. Trading the second good for a $1-\eps$ fraction of the first raises agent~1's utility from $1-2\eps$ to $1-\eps$ and leaves agent~2 indifferent. The other split maximizes total welfare even among fractional allocations. Since EF1 requires a split, this is the only EF1 and fPO outcome. It leaves agent~2 below her proportional share \citep[cf.][Theorem~5]{AFSV24}.
\end{example}

\newpage
\subsection{Pairwise comparisons and their row averages}\label{sec:tests}
For $C\ge0$, let $\F_C$ consist of all PO allocations satisfying
\begin{equation}\label{eq:Cd}
 \Delta_{ij}(A)\coloneqq u_i(A)-v_i(A_j)\ge -C d_{ij}(A) \qquad(i,j\in N).
\end{equation}
Thus $\F=\F_1$ imposes EF1 and PO, and $\F_2$ imposes Transfer EF1 and PO. Since $A$ partitions $M$,
\begin{equation}\label{eq:row}
 \frac1n\sum_{j=1}^n\Delta_{ij}(A)=u_i(A)-T_i.
\end{equation}
Ex ante EF requires every entry of $\E\Delta$ to be nonnegative. Ex ante PROP requires only nonnegative row averages. For two agents these tests agree. For three agents the two off-diagonal entries can offset one another.

We will use the same elementary fact in two directions. To disprove existence, one list of nonnegative weights must work against every permitted outcome. To prove existence, a different outcome may be chosen for each list of weights. Finally, when we already have a lottery, the dimension gives a support bound.

\begin{claim}[Expected lower bounds and support]\label{cl:support}
Let $\mathcal A$ be a nonempty finite family of outcomes with payoffs $y(A)\in\R^d$, where $d\ge1$, and fix $b\in\R^d$. A lottery with $\E y\ge b$ exists if and only if for each $\lambda\in\R_{\ge0}^d$ some $A\in\mathcal A$ satisfies $\lambda\cdot y(A)\ge\lambda\cdot b$. Any such lottery can be reduced to at most $d$ of its own outcomes without decreasing any expected payoff.
\end{claim}
\begin{proof}
Necessity follows by averaging. If the convex hull of the payoffs misses $b+\R^d_{\ge0}$, strict separation gives $\max_A\lambda\cdot y(A)<\inf_{z\ge b}\lambda\cdot z$. The convex hull is compact and the upper orthant is closed and convex. A finite infimum requires $\lambda\ge0$ and then equals $\lambda\cdot b$, proving sufficiency.

For a lottery on $r>d$ outcomes, vary the probabilities along a nonzero direction preserving their sum and the first $d-1$ expected payoffs. These are $d$ homogeneous equations in $r>d$ unknowns. Choose the sign of a nonzero solution $h$ so that the last expectation does not decrease. Since $\sum_A h_A=0$, both signs occur in $h$. For the current positive probabilities $p_A$ move to $p+\theta h$ with $\theta=\min_{h_A<0}p_A/(-h_A)$. This preserves feasibility and removes at least one outcome. Repeat until at most $d$ remain.
\end{proof}

Apply the claim to the entries of $\Delta$ on a nonempty $\F_C$ \citep[see also][]{ALMS26,PV26,BEF22}. No lottery over $\F_C$ is ex ante EF if and only if some weights $\lambda_{ij}\ge0$ satisfy
\begin{equation}\label{eq:test}
 \Psi(A)=\sum_{i\ne j}\lambda_{ij}\Delta_{ij}(A)<0 \qquad\text{for every }A\in\F_C.
\end{equation}
For ex ante PROP it suffices to test weights that are constant within each row. Indeed, $\lambda_{ij}=\lambda_i/n$ gives $\Psi(A)=\sum_i\lambda_i(u_i(A)-T_i)$ by \eqref{eq:row}. In particular, if one eligible allocation gives everyone strictly more than $T_i$, any separator for $\F$ must weight two rivals of some agent differently.

We first construct a strict weighted comparison. In the three-agent argument we will instead apply the support bound to the utility vector after constructing a lottery.
\begin{table}[!p]
\centering
\caption{Existence and sharp bounds for additive goods with equal entitlements. A dash means no requirement.}
\label{tab:landscape}
\fontsize{8.65}{10.15}\selectfont
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllccl@{}}
\toprule
Domain & Ex ante & \multicolumn{2}{c}{Ex post} & Always? & Reference\\
\cmidrule(lr){3-4}
 & fairness & Fairness & Efficiency & &\\
\midrule
General & EF & EF1 & --- & Yes & \citep{FSV20,Aziz20,AFSV24}\\
General & --- & EF1 & PO & Yes & \citep[Thm.~3.2]{CKMPSW19}\\
General & EF & --- & PO & Yes & \citep[Prop.~1, Thm.~8]{AFSV24}\\
General & SD-EF & EF1 & PO & No & \citep[Thm.~4]{AFSV24}\\
General & EF & EF1 & fPO & No & \citep[Thm.~5]{AFSV24}\\
General & EF & EFX & PO & No & \citep[Thm.~5]{Aziz26}\\
\textbf{$\boldsymbol{n\ge5}$} & \textbf{EF} & \textbf{EF1} & \textbf{PO} & \textbf{No} & \textbf{Theorem~\ref{th:main}}\\
Two agents & EF & EFX & PO & Yes & \citep[Thm.~4]{Aziz26}\\
Common bivalued & EF & EFX & fPO & Yes & \citep[Thm.~5.1]{Bu24}\\
Lexicographic & SD-EF & EF1 & PO & Yes & \citep[Prop.~4]{Kavitha25}\\
\midrule
$n\ge4$ & PROP & EF1 & PO & Open & \citep[Sec.~6]{AFSV24}\\
Three agents & PROP & EEFX, $9/10$-MMS & --- & Yes & \citep[Thm.~1.1]{BF26}\\
\textbf{Three agents} & \textbf{PROP} & \textbf{EF1, $\boldsymbol{9/10}$-MMS} & \textbf{PO} & \textbf{Yes} & \textbf{Theorem~\ref{th:three-prop}}\\
\midrule
General & SD-EF & Transfer EF1 & --- & Yes & \citep[Thm.~2]{HSV24}\\
General & Group fair & Transfer EF1 & --- & No & \citep[Prop.~7]{HSV24}\\
$n\ge5$ & EF & Transfer EF1 & PO & No & Theorem~\ref{th:five}\\
General & EF & $C d_{ij}$, $C\ge1$ & PO & No & Theorem~\ref{th:fixed}\\
General & EF & $\mathrm{EF}_1^1$, PROP1 & fPO & Yes & \citep[Thms.~7--8]{AFSV24}\\
General & EF & $d_{ij}+\beta d_i^{\rm out}$, $0\le\beta<1$ & fPO & No & Adapted from \citep[Thm.~5]{AFSV24}$^\dagger$\\
General & EF & $d_{ij}+\beta d_i^{\rm out}$, $0\le\beta<1$ & PO & Open & Section~\ref{sec:discussion}\\
General & EF & $d_{ij}+D_i$ bound & fPO & Yes & \citep[Proof of Thm.~7]{AFSV24}\\
\midrule
$n\ge3$ & PROP & $\gamma$-MMS, $\gamma>9/10$ & --- & No & Proposition~\ref{prop:upper}\\
Three agents & --- & EF1, $39/40$-MMS & PO & Yes & Corollary~\ref{cor:det}\\
\midrule
\multicolumn{6}{@{}l}{\textbf{Sharp bounds on realized envy under ex ante EF and ex post PO}}\\
\end{tabular*}\par
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Upper bound on $v_i(A_j)-u_i(A)$ & Exists on every instance iff & Reference\\
\midrule
$C d_{ij}+\beta D_i$ & $\boldsymbol{C\ge 1}$ \textbf{and} $\boldsymbol{\beta\ge 1}$ & \textbf{Theorem~\ref{th:boundary}}\\
$C d_{ij}+\beta\min\{D_i,d_i^{\rm out}\}$ & $\boldsymbol{C\ge1}$ \textbf{and} $\boldsymbol{\beta\ge1}$ & Section~\ref{app:concave}\\
$f(d_{ij},D_i)$, continuous concave $f\ge0$ & $f(d,h)\ge d+h$ for all $d,h\ge0$ & Corollary~\ref{cor:concave}\\
\bottomrule
\end{tabular*}\par
\smallskip
\begin{minipage}{\linewidth}\footnotesize
\emph{Strict ex ante PROP.} On the counterexamples of Theorem~\ref{th:main}, a single EF1 and PO allocation suffices (Proposition~\ref{th:separation}). The two-good example in Section~\ref{sec:prop} requires a lottery. In Theorem~\ref{th:three-prop}, at least two agents receive full MMS per outcome. See Appendix~\ref{app:landscape} for terminology.\par\smallskip
In the upper panel, for rows with $C$ or $\beta$, \emph{Always?} asks whether a single finite choice in the stated range works for all instances. Throughout, $C,\beta\ge0$, $d_{ij}=\max_{g\in A_j}v_i(g)$, $d_i^{\rm out}=\max_{g\notin A_i}v_i(g)$ and $D_i=[\mathbb E u_i-u_i(A)]_+$. All three bounds hold under fPO and are necessary even under integral PO. For expected positive envy see Appendix~\ref{sec:expected-positive-envy}.
\par\smallskip
$^\dagger$The bound $d_{ij}+\beta d_i^{\rm out}$ gives $\mathrm{EF}_1^1$ at $\beta=1$. For $\beta<1$ use Example~\ref{ex:twogood} with $0<2\eps<1-\beta$. Ex ante EF forces agent~2 to receive good~1 sometimes. Under fPO she must then get both goods, since agent~1 could otherwise trade good~2 for a fraction $1-\eps$ of good~1. Agent~1's residual envy is $1-2\eps>\beta d_1^{\rm out}=\beta$. Under integral PO the uniform lottery over the two split allocations is ex ante EF and ex post EF1.
\end{minipage}
\par\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
\multicolumn{3}{@{}l}{\textbf{Further results} for allocations of indivisible goods}\\
\midrule
Transfer EF1 & With ex ante EF and PO, can fail for every $n\ge5$ even with & Theorem~\ref{th:five}\\
& arbitrarily close values and a strict PROP, EF1, PO allocation. &\\
Deletions & Ex ante EF with PO can require $\Omega(m)$ deletions for each $n\ge5$. & Corollary~\ref{cor:deletions}\\
Three agents & EF1 and PO preserve all feasible MMS fractions. & Theorem~\ref{th:preservation}\\
& If deterministic PROP is feasible, two EF1 and PO outcomes suffice & Corollary~\ref{cor:prop-mms}\\
& for ex ante PROP with full MMS for everyone in each draw. &\\
Small components & Ex ante PROP with EF1 and PO if each component of the & Corollary~\ref{cor:prop-components-three}\\
& shared-goods graph has at most three agents. &\\
Fractional PO & Sharp additive loss and non-fPO probability of $(n-1)/n$. & Theorem~\ref{th:fpo-gap}\\
\bottomrule
\end{tabular*}\par
\smallskip
\begin{minipage}{\linewidth}\footnotesize
In the graph of Appendix~\ref{sec:prop-components}, two agents are adjacent if they both assign positive value to at least two of the same goods. The additive loss under fPO is measured in units of each agent's most valuable good. The probability bound concerns a common ranking of all bundles.
\end{minipage}
\end{table}
\clearpage
\section{A counterexample to ex ante envy-freeness}\label{sec:negative}

An allocation is \emph{EF up to $r$ goods} if, for every ordered pair of agents, one can eliminate envy by deleting at most $r$ goods from the envied bundle. The deleted goods may depend on the pair.

\begin{theorem}\label{th:five}
For every $n\ge5$, every integer $r\ge1$ and every $\eps>0$, there is an instance with strictly positive integer additive values satisfying \eqref{eq:ratio} on which no lottery supported on PO allocations, each satisfying EF up to $r$ goods or Transfer EF1, is ex ante EF.
\end{theorem}
The relaxation may vary across draws. Taking $r=1$ and requiring EF1 in every draw gives Theorem~\ref{th:main}.

\subsection{The idea of the construction}\label{sec:five-cycle}

In Example~\ref{ex:twogood}, allowing integral PO in place of fPO restores a second split. Each split leaves someone envious, yet mixing them equally eliminates envy in expectation. To rule out \emph{every} choice of probabilities, we seek a single nonnegative combination of pairwise comparisons that is negative in every permitted draw (Claim~\ref{cl:support}).

Start with the cycle
\[
 L=\Delta_{12}+\Delta_{23}+\Delta_{31}.
\]
A small good worth $\delta$ to everyone contributes $+\delta$ to $\Delta_{23}$ and $-\delta$ to $\Delta_{12}$ when held by~2. Its contribution to $L$ is zero wherever it goes. We can therefore redistribute small goods to compensate agents for changes in the allocation of the other goods, called \emph{originals}, without changing the cycle sum for a given assignment of originals.

This freedom also restricts what PO permits. Suppose a reassignment of originals raises welfare and each new bundle fits within its recipient's current utility. We will choose a common unit of value so that whole small goods suffice to restore every agent's utility, with some left over. PO then requires a welfare maximum subject to these utility bounds. When all utilities are near a reference level $t$, a fourth agent $a$ will have to choose between two groups of originals. Each choice leaves just two candidates for the assignment of the remaining originals.

Two of the four assignments have $L>0$. The aim is to limit their probabilities so that they cannot offset the negative cycle in the other two. One requires unusually high utility at~2 and the other unusually low utility at~1. A fifth agent $o$, the \emph{observer}, connects these deviations. We will force her to hold only small goods, so that her utility can barely exceed the lowest utility. She then envies~2 in the first case. In the second, her own utility falls with agent~1's. If we also reduce agent~2's share of the small goods to prevent envy, we risk pushing~2 below her proportional share.

We give the instance, derive the four assignments from PO, and prove the observer bound for \emph{all} draws. We then combine the cycle, the observer's comparison with~2 and agent~2's proportional surplus. The same weights must also work far from $t$, where the four assignments need not exhaust the possibilities.

\subsection{The counterexample}\label{sec:five-instance}\label{app:five-data}

Fix $n,r,\eps$ as in the theorem. Use agents $1,2,3,a,o$ and $n-5$ further agents. Choose an integer $T\ge700{,}000$. Set the two thresholds at $t+T$ for agent~2 and $t-A_*$ for agent~1, where $A_*=59T$. Section~\ref{sec:five-design} derives the factor $59$ from the change in $L$. Put
\[
 D=6000,\qquad Q=A_*+T-3254,\qquad R=Q+D,\qquad B=4Q+15D+3544 .
\]
Choose $t$ last, a sufficiently large integer multiple of $1000$. We require $t\ge10^{10}nQ$, the value ratio \eqref{eq:ratio}, and
\begin{equation}\label{eq:far-scale}
 \eta t>9Q+(n-1)(6T+20{,}000)Q,\qquad \eta=1/2000 .
\end{equation}
For $T=700{,}000$ the lower bound on $t$ already implies \eqref{eq:far-scale}. We keep $T$ free for Section~\ref{sec:necessity}.

\lead{Values}
Let $G$ consist of the sixteen originals in Table~\ref{tab:five-values}. Copies are distinct goods with the same values. Write bundles by juxtaposition and let $B_0$ consist of all eight copies of $b$. For each $q\in G$ set $p(q)=t\sigma(q)+e(q)$ and
\[
 v_i(q)=p(q)+1+r_i(q)\quad(i\ne o),\qquad
 v_o(q)=p(q)-
 \begin{cases}
 9Q & q\text{ of type }g,Y,z,x,f,\\
 61 & q\text{ of type }b,\\
 0 & q\text{ of type }s,h .
 \end{cases}
\]
Unlisted bonuses are zero. Sizes, bases, offsets and bonuses extend additively. The discount $9Q$ on the six \emph{large originals} makes it profitable to move even one of them away from $o$ despite losses on other goods. The discount $61$ on $b$ allows its buyer to offer $s$ in partial exchange (Lemma~\ref{lem:five-ob}).

\begin{table}[!ht]
\centering\small
\caption{The complete data for the originals. The offsets determine which bundles of size exactly one fit. The bonuses determine the welfare ordering of feasible assignments.}\label{tab:five-values}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
\toprule
Type & $g$ & $x$ & $s$ & $z$ & $Y$ & $h$ & $f$ & $b$\\
\midrule
Copies & $2$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$ & $8$\\
Size $\sigma$ & $.521$ & $.384$ & $.095$ & $.401$ & $.439$ & $.040$ & $.178$ & $.120$\\
Offset $e$ & $0$ & $-A_*-206$ & $0$ & $0$ & $-193$ & $T-3394$ & $0$ & $0$\\
\midrule
$r_1$ & $200$ & $2$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$\\
$r_2$ & $2000$ & $0$ & $0$ & $1399$ & $1399$ & $185$ & $0$ & $400$\\
$r_3$ & $R$ & $Q-2$ & $60$ & $Q$ & $125$ & $60$ & $0$ & $0$\\
$r_a$ & $0$ & $Q+2D$ & $0$ & $Q+2D$ & $Q+3D$ & $D+125$ & $Q+10D$ & $0$\\
\bottomrule
\end{tabular*}
\end{table}

\lead{The remaining goods}
Give each small good value $\delta=1/(nr)$ to everyone. We set the supply so that the baseline assignment $R_0$ in Table~\ref{tab:five} has total utility $nt$. Its originals contribute $p(G)+B$, as verified below. Thus we take $k$ small goods with
\[
 k\delta=nt-p(G)-B,\qquad p(G)=3.539t-A_*+T-3793 .
\]
Since $3.539<n$ and all bases are integers, $k$ is a positive integer for sufficiently large $t$. Each original has positive leading coefficient $\sigma(q)$ common to all agents. For fixed $T$ the differences in their values are independent of $t$. Increasing $t$ thus ensures strict positivity and \eqref{eq:ratio} on every good. We work in these units until the end of the proof.

\lead{Accounting for the common values}
Write $S_i=A_i\cap G$ and $a_i=v_i-p$ on $G$. Since every original is allocated once and every small good contributes $\delta$, we have
\begin{equation}\label{eq:five-base}
 \sum_i u_i=nt+W(S),\qquad W(S)=\sum_i a_i(S_i)-B,\qquad
 T_i=t+\frac{a_i(G)-B}{n}.
\end{equation}
Redistributing small goods changes neither $W$ nor $L$. For $1,2,3,a,o$ and each extra agent, respectively, the increments $a_i(G)$ are
\[
 419,\quad10199,\quad4Q+2D+259,\quad4Q+18D+141,\quad-54Q-488,\quad16.
\]
In $R_0$, agents~3 and $a$ each earn two bonuses of order $Q$, on $gz$ and $fY$ respectively. Agent~2's bonuses are independent of $Q$. This accounts for the four copies of $Q$ in the gap
\begin{equation}\label{eq:five-share}
 n(t-T_2)=B-10199=4(A_*+T)+70329.
\end{equation}

We record bounds that also apply to allocations far from $t$. The nonobserver bonuses sum to $8Q+20D+10{,}954$, and the common unit increment is counted at most sixteen times. Even adding $8\cdot61$ leaves this total below $9Q$. The observer discounts at most $54Q+488$. In $L$ the bases and common increments cancel, so $|L|$ is at most $r_1(G)+r_2(G)+r_3(G)=4Q+2D+10829$. Consequently
\begin{equation}\label{eq:five-bounds}
 -60Q-B\le W<9Q,\qquad |L|<5Q,\qquad |a_i(S)|<60Q\quad(S\subseteq G).
\end{equation}
The total absolute offset is below $2Q$. With $\xi=.0001$, the choice of $t$ gives
\begin{equation}\label{eq:five-err}
 \left|v_i(S)/t-\sigma(S)\right|<\xi,\qquad |W|/t<\xi,\qquad
 \left|k\delta/t-(n-3.539)\right|<\xi .
\end{equation}
We call a draw \emph{regular} when every $u_i$ lies in $I=[(1-\eta)t,(1+\eta)t]$. As sizes are multiples of $.001$ and $\eta+\xi<.001$, every bundle of size below one fits every utility in $I$, and no bundle of size above one fits any of them.

\lead{Reading the sizes}
Start with all eight copies of $b$. Taking $g$ displaces five, since $g$ leaves room for three and misses a fourth by $.001$. Taking $z$ or $Y$ alone displaces four. Taking $g$ together with either one displaces eight, saving one copy relative to the separate counts. We set the bonuses so that either single exchange is prohibitively costly, while the joint exchange falls short by just one unit of welfare. Appendix~\ref{app:five} derives the sizes.

\subsection{From global Pareto optimality to four assignments}\label{sec:five-proof}\label{sec:five-afford}

Why can a negative cycle survive PO? Giving each cycle agent her successor's originals and keeping all small goods in place raises welfare by $-L$ when $L<0$. Yet the gain may be impossible to share. If welfare rises by three and one recipient's new originals alone put her five above her old utility, the others together lose at least two even if she gives up all her small goods.

\begin{claim}[Utility capacities]\label{cl:five-cap}
Suppose all small goods have common value $\delta>0$ and every value for an original is a multiple of $\delta$. At any PO allocation $A$, the originals maximize welfare among partitions $S'$ of the originals satisfying
\[
 v_i(S'_i)\le u_i(A)\qquad\text{for every }i .
\]
\end{claim}
\begin{proof}
Fix $A$. For a new partition $S'$ write $g=\sum_i(v_i(S'_i)-v_i(S_i))$ for the gain and $e=\sum_i[v_i(S'_i)-u_i]_+$ for the part already committed to recipients above their old utilities. By additivity,
\begin{equation}\label{eq:five-comp}
 k\delta-\sum_i\pos{u_i-v_i(S'_i)}=g-e .
\end{equation}
Each shortfall is a multiple of $\delta$. Thus $S'$ admits a dominating completion exactly when $g>0$ and $g\ge e$. The first condition is necessary for a strict improvement and the second for covering all shortfalls. Conversely, cover them exactly. If $g>e$, give the remaining goods to any agent. If $g=e>0$, someone already gains strictly on the originals. When all bundles fit, $e=0$, so any welfare gain contradicts PO.
\end{proof}

The claim gives a necessary condition for global integral PO. A dominating allocation may violate the fairness requirements or exceed an old capacity. To rule one out, we can instead apply a welfare bound at its \emph{new} utilities, which always accommodate its originals.

\lead{How the four candidates arise}
In Table~\ref{tab:five}, agents~1 and~3 each hold a $g$, and~2 holds $B_0$. What accompanies $f$ at $a$ determines which good can move. With $fYh$, agent~1 can lose $s$ from $gxs$. With $fxz$, agent~3 can pass $h$ from $gYh$ to~2. Each row has at most one bundle of size one. We will prove that no other assignment can maximize welfare near $t$.

Common offsets let us set the two thresholds. They affect whether a bundle fits but cancel from welfare differences and cycle sums. Since $\sigma(gxs)=\sigma(gYh)=\sigma(B_0h)=1$, Table~\ref{tab:five-values} gives
\begin{equation}\label{eq:five-equal}
 \begin{aligned}
 v_1(gxs)&=t-A_*,\\
 v_3(gxs)&=v_3(gYh)=t+T+R-3399,\\
 v_2(gYh)&=v_2(B_0h)=t+T .
 \end{aligned}
\end{equation}
The increments on $gxs$ at~1 and $B_0h$ at~2 are $206$ and $3394$. Their offsets set the two desired gaps. Replacing $B_0$ by $gY$ at~2 adds $193$ in increments, exactly canceled by the offset of $Y$. The two values at~3 differ by $(-A_*-T+3381)+(Q-127)=0$, the sum of the base and bonus differences. This explains the choice of $Q$. The equalities let us substitute one full bundle for another without a change in feasibility.

\begin{table}[!ht]
\centering\small
\caption{The four candidate assignments of the originals, in decreasing order of welfare. Omitted bundles are empty. In $R_-$, an extra agent may receive $s$ instead of $a$. The last column is the entire capacity test for the row when $c_i\in I$.}\label{tab:five}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccrl@{}}
\toprule
 & $1$ & $2$ & $3$ & $a$ & $W$ & Required capacity\\
\midrule
$R_2$ & $gs$ & $B_0{\color{plum}\boldsymbol h}$ & $gY$ & $fxz$ & $183$ & $c_2\ge t+T$\\
$R_1$ & $gs$ & $B_0$ & $gY{\color{plum}\boldsymbol h}$ & $fxz$ & $58$ & $c_3\ge t+T+R-3399$\\
\addlinespace[2.5pt]
$R_0$ & $gx{\color{sea}\boldsymbol s}$ & $B_0$ & $gz$ & $fYh$ & $0$ & $c_1\ge t-A_*$\\
$R_-$ & $gx$ & $B_0$ & $gz$ & $fYh{\color{sea}\boldsymbol s}$ & $-1$ & always\\
\bottomrule
\end{tabular*}
\end{table}

\begin{lemma}[Four possible maximizers]\label{lem:five}
Fix capacities $c_i\in I$. Read Table~\ref{tab:five} from the top and take the first row whose size-one bundle fits its recipient's capacity. The last row always fits. This rule gives all welfare maximizers subject to $v_i(S_i)\le c_i$, up to identical copies and the indicated choice for $s$.
\end{lemma}

\begin{proof}
The capacities need not themselves be attainable utilities. We first compare the four rows. The increments in $R_0$ sum to
\[
 16+203+3200+(2Q+D)+(2Q+14D+125)=B .
\]
Moving $s$ away from~1 as in $R_-$ costs one. To pass from $R_0$ to $R_1$, agent~1 loses $x$, agent~3 replaces $z$ by $Yh$, and $a$ replaces $Yh$ by $xz$. The change is $-2+(185-Q)+(Q-125)=58$. Moving $h$ from~3 to~2 then gains $185-60=125$. The last column follows from \eqref{eq:five-equal} and the strict size tests. In particular every maximizer has $W\ge-1$.

\lead{Step 1. Fix the large bonuses}
If a large original goes to $o$, the loss $9Q$ exceeds all possible nonobserver increments combined, giving $W<-1$. For the other originals held by $o$, let $c$ count the loss of the common increments and discounts, namely $62$ per $b$ and one per $s$ or $h$. Subtract the bonuses in $R_0$ to write
\[
 \begin{aligned}
 W={}&(r_1(S_1)-203)+(r_2(S_2)-3200)-c\\
 &+(r_3(S_3)-2Q-D)+(r_a(S_a)-2Q-14D-125).
 \end{aligned}
\]
Agent~1 cannot gain since two copies of $g$ do not fit. Agent~2 can gain at most $2000+2\cdot1399+185<5000$. Agent~3 has room for at most one $g$ and at most two goods carrying a $Q$ term, since even $gxz$ has size $1.306$. Her gain is at most $60+125+60=245$, and without $g$ she loses at least $D-245$.

Without $f$, agent $a$ can take at most two of $x,z,Y$, losing at least $8D$ even with $h$. With $f$, the combinations $fxY,fzY,fxzh$ have sizes $1.001,1.018,1.003$. Unless she takes $fYh$ or $fxz$, her bonus is at most $2Q+13D+125$. As $D>5000+245+1$, these two choices exhaust the possibilities, up to goods earning zero bonus at $a$. In the first case $a$ breaks even, so~3 needs a $g$. In the second case $a$ gains $Q-125$ but takes both $x,z$. Without a $g$, agent~3 would lose at least $2Q+D-245$. Thus~3 receives a $g$ in either case.

\lead{Step 2. Price the displacement of the eight copies of $b$}
Let $w=z$ when $a$ takes $fYh$, and $w=Y$ when $a$ takes $fxz$. Denote by $Z$ the bonus earned by~1 and~2 together on the remaining $g$, the good $w$ and all copies of $b$, less the reference $200+8\cdot400=3400$.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Which of $g,w$ go to~2? & Neither & Only $g$ & Only $w$ & Both\\
\midrule
Copies of $b$ she can keep, at most & $8$ & $3$ & $4$ & $0$\\
Upper bound on $Z$ & $0$ & $-200$ & $-201$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $\sigma(g)+4\sigma(b)>1$, $\sigma(w)+5\sigma(b)>1$ and even $gzb$ has size $1.042$. Taking $g$ alone costs at least $5\cdot400-(2000-200)=200$, and taking $w$ alone costs at least $4\cdot400-1399=201$. Together they displace eight copies instead of nine, so the joint loss is only $200+201-400=1$. In the first column $Z=0$ requires $g$ at~1 and $B_0$ at~2. Any deviation costs at least $200$. In the last column $Z=-1$ exactly.

\lead{Step 3. If $a$ takes $fYh$, only $R_0$ and $R_-$ can maximize}
Beyond $Z-c$, the only changes concern the bonus of~1 on $xs$ and that of~3 beyond $g$. Agent~3 must take $z$ or $xs$, since anything else earns at most $Q-2$ in place of $Q$. Taking $xs$ gains $58$ at~3 but costs three at~1, so $W\le55$. Then $gxs$ fits at~3, and \eqref{eq:five-equal} makes $R_1$ feasible with $W=58$.

Thus~3 takes $gz$, excluding the joint exchange. Even $gzs$ has size $1.017$, so neither $s$ nor $x$ fits there. To reach $W\ge-1$ we need $Z=0$, and~1 must keep $x$ to avoid losing two. Keeping $s$ as well gives $R_0$. Otherwise $W=-1-c$, so $c=0$. Neither $B_0$ nor $gz$ has room for $s$. It goes to $a$ or an extra agent, giving $R_-$.

\lead{Step 4. If $a$ takes $fxz$, only $R_2$ and $R_1$ can maximize}
Agent $a$ gains $Q-125$. Subtract the old bonuses $Q$ on $z$ at~3 and $3$ on $xs$ at~1. This leaves $W=Z-c-128$ plus the bonuses on $s,h$ and any bonus on $Y$ at~3. If $Y$ goes to~2 it is already counted in $Z$. Since $\sigma(gYs)=1.055$, $s$ and the bonus on $Y$ at~3 contribute at most $\max\{60,1+125\}=126$. Good $h$ adds at most $185$, giving $W\le Z+183$. We need $Z\ge-184$. Only $Z=0,-1$ survive Step~2.

If $h$ goes to~2, the surviving columns give $B_0h$ or $gYh$ there. Either makes $R_2$ feasible by \eqref{eq:five-equal}, attaining $183$. If~3 takes $Yh$, then $R_1$ fits and attains the upper bound $-128+126+60=58$ for this case. Equality in either bound forces $Z=c=0$, $s$ at~1 and $Y$ at~3, exactly as in the indicated row.

Otherwise, when~3 has $Y$, good $h$ earns no bonus and at most $126$ is added. Without $Y$ at~3, $s,h$ earn at most $60$ each. Both bounds give $W\le-2$. This exhausts the maximizers. Their strict welfare ordering now selects the first feasible row.
\end{proof}

Taking $c_i=u_i$ and applying Claim~\ref{cl:five-cap} now restricts the originals in every regular PO draw to Table~\ref{tab:five}. The table leaves the small goods unspecified. In particular, it does not certify that every completion is PO.

\subsection{Why the observer can hold only small goods}\label{app:five-ob}\label{app:transfer-ob}

The four rows leave $o$ with only small goods. They tell us nothing about irregular draws, where a large utility difference could matter even at very low probability. We need the following bound on every draw.
\begin{lemma}[The observer]\label{lem:five-ob}
In every PO allocation satisfying either relaxation in Theorem~\ref{th:five},
\begin{equation}\label{eq:five-ob}
 S_o=\varnothing,\qquad u_o\le\min_i u_i+1 .
\end{equation}
\end{lemma}

We can buy a cheap original from $o$ or repack several large ones at once. The order matters. Deleting $r$ goods leaves almost all of $o$'s small goods in place, whereas transferring a large original can remove considerable envy. Under Transfer EF1 we use the purchase argument only \emph{after} excluding all large originals.
\begin{proof}[Proof of Lemma~\ref{lem:five-ob}]
Normalize utilities by $t$. Write $c_i=u_i/t$, $y=c_o$, $d=\min_{i\ne o}c_i$, $C=\sum_{i\ne o}c_i$, and let $m_i$ be the normalized value of the small goods held by $i$. By \eqref{eq:five-err} we have, with $\xi=.0001$,
\[
 |v_i(S)/t-\sigma(S)|<\xi\quad(S\subseteq G),\quad
 |C+y-n|<\xi,\quad
 \left|\sum_i m_i-(n-3.539)\right|<\xi .
\]
Every other agent values each original $q$ strictly more than $o$ does. Anyone with enough small goods can therefore buy $q$ from $o$ at $v_o(q)$, an exact multiple of $\delta$ in the original units.

Compare an agent of utility $dt$ with $o$. Under the deletion rule she still sees small goods worth at least $m_o-r\delta/t>m_o-\xi$ in normalized units, so $m_o\le d+\xi$. Under Transfer EF1, if the largest original at $o$ has size $w$, then $y\le d+2(w+\xi)$. Indeed, she values $A_o$ at least as much as $o$ does, and a transfer reduces her envy by twice her value for the transferred good, at most $2(w+\xi)t$.

\lead{Step 1. Buying $b,s$ or $h$}
Assume the deletion rule holds, or that Transfer EF1 holds and $o$ has no large original. Suppose $o$ holds at least one of $b,s,h$ and let $w$ be the largest size among these goods at $o$. Then $y\ge m_o+w-\xi$ and $d\ge m_o-w-3\xi$. The latter follows from $m_o\le d+\xi$ for deletions, and from $y\le d+2(w+\xi)$ for a transfer, since $w$ is then the largest size at $o$. Thus
\[
 n+\xi>C+y\ge(n-1)d+y\ge nm_o-(n-2)w-(3n-2)\xi .
\]
Hence $m_o<1+(1-2/n)w+3\xi$. Subtracting from the total supply and using $w\le.120$ gives
\[
 \sum_{i\ne o}m_i > n-4.5394-(1-2/n)\cdot.120
                      >(n-1)\cdot.120-.095 .
\]
At $n=5$ the middle expression is $.3886$ and the right side is $.385$. Increasing $n$ by one raises the middle expression by $1-.240/(n(n+1))$ and the right side by $.120$.

The right side is at least $(n-1)\cdot.095$, so someone can buy $s$ or $h$ if either is at $o$. For $b$, the bound $.3886$ falls short of the $.480$ that would suffice by averaging small goods alone. Indeed, Transfer EF1 can leave every buyer short of the price of $b$.\footnote{For example, assign $(gb^3,Yz,gb^2s,xfb^2h,b)$ to $(1,2,3,a,o)$ in that order, with exponents denoting copies. Give the first four agents small goods worth $(.080,.115,.090,.116)t$, respectively, and give $o$ the rest. For fixed $T$ as $t$ grows, normalized utilities tend to $(.961,.955,.946,.958,1.180)$. No buyer has $.120t-61$ in small goods. Yet the largest normalized envy towards $o$ tends to $.234$, below the $.240$ removed by transferring $b$. Among the other four the largest gap tends to $.015$ and each holds an original of size at least $.384$. Since normalized values converge to common sizes, Transfer EF1 holds for large $t$. The trade described here gives agent~3 a strict gain of one.}

It remains to exclude $b$ at $o$. Credit the holder of $s$ with its value $.095$ to $o$. Then
\[
 \sum_{i\ne o}\big(m_i+.095\,\one_{\{s\in A_i\}}\big)>(n-1)\cdot.120 .
\]
A single agent can now pay $v_o(b)=.120t-61$. If she needs $s$, she herself holds it and gives it together with small goods worth $v_o(b)-v_o(s)=.025t-61>0$. Her valuation exceeds the observer's by at least $62$ on $b$ and at most $61$ on $s$. The buyer gains at least one. The observer is indifferent and all other bundles stay fixed, contradicting PO.\par

\pagebreak[3]
\lead{Step 2. Repacking the large originals}
Suppose $o$ holds a large original. In the order $g,g,Y,z,x,f$, locate the \emph{last} such good at $o$. Leave every earlier large good with its current owner and set aside all other originals. Let $V$ be the normalized value to $o$ of the large goods retained by her. This choice leaves exactly one of her large goods to be moved, even if she held several.

Starting with that last good, place the suffix in order outside $o$. Then place the eight copies of $b$ and the goods $s,h$ using all agents. At each step use any recipient whose remaining capacity covers her own normalized value for the good. Success reduces the discount at $o$ on large goods by $9Q$. The loss on all other increments is at most $8Q+20D+10{,}954+16+8\cdot61<9Q$ by \eqref{eq:five-bounds} and the preceding calculation. Claim~\ref{cl:five-cap} would turn the entire reassignment into one Pareto improvement.

The final stage cannot fail. If a good $q$ failed there, the load already placed would be at most $3.539+16\xi-(\sigma(q)+\xi)$, and every residual capacity would be below $\sigma(q)+\xi\le.1201$. Adding gives $C+y<3.539+16\xi+(n-1)\cdot.1201<n-\xi$.

Thus some large original $j$ must fail. Write $b_j$ for its size plus $\xi$ and $P_j=\sum_{\ell\le j}b_\ell$ in the full order, with $P_0=0$. The earlier load outside $o$ is at most $P_{j-1}-V$, since the prefix includes the goods retained by $o$. Each of the $n-1$ residual capacities outside $o$ is below $b_j$, so
\begin{equation}\label{eq:packing-failure}
 C+V<P_{j-1}+(n-1)b_j\le 3.4188+(n-5)\cdot.5211<n-1.58 .
\end{equation}
For $n=5$ the six upper bounds in order are $2.0844,2.6055,2.7986,3.0857,3.4188,2.9789$. Each additional agent raises any bound by at most $.5211$. In particular $d\le C/(n-1)<1$ and $y-V>1.58-\xi$.

Under the deletion rule, $o$ has no $b,s,h$ by the purchase argument. Beyond the retained goods she holds just one large original and small goods, giving $y-V\le.521+\xi+d+\xi<1.522$, a contradiction.

Under Transfer EF1, $y\le d+1.043$, so $d>.536$. Combining $C+y>n-\xi$ with $y\le C/(n-1)+1.043$ gives $C/(n-1)>(n-\xi-1.043)/n>.791$. Thus failure of the first placement guarantees room for a different one. Start afresh, placing $xz$ together in the largest capacity outside $o$, since $.785+2\xi<.791$. At least three other nonobservers remain. Each can take one of $g,g,Y$ since $.5211<d$. If $f$ failed, we would have $C<P_5+(n-1)b_6<(n-1)\cdot.791$, again impossible. The remaining originals fit as before. Removing all large originals from $o$ strictly increases welfare within the capacities, contradicting PO.

\lead{Step 3. Comparing with the remaining bundle}
With large originals excluded, Step~1 applies under either rule, so $S_o=\varnothing$. Everyone now values $A_o$ at $u_o$ in the original units. Deleting at most $r$ goods lowers that value by at most $r\delta$, and a transfer changes the comparison by at most $2\delta$. Hence $u_o\le\min_i u_i+\max\{r\delta,2\delta\}\le\min_i u_i+1$.
\end{proof}

\subsection{Choosing the gaps and the weights}\label{sec:five-design}\label{sec:five-frequency}

Which draws can compensate for a negative cycle? We use three necessary consequences of ex ante EF, namely nonnegative expectations for
\begin{equation}\label{eq:three-tests}
 L=\Delta_{12}+\Delta_{23}+\Delta_{31},\qquad
 K=\Delta_{o2},\qquad P=u_2-T_2=\frac1n\sum_i\Delta_{2i}.
\end{equation}
The last identity follows from \eqref{eq:row}. On the same five-agent instance, for each pair among $L,K,P$ there is an EF1 and PO allocation making both strictly positive (Figure~\ref{fig:five}). Thus every deficit has a potential offset. Whether one lottery can balance all three depends on their \emph{magnitudes}.

Return to the original units. Write $y=u_o$ and $d=p(S_2)-v_o(S_2)$. To see why we add $P$ to $K$, consider
\begin{equation}\label{eq:five-j}
 J\coloneqq K+P=u_o-T_2+\big(v_2(A_2)-v_o(A_2)\big).
\end{equation}
Holding $u_o$ and the assignment of originals fixed, reducing agent~2's small goods raises $K$ and lowers $P$ by exactly the same amount. In fact,
\begin{equation}\label{eq:five-pi}
 K=y-u_2+d+a_2(S_2),\qquad J=y-t+d+a_2(S_2)+\frac{B-10199}{n}.
\end{equation}
The valuation difference $d+a_2(S_2)$ can be large even for a bundle that fits every regular capacity. For instance, $gs$ has size $.616$ and $v_2(gs)-v_o(gs)=9Q+2002$. In a regular \emph{PO} draw, Claim~\ref{cl:five-cap} and Lemma~\ref{lem:five} restrict $S_2$ to $B_0$ or $B_0h$. This bounds the difference independently of $T,t$. Thus $K$ detects high utility at~2, while $J$ detects low utility at~1 through $y\le u_1+1$ even if $o$ does not envy~2.

\pagebreak[3]
\lead{Where the two positive cycle sums come from}
Each original bundle enters $L$ once with each sign. Its base and unit increments cancel, so the three bonus differences below sum to $L$, though individually they need not equal the corresponding comparisons.
\begin{center}\small
\begin{tabular}{@{}lrrrrl@{}}
\toprule
 & $r_1(S_1)-r_1(S_2)$ & $r_2(S_2)-r_2(S_3)$ & $r_3(S_3)-r_3(S_1)$ & $L$ & Consequence\\
\midrule
$R_0$ & $203$ & $-199$ & $-58$ & $-54$ & \\
$R_-$ & $202$ & $-199$ & $2$ & $5$ & $u_1<t-A_*$\\
$R_1$ & $201$ & $-384$ & $125$ & $-58$ & \\
$R_2$ & $201$ & $-14$ & $65$ & $252$ & $u_2\ge t+T$\\
\bottomrule
\end{tabular}
\end{center}
Moving $s$ from~1 to $a$ or an extra agent in $R_0$ costs one in welfare. Yet $\Delta_{12}$ falls by $v_1(s)$ and $\Delta_{31}$ rises by $v_3(s)$, so $L$ increases by $59$. The strict upper bound on $u_1$ follows from optimality. If $u_1\ge t-A_*$, returning $s$ to~1 fits even at equality and raises welfare by one, contradicting Claim~\ref{cl:five-cap}.

\lead{Why the intermediate row matters}
Rotating $R_0$ gives $(B_0,gz,gxs)$ to agents $1,2,3$ and gains $54$. Only agent~3 receives a bundle of size one. But high utility at~3 gives no direct control over $K$, which compares $o$ with~2. The two equalities in \eqref{eq:five-equal} move the test to~2.

First, whenever this rotation fits regular capacities, so does $R_1$. Giving $fxz$ to $a$ frees $Yh$ for~3, who values $gYh$ exactly as much as $gxs$. The welfare gain is larger ($58>54$), yet $L$ remains negative.

Now rotate $R_1$. This gives $gYh$ to~2 and reaches $W=116$. Whenever that fits, so does $B_0h$ at~2, making $R_2$ feasible with $W=183$. Moving $h$ from~3 to~2 in $R_1$ raises $L$ by $2r_2(h)-r_1(h)-r_3(h)=310$. The resulting positive cycle requires $u_2\ge t+T$ just to hold $B_0h$.

\begin{claim}[The cost of the two positive rows]\label{cl:regular-cost}
In any regular PO draw satisfying \eqref{eq:five-ob}, write $I_2,I_-$ for the indicators of $R_2,R_-$. Then
\begin{equation}\label{eq:five-prob}
 \begin{aligned}
 L&\le -54+306I_2+59I_-,\\
 K&\le3920-TI_2,\\
 J&\le3920+\frac{4(A_*+T)+70329}{n}-A_* I_- .
 \end{aligned}
\end{equation}
\end{claim}
\begin{proof}
The first inequality uses the increases $252-(-54)=306$ and $5-(-54)=59$. The originals at~2 are $B_0$ or $B_0h$. Thus $d+a_2(S_2)=8(61+401)+186 I_2=3696+186 I_2$. By \eqref{eq:five-ob}, $y\le u_2+1$ and $y\le 1+\sum_i u_i/n\le t+1+183/n$. In $R_2$ use $u_2\ge t+T$, and in $R_-$ use $y\le u_1+1<t-A_*+1$. Substitution into \eqref{eq:five-pi} gives the two bounds since $3882+1+183/5<3920$.
\end{proof}

\lead{How to choose the parameters}
Suppose first that every draw is regular. With only $R_0$ and $R_-$, the lottery would need $\Pr[R_-]\ge54/59$ just to offset the cycle deficit. Allowing $R_2$ helps much more per draw, but now $K$ limits its probability. Write $\pi_2=\Pr[R_2]$ and $\pi_-=\Pr[R_-]$. Taking expectations in \eqref{eq:five-prob}, ex ante EF requires
\[
 54\le 306\pi_2+59\pi_-,\qquad
 T\pi_2\le3920,\qquad A_*\pi_-\le3920+\frac{4(A_*+T)+70329}{n}.
\]
The first inequality specifies how much compensation is needed. The other two bound how much is available. Multiply them by $306/T$ and $59/A_*$, respectively. Matching $A_*=59T$ to the gain of $59$ makes the second weight $1/T$. The leading term in the available compensation is then $4(59+1)/n\le48$, short of $54$.

For example, at $n=5$ the bound on $\pi_2$ leaves most of the deficit for $R_-$ to cover. Substituting into the first inequality and using the third gives
\[
 \frac{54}{59}-\frac{306\cdot3920}{59T}
 \ \le\ \pi_-\ \le\
 \frac{48}{59}+\frac{3920+70329/5}{59T}.
\]
The lower bound exceeds the upper bound for every $T\ge700{,}000$.

An arbitrary lottery may also use irregular draws. Conditioning on regularity need not preserve ex ante EF. We therefore apply these weights \emph{before} taking expectations. Far from $t$, a low minimum utility forces $J$ down, while $K$ stays bounded above because $u_o\le u_2+1$.

\pagebreak[3]
\begin{proof}[Proof of Theorem~\ref{th:five}]
Consider any allowed draw. Lemma~\ref{lem:five-ob} gives \eqref{eq:five-ob}. We show that the following expression is strictly negative in every draw.
\begin{equation}\label{eq:common-score}
 \Psi=L+\frac{306K+J}{T}=L+\frac{307K+P}{T}.
\end{equation}
In a regular draw Claim~\ref{cl:regular-cost} cancels both indicators, giving
\[
 \Psi\le-54+\frac{240}{n}+\frac{307\cdot3920+70329/n}{T}
 \le -6+\frac{1{,}220{,}000}{T}<-4 .
\]
For an irregular draw we use no restriction on the assignment of originals. Either the minimum is below $(1-\eta)t$ or some $u_i>(1+\eta)t$. In the latter case the other agents have total utility below $(n-1)t-\eta t+9Q$ by \eqref{eq:five-bounds}. In both cases
\[
 y\le 1+\min_i u_i\le t+1-\frac{\eta t-9Q}{n-1}.
\]
Now $d\le54Q+488$, $a_2(S_2)\le10199$, $t-T_2<Q$ and $y-u_2\le1$. Thus $K<61Q$, while \eqref{eq:far-scale} gives $J<-(6T+20{,}000)Q+63Q$. Since $L<5Q$,
\[
 \Psi<5Q+\frac{306\cdot61+63-20{,}000-6T}{T}\,Q<0 .
\]
Thus $\Psi<0$ throughout the support, regardless of which relaxation each draw satisfies. But $\Psi$ is a fixed nonnegative combination of $L,K,P$. Taking expectations under a putative ex ante EF lottery gives $0\le\E\Psi<0$. Multiplying all values by $nr$ makes them positive integers and preserves the ratio, PO, both ex post tests and every expected comparison. This proves the theorem, and its $r=1$ case proves Theorem~\ref{th:main}.
\end{proof}

The two ex post relaxations enter the separation argument only through \eqref{eq:five-ob}, a fact we use in Section~\ref{sec:boundary}. The observer's role also has a structural explanation. For $n=5$ and sufficiently large $t$, every strict separator in \eqref{eq:test} for the family of all EF1 and PO allocations on this instance contains a positive-weight path from $o$ to~2 (Appendix~\ref{app:forced-path}). Here $K$ uses that edge directly, and
\[
 J=\frac1n\sum_{i\in N}(\Delta_{o2}+\Delta_{2i}).
\]
For $i\notin\{o,2\}$ these are paths through~2. The terms for $i=2$ and $i=o$ give the edge itself and the two-cycle, respectively. Averaging leaves agent~2's valuation of all bundles at $T_2$, precisely the cancellation in \eqref{eq:five-j}.

\subsection{Prescribing the number of goods}\label{app:five-count}
Increasing $r$ divides the same total value into more small goods. All bounds above hold with a single choice of $T,t$ for every $r$, since $r\delta=1/n$, $2\delta\le 2/n$ and every original value is a multiple of $\delta$. A change in one common base fills the gaps between successive supply sizes.

\begin{corollary}\label{cor:deletions}
Fix $n\ge5$ and $\eps>0$. For every sufficiently large $m$, positive integer values on $m$ goods satisfying \eqref{eq:ratio} can force $\Omega_{n,\eps}(m)$ deletions from an envied bundle under ex ante EF and ex post PO.
\end{corollary}
\begin{proof}
Fix $T=700{,}000$, $A_*=59T$ and a single sufficiently large $t$ for the construction. Write $K_0=nt-p(G)-B>0$. For $m>16$, set
\[
 r=\ce{\frac{m-16}{nK_0}},\qquad
 \delta=\frac1{nr},\qquad \theta=K_0-(m-16)\delta .
\]
Increase the common base of $z$ by $\theta$ and use exactly $m-16$ small goods. The ceiling gives $\theta\in\delta\Z$ and $0\le\theta<K_0/r$, including $\theta=0$ at exact divisibility. The increase preserves \eqref{eq:ratio} and exactly offsets the reduction in small-good value for every agent. Thus the shares, increments and welfare differences are unchanged. The added base cancels in $L$, and $z$ occurs in none of the threshold bundles in \eqref{eq:five-equal}.

Since $\theta\to0$, the strict estimates in \eqref{eq:five-err} persist for all sufficiently large $m$. The compensation and packing arguments therefore still apply. By the same strict bound on \eqref{eq:common-score}, every ex ante EF lottery over PO allocations has a positive-probability draw in which some ordered pair needs more than $r$ deletions. Now $r=\Theta_{n,\eps}(m)$, and scaling by $nr$ gives integer values.
\end{proof}
\clearpage
\section{How much envy can remain after one deletion?}\label{sec:boundary}

Section~\ref{sec:negative} rules out any fixed number of deletions. How much envy can remain after deleting the most valuable good? Even a bound in multiples of that good requires a separate argument. Deleting $r$ goods removes at most $r d_{ij}$ in value, and possibly much less if the bundle contains only one valuable good. An allocation can therefore satisfy the bound $r d_{ij}$ and still fail the test with $r$ deletions.

\subsection{A fixed multiple of one good}\label{sec:fixed-multiple}

\begin{theorem}[Arbitrary fixed multiples of one good]\label{th:fixed}
Fix a finite $C\ge1$ and an integer $n\ge\max\{1{,}000,\ce{200C}\}$. For every $\eps>0$ there is an instance of $n$ agents with strictly positive integer additive values satisfying \eqref{eq:ratio} on which no lottery over $\F_C$ is ex ante EF.
\end{theorem}

\begin{proof}
Use Section~\ref{sec:negative} with $r=1$ and work in units where $\delta=1/n$. Multiplication by $n$ at the end preserves all comparisons. It suffices to prove \eqref{eq:five-ob} on $\F_C$, since \eqref{eq:common-score} is strictly negative at every PO draw with that property.

For any $i$, the sum of the maxima $d_{ij}$ over $j$ is at most $v_i(G)+n\delta$. Each original contributes to at most one maximum. Summing \eqref{eq:Cd} therefore gives
\begin{equation}\label{eq:fixed-floor}
 u_i\ge T_i-C\left(\frac{v_i(G)}n+\delta\right).
\end{equation}
By \eqref{eq:five-base} and \eqref{eq:five-err}, $T_i>.99t$ and $v_i(G)<4t$. As $n\ge200C$ and $\delta=1/n$, every utility exceeds $.9t$.

Since $n-1>16$, some agent other than $o$ holds only small goods. If $o$ held an original $q$, this agent could give her $v_o(q)/\delta$ small goods in exchange. This count is integral and affordable since $v_o(q)<.6t$. The buyer would gain strictly, contrary to PO. Hence $o$ holds only small goods, and comparison with $o$ gives $u_o\le\min_i u_i+C/n\le\min_i u_i+1$.
\end{proof}

\subsection{The sharp allowance for a shortfall}\label{sec:rounding}\label{app:prices}

The market rounding of \citet{AFSV24} suggests where to look for the missing allowance. In their lottery, even in a draw in which $i$ envies $j$, removing one good from $A_j$ leaves a bundle worth at most $i$'s \emph{expected} utility to her. Write
\[
 D_i(A)=[U_i-u_i(A)]_+,\qquad U_i=\E_{B\sim\mu}u_i(B).
\]
Thus $i$ satisfies EF1 whenever she attains her mean. Below her mean, the envy left after one deletion is at most her shortfall $D_i(A)$. On any fixed finite instance the rounding even permits a factor $\beta_{\mathcal I}<1$ on this shortfall (Section~\ref{app:concave}). Can one choose a single factor below one for all instances if one is free to change the support, the probabilities and even to use integral PO allocations that fail fPO?

\begin{theorem}[Sharp coefficients for realized envy]\label{th:boundary}
Fix finite constants $C,\beta\ge0$. Every instance with nonnegative additive valuations admits an ex ante EF lottery $\mu$ over globally PO allocations satisfying
\begin{equation}\label{eq:hybrid}
 v_i(A_j)-u_i(A)\le C d_{ij}(A)+\beta D_i(A)
 \qquad(i\ne j,\ A\in\operatorname{supp}\mu)
\end{equation}
if and only if $C\ge1$ and $\beta\ge1$. In the positive direction the same lottery can be ex post fPO, $\mathrm{EF}_1^1$ and PROP1. If either coefficient is below one, then for every $\eps>0$ and every sufficiently large $n$ there is a counterexample with $n$ agents and strictly positive integer values satisfying \eqref{eq:ratio}.
\end{theorem}

There is no uniform tradeoff between the two coefficients. Even an arbitrarily large fixed multiple of one good cannot compensate for a smaller coefficient on the shortfall. The upper bound uses prices normalized to a unit budget. One deletion suffices to bring a rival's spending within budget. If an agent spends too little, one addition from another draw brings her to budget or above. The first comparison controls residual envy. The second bounds the shortfall by the value of an outside good. A single good will settle the lower bound on $C$.

\newpage
\lead{Constructing the lottery}
We use \citet[Lemma~3 and proof of Theorem~7]{AFSV24} to compare two arbitrary outcomes of the same rounding.
Set aside agents who value every good at zero and goods valued at zero by everyone. Give the former no positively valued goods. Give the latter price zero and assign them identically in all draws. The excluded agents neither envy nor are envied. If no positive value remains the claim is immediate. Call the remaining agents active. On this market maximize the product of utilities over fractional allocations $x$. A maximizer exists by compactness. Equal division makes the product positive, so each $U_i=v_i(x_i)$ is positive and the same $x$ maximizes $\sum_i\log U_i$. Moving a small fraction of good $g$ from an owner $i$ to $j$ has directional derivative $v_j(g)/U_j-v_i(g)/U_i\le0$. Thus with the prices below every owner attains the maximum. Multiplying the equality by $x_{ig}$ and summing gives the budget identity.
\[
 p_g=\max_i v_i(g)/U_i,\qquad
 x_{ig}>0\ \Longrightarrow\ v_i(g)=U_i p_g,\qquad \sum_g p_g x_{ig}=1 .
\]
In particular $v_i(x_j)\le U_i$ for every $i,j$.

List the goods in decreasing price order, breaking ties consistently. For each agent pack her fractions in that order into consecutive slots of capacity one, splitting a fraction at a slot boundary if necessary. The fractions between goods and slots form a fractional bipartite matching. The following decomposition preserves all fractional degrees equal to one.

\begin{claim}[Rounding the slots]\label{cl:slots}
There is a finite lottery on matchings using only edges with positive fractional weight, preserving every edge marginal and covering every good and every full slot in each draw.
\end{claim}
\begin{proof}
There are at least as many slots as goods. Add as many dummy goods as the difference and use their unit masses to fill the slot deficits, whose sum is that difference. In this square fractional matching every vertex has degree sum one. If any edge has weight strictly between zero and one, each incident vertex has at least two such edges. The finite graph of fractional edges thus contains a cycle, necessarily even. Vary its weights alternately by $+\theta$ and $-\theta$. At either endpoint of the feasible interval for $\theta$ at least one edge becomes integral. The original matrix is a convex combination of these two matrices. Recurse on the number of fractional edges. No zero edge is used and removing the dummy goods leaves all originally full slots covered.
\end{proof}

Assign each good to the agent whose slot receives it. Summing edge marginals over $i$'s slots gives $\Pr[g\in A_i]=x_{ig}$. Thus $U_i$ is her actual mean, and $\E v_i(A_j)=v_i(x_j)\le U_i$ gives ex ante EF. Every outcome gives each good to a maximizer of $v_i(g)/U_i$ and therefore maximizes $\sum_{i\text{ active}} u_i/U_i$ even over fractional allocations. It is fPO, since inactive agents can never improve and all active agents have positive weights.

\lead{Comparing two draws of the same lottery}
Write $p(S)=\sum_{g\in S}p_g$. For each active agent $i$, value on her fractional support equals $U_i$ times price. Thus $u_i(A)=U_i p(A_i)$ in every draw, and $\E p(A_i)=1$. We use only the following property of the slots.

\begin{claim}[Price difference between two draws]\label{cl:price}
For all support points $A,B$ and every active agent $i$,
\[
 p(A_i)-p(B_i)\le \max_{g\in A_i\setminus B_i}p_g ,
\]
where the maximum of the empty set is zero.
\end{claim}
\begin{proof}
For $z>0$, the goods of price at least $z$ occupy a prefix of $i$'s slots of total length $F_i(z)=\sum_{g:p_g\ge z}x_{ig}$. The number received from this prefix is between $\lfloor F_i(z)\rfloor$ and $\lceil F_i(z)\rceil$ in every draw, since all slots entirely in the prefix are filled and at most one slot straddles its end. Thus the count in $A_i$ exceeds that in $B_i$ by at most one \citep[Appendix~B.2, Eq.~(3)]{AFSV24}. Above the price on the right the excess is nonpositive. Sum the count differences over the finitely many intervals between successive distinct prices, weighted by their lengths and starting at zero. A good of price $p_g$ contributes for a total length $p_g$. Only the intervals up to the displayed maximum can contribute positively, proving the claim.
\end{proof}

\lead{Deleting and adding one good}
Let $\underline p_i,\overline p_i$ denote active agent $i$'s minimum and maximum bundle prices over the support. Then $\underline p_i\le1\le\overline p_i$. Compare $A$ with a draw minimizing $p(B_j)$ in Claim~\ref{cl:price}. Removing a most expensive good, if any, leaves price at most $\underline p_j$. Thus the remainder is worth at most $U_i\underline p_j$ to $i$, and deleting her favorite good leaves at most this much.

For the reverse comparison, take a draw $B$ maximizing $p(B_i)$. If $p(A_i)<\overline p_i$, Claim~\ref{cl:price} gives a good in $B_i\setminus A_i$ of price at least $\overline p_i-p(A_i)$. It belongs to $i$'s fractional support, so its value to $i$ is exactly $U_i$ times its price. Thus
\begin{equation}\label{eq:dag}
 v_i(A_j)-d_{ij}(A)\le U_i\underline p_j,\qquad
 U_i\overline p_i\le u_i(A)+d_i^{\rm out}(A).
\end{equation}
In particular every EF1 violation goes from a smaller to a larger $\underline p_i$, because $u_i(A)\ge U_i\underline p_i$. The union of all such arrows across the support is acyclic. The same order property holds with the integrated count $\rho_i=\int_0^\infty\lfloor F_i(z)\rfloor\,dz$ in place of $\underline p_i$. After one highest-price deletion each prefix count is at most its fractional floor, whereas every own count is at least that floor.

Using $\underline p_j\le1\le\overline p_i$ we have proved
\begin{equation}\label{eq:sandwich}
 \underbrace{v_i(A_j)-d_{ij}(A)}_{\text{after one deletion}}\ \le\ U_i\ \le\
 \underbrace{u_i(A)+d_i^{\rm out}(A)}_{\text{after one addition}}.
\end{equation}
Subtracting $u_i(A)$ in the left inequality gives
\begin{equation}\label{eq:benchmark}
       \big[v_i(A_j)-d_{ij}(A)-u_i(A)\big]_+\le D_i(A).
\end{equation}
If $D_i(A)>0$, then $p(A_i)<1$ and $\overline p_i>1$. Claim~\ref{cl:price} thus provides a good $h$ received by $i$ in a different draw with $h\notin A_i$ and $D_i(A)<v_i(h)$. In particular $D_i(A)\le d_i^{\rm out}(A)$, also when the shortfall vanishes. Comparisons involving an inactive agent hold directly.

\begin{proof}[Sufficiency in Theorem~\ref{th:boundary}]
Inequality~\eqref{eq:benchmark} proves \eqref{eq:hybrid} for $C=\beta=1$, hence for all $C,\beta\ge1$. The lottery is ex ante EF and ex post fPO by construction. The inequality $D_i\le d_i^{\rm out}$ gives $\mathrm{EF}_1^1$. Finally $u_i+d_i^{\rm out}\ge U_i\ge T_i$ gives PROP1.
\end{proof}

\begin{proof}[Necessity of $C\ge1$ in Theorem~\ref{th:boundary}]
Give all $n$ agents value one for a single good. Ex ante EF forces equal winning probabilities. A losing agent needs $1\le C+\beta/n$. For fixed $C<1$ and finite $\beta$ this fails for every sufficiently large $n$. All values already satisfy \eqref{eq:ratio}.
\end{proof}

\subsection{Why the shortfall coefficient must reach one}\label{sec:necessity}

Fix $C\ge1$ and $0\le\beta<1$. In Section~\ref{sec:negative} we could test a draw before assigning probabilities. Here a rare, high payoff raises $U_i$ and thereby relaxes \eqref{eq:hybrid} in other draws. Yet the two tails around this moving mean must balance. In any lottery,
\[
 \E[u_i-U_i]_+=\E[U_i-u_i]_+=\E D_i .
\]
Consequently a lower bound on $u_i+\beta D_i$ can limit the gains available to offset the cycle deficit. We first quantify this observation, then obtain the lower bound by comparison with the observer.

\begin{claim}[A lower bound on adjusted utility]\label{cl:gain}
If $u_i+\beta D_i\ge z$ in a draw, then
\begin{equation}\label{eq:q}
 (1-\beta)D_i\le\pos{U_i-z}.
\end{equation}
If the bound holds in every draw with a possibly varying $z$, then for any fixed $t$,
\begin{equation}\label{eq:survive}
 \E|u_i-t|\le |U_i-t|+\frac{2}{1-\beta}
              \big(\pos{U_i-t}+\E\pos{t-z}\big).
\end{equation}
\end{claim}
\begin{proof}
When $D_i>0$, the adjusted utility is $U_i-(1-\beta)D_i$. This proves \eqref{eq:q}, also immediate for $D_i=0$. To obtain \eqref{eq:survive}, use $[U_i-z]_+\le[U_i-t]_++[t-z]_+$ and $\E|u_i-U_i|=2\E D_i$.

For the corresponding one-sided bounds, $[t-u_i]_+\le[t-z]_++\beta D_i$ and \eqref{eq:q} give
\[
 (1-\beta)[t-u_i]_+\le\beta[U_i-t]_++[t-z]_+ .
\]
Since $\E[u_i-t]_+-\E[t-u_i]_+=U_i-t$, taking expectations and adding $(1-\beta)(U_i-t)$ bounds the opposite tail,
\[
 (1-\beta)\E[u_i-t]_+\le[U_i-t]_++\E[t-z]_+ .
\]
At $\beta=1$ the adjusted utility already reaches $U_i$ in every draw, and this control of the upper tail disappears.
\end{proof}

\lead{The order of choices}
Put $q=1-\beta>0$. Use the instance of Section~\ref{sec:five-instance} with $r=1$, $A_*=59T$ and $Q=60T-3254$. First choose $T$, then any integer $n\ge\max\{1000,Q,100C/q\}$. For these parameters and $\eps$, take $t$ sufficiently large. The threshold for $t$ is independent of the lottery. Fix any ex ante EF lottery over PO allocations satisfying \eqref{eq:hybrid} on this instance. The bounds below are uniform over all such lotteries.

\begin{claim}[The observer and the means]\label{cl:observers}
In every draw the observer holds only small goods. Moreover,
\begin{equation}\label{eq:expbase}
 \E|u_o-t|=O_{C,\beta}(Q/n),\qquad
 \sum_i |U_i-t|=O(Q),\qquad
 \max_{i=1,2}|U_i-t|=O(1).
\end{equation}
\end{claim}

\begin{proof}
\lead{First bound the means}
The totals in \eqref{eq:five-base} give $|T_i-t|\le70Q/n$. Ex ante EF gives $U_i\ge T_i$. Since $\sum_i(U_i-t)=\E W\le9Q$,
\begin{equation}\label{eq:mean-excess}
 \sum_i[t-U_i]_+\le70Q,\qquad
 \sum_i[U_i-t]_+=\E W+\sum_i[t-U_i]_+\le79Q .
\end{equation}
Take $j$ with minimum $U_j$ among nonobservers. Then $U_j\le t+79Q/(n-1)$. On any bundle the value to $i=1,2$ exceeds its value to $j$ by at most $r_i(G)$. Thus
\[
 U_i\le\E v_j(A_i)+r_i(G)\le U_j+r_i(G).
\]
Here the second inequality is ex ante EF for $j$. Since $n\ge Q$ and $r_1(G),r_2(G)$ are absolute constants, these bounds give $|U_i-t|\le11{,}000$ for $i=1,2$.

\lead{Then exclude originals at the observer}
We do not yet know that everyone values the observer's bundle equally. Instead, summing \eqref{eq:hybrid} over all rivals as in \eqref{eq:fixed-floor} yields $u_i+\beta D_i\ge T_i-C(4t+1)/n$. Apply \eqref{eq:q} to this bound, using $U_i-t\le79Q$ from \eqref{eq:mean-excess}. We obtain
\[
 u_i\ge U_i-D_i\ge t-\frac{70Q}{n}
       -\frac{79Q+70Q/n+C(4t+1)/n}{q}>.9t .
\]
Indeed $4C/(nq)\le.04$ and all other subtractions are fixed as $t$ grows. Since $n-1>16$, a nonobserver holds only small goods. She can buy any original from $o$ exactly as in Theorem~\ref{th:fixed}. Global PO yields $S_o=\varnothing$.

\lead{Finally bound the observer in each draw}
Set $z=u_o-C/n$. The comparison with $o$ gives $u_i+\beta D_i\ge z$ for every $i$, also trivially for $o$. If $z\ge t$, then \eqref{eq:q} gives $q\sum_i D_i\le79Q$. Summing the adjusted utilities yields
\[
 n(z-t)\le W+\beta\sum_i D_i\le(9+79\beta/q)Q .
\]
Thus $u_o\le t+(9+79\beta/q+C)Q/n$ even when $z<t$. Since $U_o\ge t-70Q/n$, the identity $\E|u_o-t|=2\E[u_o-t]_++t-U_o$ proves \eqref{eq:expbase}. We also have
\[
 \E[t-z]_+=\E[z-t]_++t-\E z\le H Q/n,\qquad H=79+79\beta/q+C .\qedhere
\]
\end{proof}

\begin{proof}[Necessity of $\beta\ge1$ and completion of Theorem~\ref{th:boundary}]
Set $z=u_o-C/n$. For agent~2 the one-sided bound in Claim~\ref{cl:gain}, together with $U_2\ge t-70Q/n$, gives
\[
 U_2-t\ \ge\ q\,\E[u_2-t]_+-(H+70)Q/n .
\]
The error is bounded independently of $T$ since $n\ge Q$. Thus a large expected excess above $t$, even if concentrated on rare draws, would force a large mean excess. Claim~\ref{cl:observers} rules this out. We also need the lower tail of agent~1 and a bound for draws far from $t$. Applying \eqref{eq:survive} to agents~1 and~2 and then summing it over all agents gives
\begin{equation}\label{eq:scaled-comparison}
 \E|u_1-t|+\E|u_2-t|\le M_0,\qquad
 \E\sum_i|u_i-t|\le M_0Q ,
\end{equation}
where $M_0=22{,}000(1+2/q)+4H/q$ suffices. Indeed the sum of the absolute mean deviations is at most $149Q$, the first two contribute at most $22{,}000$, and $n\ge Q$.

\pagebreak[3]
On a regular PO draw, Lemma~\ref{lem:five} leaves only two ways to increase $L$ above $-54$. Row $R_2$ gains $306$ and requires $u_2-t\ge T$. Row $R_-$ gains $59$ and requires $t-u_1>59T$. Neither implication needs the comparison $u_o\le\min_i u_i+1$ used in Section~\ref{sec:negative}. On an irregular draw, $\sum_i|u_i-t|\ge\eta t$ and $|L|<5Q$. We can therefore bound $L$ on the entire support without conditioning on regularity,
\[
 L\le-54+\frac{306[u_2-t]_+ + [t-u_1]_+}{T}
          +\frac{54+5Q}{\eta t}\sum_i|u_i-t|.
\]
Taking expectations gives
\[
 0\le\E L\le-54+\frac{306M_0}{T}+\frac{(54+5Q)M_0Q}{\eta t}.
\]
Choose $T\ge700{,}000$ large enough for the first error to be below one, which is possible because $M_0$ depends only on $C,\beta$. For every $n$ above the stated threshold take $t$ large enough for the second error to be below one and for the earlier bounds. This contradicts ex ante EF. Multiplication by $n$ makes values positive integers and scales the shortfalls along with all other values. Together with the one-good example this proves the full necessity statement.
\end{proof}

\subsection{Consequences of the coefficient bounds}\label{app:concave}
\lead{One instance versus all instances}
For any fixed finite instance $\mathcal I$ the same lottery permits some $\beta_{\mathcal I}<1$ at $C=1$. Consider any EF1 violation. Both agents are active, and a highest-price good in the envied bundle has positive price. Its deletion leaves price strictly below one. This follows from the price comparison in the proof of \eqref{eq:dag} if $\underline p_j<1$. Otherwise $p(A_j)=1$ in every draw by its mean, and deletion strictly lowers the price. On any EF1 violation the residual envy is therefore strictly less than $D_i(A)$. Take the largest ratio of residual envy to shortfall over these finitely many violations, or zero if there are none. Since $D_i\le d_i^{\rm out}$ for this lottery, the same instance-dependent coefficient also works on $d_i^{\rm out}$.

\lead{A simultaneous bound}
The characterization in Theorem~\ref{th:boundary} is unchanged if we replace $D_i$ in \eqref{eq:hybrid} by $\min\{D_i,d_i^{\rm out}\}$. For this rounding the minimum equals $D_i$. Conversely the replacement only tightens the requirement, so the necessity proof in Section~\ref{sec:necessity} still applies. At $(1,1)$ the modified condition is exactly the conjunction of \eqref{eq:benchmark} and $\mathrm{EF}_1^1$.

\lead{Concave allowances}
The same two coefficients determine the smallest continuous nonnegative concave allowance, even when the two arguments interact.

\begin{corollary}[Concave allowances]\label{cor:concave}
Let $f\colon\R_+^2\to\R_+$ be continuous and concave. Replacing the right side of \eqref{eq:hybrid} by $f(d_{ij},D_i)$ permits ex ante EF and ex post PO on every instance if and only if $f(d,h)\ge d+h$ everywhere.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:concave}]
Sufficiency follows from Theorem~\ref{th:boundary}. If $f$ falls below $d+h$, it does so at an interior point by continuity. A supporting affine majorant $Cd+\beta h+b$ touching $f$ there has nonnegative coefficients and intercept, since it is nonnegative on the whole orthant. At least one slope is below one. Apply the supposed guarantee after multiplying all values in any fixed instance by $s$ and divide the comparisons by $s$. The affine allowance becomes $Cd+\beta h+b/s$. Along $s\to\infty$ take a convergent subsequence of lotteries on the finite set of PO allocations. Every allocation in the limiting support has positive probability eventually on this subsequence. Expected utilities converge and taking a positive part is continuous. Thus the limiting lottery is ex ante EF and obeys \eqref{eq:hybrid} on its support. This would work on every instance with the same two slopes, contrary to Theorem~\ref{th:boundary}.
\end{proof}

The same characterization holds when the second argument of $f$ is $\min\{D_i,d_i^{\rm out}\}$. The rounding satisfies $D_i\le d_i^{\rm out}$. Conversely, a nonnegative concave function on the entire nonnegative orthant is nondecreasing in each coordinate. A negative secant slope along any coordinate would force negative values farther along that ray. Capping the argument therefore only tightens the requirement.

Appendix~\ref{sec:example} compares these bounds on individual lotteries. Appendix~\ref{sec:expected-positive-envy} considers expected positive envy under fPO.
\newpage
\subsection{From pairwise envy to proportionality}\label{sec:prop}

So far we have kept every pairwise comparison in expectation and asked how much envy a realized allocation must allow. We now keep EF1 and PO in every draw and replace each agent's expected pairwise comparisons by their average. By \eqref{eq:row} this is precisely ex ante proportionality. On our counterexamples this change makes randomization unnecessary.

\begin{proposition}[Separation on the same instances]\label{th:separation}
On every instance constructed for either Theorem~\ref{th:five} or Theorem~\ref{th:fixed}, a single EF1 and globally PO allocation gives each agent strictly more than her proportional share.
\end{proposition}

\begin{proof}
Use row $R_0$ of Table~\ref{tab:five}. Its welfare is $nt$, and $a$ is the only agent with proportional share above $t$. We fund a bonus of $5D$ for $a$ by lowering the common level to $\ell=t-5D/n$. More precisely, set
\[
 u_i=\ell\quad(i\ne a),\qquad u_a=\ell+5D .
\]
These targets sum to $nt$ and are multiples of $\delta$. They cover the originals since $v_1(gxs)=t-59T$ and all other assigned bundles have size below one. As $W(R_0)=0$, distributing the small goods to reach the targets uses exactly the available supply.

By \eqref{eq:five-base} and the row totals in Section~\ref{app:five-data},
\[
 n(t-T_i)\ge13D+3285 \quad(i\ne a),\qquad n(T_a-t)=3D-3403 .
\]
The first bound is tight at agent~3. Since $13D+3285>5D$ and $3D-3403<5(n-1)D$, each target strictly exceeds the corresponding share.

A bundle of small goods alone is worth $\ell$ to everyone. Every owner of originals is a nonobserver. For every such owner $j$, the common bases cancel in $v_i(A_j)-v_j(A_j)$, leaving at most the sum of all nonobserver bonuses, below $9Q$. Thus no bundle is worth more than $\ell+5D+9Q$ to anyone. Deleting any original removes more than $5D+9Q$, proving EF1.

Maximizing welfare at the proposed utilities alone would not prove PO, since an improvement can enlarge the capacities. Suppose some allocation dominates this one. By \eqref{eq:five-bounds} the total gain is $0<W<9Q$. No individual gain can exceed the total, so all the new utilities still lie in $I$. Lemma~\ref{lem:five} applied to these \emph{new} capacities gives $W\le183$, since the new assignment fits them. Agents~2 and~3 could then receive at most $\ell+183<t+T$. This rules out the first two rows of Table~\ref{tab:five}, whose thresholds are both at least $t+T$. The lemma now gives $W\le0$, a contradiction.
\end{proof}

At this allocation every comparison row has positive sum, yet $L=-54$. A nonnegative weighting constant within each row would therefore give a nonnegative score here. Any strict separator for the eligible allocations must distinguish two rivals within some row, as in Section~\ref{sec:tests}.

\lead{When proportionality requires a lottery}
Consider two goods $x,y$ and three agents with values $(3,1)$, $(1,3)$ and $(1,1)$, respectively. Every deterministic allocation leaves someone empty-handed. With equal probabilities give $x$ to agent~1 and $y$ to agent~3, or give $x$ to agent~3 and $y$ to agent~2. Each bundle contains at most one good, so EF1 holds. In the first draw agent~1 needs $x$ to keep her utility of three. In the second draw agent~2 needs $y$ for the same reason. Agent~3 must keep the remaining good in either case, so both allocations are globally PO. The expected utilities $(3/2,3/2,1)$ strictly exceed the shares $(4/3,4/3,2/3)$. Yet agents~1 and~2 each value agent~3's bundle at $2$ in expectation, above their own $3/2$. This particular lottery therefore fails ex ante EF.

Can a lottery over EF1 and PO allocations always guarantee each agent her proportional share in expectation? We next answer this question for three agents.
\clearpage
\section{Three agents and the Pareto frontier}\label{sec:three-prop}

We turn to Theorem~\ref{th:three-prop}. The three-agent proof has two steps. We first identify utility floors that can be attained while imposing EF1 and global PO. We then combine allocations meeting different floors so that each agent receives her proportional share in expectation.

\subsection{From expected shares to utility floors}\label{sec:pair-roadmap}\label{sec:three-frontier}

Write $V_i=v_i(M)$ and recall that $T_i=V_i/3$. Suppose we reserve one third of the probability for draws in which $i$ is guaranteed her maximin share $\mu_i$. Crediting her with just this guarantee, the average that suffices on the remaining draws is
\begin{equation}\label{eq:share-triple}
 \tau_i=\frac{V_i-\mu_i}{2},\qquad
 \frac{\mu_i+2\tau_i}{3}=T_i .
\end{equation}
Following \citet[Section~3.1]{BF26}, we designate each agent $a$ in turn to receive full MMS. For each choice of $a$ we seek two eligible allocations in which $a$ receives at least $\mu_a$ and the other two agents $b,c$ average at least $\tau_b,\tau_c$, respectively.

A vector $t$ of utility floors is \emph{feasible} if some complete allocation $X$ satisfies $u_i(X)\ge t_i$ for every $i$. Call $X$ \emph{$t$-feasible}. For the designated agent $a$, the natural choice in order $a,b,c$ is
\begin{equation}\label{eq:baseline}
 (\mu_a,\tau_b,\tau_c).
\end{equation}
Feasibility concerns only utilities. We seek a realization that is also eligible, meaning EF1 and globally PO. An eligible allocation meeting these floors can be used twice. If the floors are feasible, a Pareto improvement preserves them but can destroy EF1 even starting from EFX \citep[Appendix~B]{Aziz26}. Transferring a good to eliminate envy may then push its owner below her floor. Section~\ref{sec:pair-proof} also treats the case in which no allocation meets \eqref{eq:baseline}.

\lead{An extremal witness}
Suppose that $t$ is feasible but every PO allocation meeting $t$ violates EF1. The envious agent could vary across the frontier. We show that, under the condition below, one such agent still violates EF1 even at her \emph{maximum} utility subject to $t$. To contradict this maximum we need only improve the source while respecting the floors. The reassignment may lower someone else's utility and need not itself be EF1 or PO.

Write $i\to j$ at $X$ if $i$ strongly envies $j$, i.e., $v_i(X_j)>u_i(X)+d_{ij}(X)$. Moving any good of positive $i$-value from $X_j$ to $X_i$ leaves both bundles worth strictly more than $u_i(X)$ to $i$. An \emph{improving split} is any bipartition of $X_i\cup X_j$ in which both parts have $i$-value above $u_i(X)$. Either is an \emph{improving part}.

Write $H_h=\min_{\mathcal Q}\max_{Q\in\mathcal Q}v_h(Q)$ for agent $h$'s minimax share over three-way partitions, with empty parts allowed. Every partition has a part worth at most $\mu_h$, so one of the other two is worth at least $\tau_h$. Thus $\mu_h\le T_h\le\tau_h\le H_h$.

Say that target $j$ admits \emph{repair} if, whenever $i\to j$ at a $t$-feasible $X$, some $t$-feasible $Y$ has $u_i(Y)>u_i(X)$ and $u_k(Y)\ge u_k(X)$ for the third agent $k$. Only $j$ may lose, down to $t_j$. The distinction at $H_j$ comes from cutting the goods into two improving parts and the untouched bundle. When $t_j\le H_j$ and neither part reaches $t_j$ for $j$, the untouched bundle must reach $H_j$ for her. Only higher floors require the repair hypothesis. Since $\mu_a\le H_a$ and $\tau_h\le H_h$, this condition is automatic for \eqref{eq:baseline}.

At every PO utility vector meeting the floors, choose one arrow and color the vector by its source. A parity count selects one, two or three vectors with different colors. One vector gives the desired maximum. With two or three, we must combine goods from different allocations. We develop the parity count and the exchange argument separately before using them together.

\subsection{A parity argument on the frontier}\label{sec:geometry}

Temporarily suppose that $t$ is feasible and no eligible allocation meets it. Represent each distinct globally PO vector meeting $t$ by one allocation. Every feasible allocation is weakly dominated by such a point, since Pareto improvements preserve the floors and there are finitely many allocations. Our assumption supplies an arrow at \emph{every} representative. Color each point by the source of one chosen arrow. This uses global PO from the outset, whereas \citet[Section~2.1]{Li26} selects a Pareto-maximal witness among EFX assignments.

Rank the points from one upwards in increasing order of $u_k$, writing $r_k$ for the resulting rank. Within each $u_k$ tie, put arrows avoiding $k$ first and arrows involving $k$ last. Within either group sort by increasing utility of the source. Break further ties arbitrarily. Distinct PO vectors have strict comparisons in opposite directions, so any tie order preserves incomparability. The tie rule will let us infer the direction of an arrow when the third agent's utility stays fixed (Section~\ref{sec:three-maximum}).

\begin{claim}[A colored Pareto frontier]\label{cl:sweep}
For a nonempty finite set of incomparable rank triples with distinct ranks in each coordinate and colors in $\{1,2,3\}$, there is a nonempty set of colors $S$ and one point $X^i$ of each color $i\in S$ such that no point $Y$ satisfies
\[
 r_h(Y)>\min_{i\in S}r_h(X^i)\qquad(h\in S).
\]
\end{claim}

\begin{proof}
We give a direct edge count (cf.\ \citealt[Construction~5.4 and Corollary~5.5]{BPS98} on Scarf complexes). Insert points in decreasing order of $r_3$. In the first two coordinates the maximal points form a chain with $r_1$ increasing and $r_2$ decreasing. Adjoin endpoints $(0,+\infty)$ and $(+\infty,0)$ of colors $1$ and $2$, respectively.

Each new point $X$ enters the chain, or an earlier point would dominate it in all three ranks. The vertices it dominates in the first two coordinates are consecutive, since one coordinate increases along the chain and the other decreases. Denote their surviving neighbors by $P_0,P_m$. Replace $P_0,\ldots,P_m$ by $P_0,X,P_m$ (if no vertex is displaced, $m=1$). Record a triangle $PQX$ for each replaced edge $PQ$ (Figure~\ref{fig:frontier}).
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.91cm,>=Stealth,font=\small,
 old/.style={line width=.9pt,draw=quiet,densely dashed},
 new/.style={line width=1.05pt,draw=sea},
 pt/.style={circle,draw=ink,fill=white,inner sep=1.4pt,minimum size=4.7mm,font=\small\bfseries}]
\begin{scope}
 \draw[->,quiet] (.15,.12)--(5.60,.12) node[right] {$r_1$};
 \draw[->,quiet] (.15,.12)--(.15,3.32) node[above] {$r_2$};
 \coordinate (p0) at (.70,3.05); \coordinate (p1) at (1.57,2.12);
 \coordinate (p2) at (2.78,1.26); \coordinate (p3) at (4.83,.51);
 \coordinate (x) at (3.82,2.61);
 \fill[sea!7] (p0)--(p1)--(p2)--(p3)--(x)--cycle;
 \draw[old] (p0)--(p1)--(p2)--(p3);
 \draw[new] (p0)--(x)--(p3);
 \draw[quiet!65,dotted] (x)--(3.82,.12) (x)--(.15,2.61);
 \foreach \n/\pos in {0/above,1/below left,2/below left,3/right}{
  \fill[ink] (p\n) circle (2.1pt) node[\pos=1pt] {$P_{\n}$};}
 \draw[quiet] (3.82,.18)--(3.82,.06) node[below=1pt,font=\scriptsize,inner sep=.6pt] {$r_1(X)$};
 \draw[quiet] (.21,2.61)--(.09,2.61) node[left=1pt,font=\scriptsize,inner sep=.6pt] {$r_2(X)$};
 \fill[sea] (x) circle (2.6pt) node[above right] {$X$};
 \node[ink,font=\small\bfseries] at (2.95,-.59) {(a) Lowering the cutoff on $r_3$};
\end{scope}
\begin{scope}[shift={(7.08,0)}]
 \coordinate (x) at (2.84,2.91);
 \foreach \n in {0,1,2,3} {\coordinate (p\n) at ({.29+1.7*\n},.73);}
 \fill[sea!14] (p1)--(x)--(p2)--cycle;
 \draw[old] (p0)--(p3);
 \draw[new] (p0)--(x)--(p3);
 \draw[plum,line width=.8pt] (p1)--(x)--(p2);
 \foreach \n/\c in {0/1,1/1,2/2,3/2}
   {\node[pt] at (p\n) {\c}; \node[below=7pt] at (p\n) {$P_\n$};}
 \node[pt,draw=sea,text=sea] at (x) {3};
 \node[above=7pt] at (x) {$X$};
 \node[ink,font=\small\bfseries] at (2.84,-.59) {(b) One tricolored triangle};
\end{scope}
\end{tikzpicture}
\caption{Point $X$ displaces $P_1,P_2$. The two solid edges replace the dashed chain. Numbers at right indicate colors. Each interior edge lies in two triangles, and the shaded triangle accounts for the loss of the edge of colors $1,2$.}
\label{fig:frontier}
\end{figure}

Consider a recorded triangle $PQX$ with $P$ to the left of $Q$. No earlier point strictly exceeds both $r_1(P)$ and $r_2(Q)$. A maximal point dominating it in projection would lie strictly between the adjacent vertices $P,Q$. Neither $X$ nor any later point beats $r_3(X)$. These are exactly the three coordinate minima of $P,Q,X$. Indeed, $X$ lies to the right of the left surviving neighbor and above the right one, and it dominates all displaced vertices in projection. Assign both fixed endpoints third rank $+\infty$.

If the final chain has an edge of colors $1,2$, its real vertices suffice by the same adjacency argument. Otherwise the number of such edges changes from one to zero. Modulo two, each change equals the sum of the counts on the recorded triangles, since each interior edge occurs twice. A triangle using only colors $1,2$ has zero or two such edges. An odd count therefore requires all three colors. Hence some triangle has all three. In either case discard any fixed endpoints. Each removes a bound of zero in its own coordinate, automatically beaten by all real points, and leaves the other minima unchanged. At least one real point remains, since the two artificial endpoints cease to be adjacent after the first insertion and every recorded triangle contains its new point.
\end{proof}

A singleton $S=\{i\}$ gives an arrow from $i$ at a maximum of $u_i$. To see why a larger $S$ is impossible, we need a way of giving two sources strict improvements simultaneously.
\subsection{Improving splits and opposite arrows}\label{sec:three-cross}

\begin{lemma}[Extending prescribed bundles]\label{lem:three-extension}
At an arrow $i\to j$, put $U=X_i$, $D=X_j$ and $x=v_i(U)$. Let $K,J$ be disjoint subsets of $U\cup D$ that together cover $U$, each worth at most $x$ to $i$. There is an improving split with $K$ in one part and $J$ in the other. Thus any subset of $U\cup D$ worth at most $x$ extends to one side of an improving split.
\end{lemma}
\begin{proof}
All unassigned goods belong to $D$. Add them to $K$ until its value first exceeds $x$. This is possible since $v_i(J)\le x$ and $v_i(U\cup D)>2x$. The overshoot is at most $d_{ij}(X)$, leaving value at least $v_i(D)-d_{ij}(X)>x$ for the other part. For a single prescribed set $K$, take $J=U\setminus K$, which is worth at most $x$. In particular, to avoid a bundle $B$ worth at most $x$, extend $K=B\cap(U\cup D)$ and use the opposite part.
\end{proof}

\pagebreak[3]
\begin{lemma}[Crossing two arrows]\label{lem:three-cross}
Suppose $i\to j$ at $X$ and $j\to i$ at $Y$. Writing $k$ for the third agent, some allocation $Z$ satisfies
\[
 u_i(Z)>u_i(X),\qquad u_j(Z)>u_j(Y),\qquad
 u_k(Z)\ge\min\{u_k(X),u_k(Y)\}.
\]
\end{lemma}
\begin{proof}
Our goal is to form two candidate allocations. Across the two, use each side of an improving split for $i$ once and each side of an improving split for $j$ once. We need disjointness only within each candidate. Although an individual remainder may be small, the two splits exhaust $M\setminus X_k$ and $M\setminus Y_k$, respectively. Hence the remainders for $k$ have total value
\[
 2v_k(M)-v_k(M\setminus X_k)-v_k(M\setminus Y_k)=u_k(X)+u_k(Y),
\]
so one candidate suffices.

Write $F=X_k$, $G=Y_k$, $U=X_i$, $V=Y_j$ and $w=v_k$. Interchanging the arrows if necessary, assume $w(U\cap G)\ge w(V\cap F)$. Choose $g\in X_j$ with $v_i(g)>0$. Then $P=U\cup\{g\}$ and $Q=X_j\setminus\{g\}$ form an improving split. Reserve disjoint bundles for $j$ as follows.
\[
\begin{array}{c|c|l}
 \text{give to }i & \text{reserve for }j & \text{a subset left for }k\\ \hline
 Q & K=(P\setminus G)\cup(V\cap F) & (F\setminus V)\cup(U\cap G)\\
 P & J=Q\setminus G & F
\end{array}
\]
The first row replaces $V\cap F$ by $U\cap G$ in the bundle protected for $k$, a weak gain by our choice of order. The second leaves $F$ intact. If either reservation improves $j$, use that row and give the rest to $k$.

Otherwise $K,J$ are disjoint subsets of $M\setminus G$ covering $V$, each worth at most $v_j(V)$ to $j$. Lemma~\ref{lem:three-extension} extends them to an improving split for $j$ at $Y$. The goods added are exactly $F\setminus(G\cup V)$, so they meet neither $P$ nor $Q$. Extending the reservations may now consume some of $F$. This is where we use the sum of the two remainders, which guarantees at least $\min\{w(F),w(G)\}$ in one row.
\end{proof}

\subsection{A source at her maximum}\label{sec:three-maximum}

We can now prove the obstruction used in both subsequent sections. Its first conclusion fixes the source. The other two specify which bundles the other agents must reject.

\begin{lemma}[An obstruction on the Pareto frontier]\label{lem:three-frontier}
Let $t$ be feasible, and suppose that each $j$ with $t_j>H_j$ admits repair. If no eligible allocation meets $t$, there is a globally PO allocation $X$ meeting $t$ with an arrow $i\to j$ such that, writing $k$ for the third agent,
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $u_i(X)$ is maximal among all $t$-feasible allocations.
\item Target $j$ does not admit repair, so $t_j\le H_j$.
\item Every improving part $P$ satisfies $v_j(P)<t_j$ and $v_k(P)<t_k$. For each $h\in\{j,k\}$ with $t_h\le H_h$, we have $v_h(X_k)\ge H_h$ and $v_h(X_k)>T_h$.
\end{enumerate}
\end{lemma}

\begin{proof}
\lead{Selecting the sources}
Apply Claim~\ref{cl:sweep} with the tie order of Section~\ref{sec:geometry}. If $S=\{i\}$, the point $X^i$ has the highest $i$-rank. This yields (i), since every $t$-feasible allocation is weakly dominated by a frontier point. We exclude the two remaining possibilities for $S$ before deriving (ii) and (iii).

Suppose $|S|\ge2$. For $h\in S$ call a bundle \emph{adequate} for $h$ if its value strictly exceeds $\ell_h=\min_{i\in S}u_h(X^i)$. For $h\notin S$, reaching $t_h$ suffices. No allocation is adequate for everyone. A frontier point weakly dominating it would beat all rank minima in Claim~\ref{cl:sweep}.

\lead{Holding the third utility fixed}
For $i\to j$ at $X^i$, there is no allocation $Y$ satisfying
\begin{equation}\label{eq:three-neighbor}
 u_i(Y)>u_i(X^i),\qquad Y_j\text{ adequate for }j,\qquad u_k(Y)\ge u_k(X^i).
\end{equation}
Otherwise choose such a $Y$ maximizing $u_j(Y)$. All three floors are met. Pass to a weakly dominating frontier representative, which preserves these conditions and the maximum. Only a tie $u_k(Y)=u_k(X^i)=\ell_k$ with $k\in S$ can prevent all three from being adequately served. The other required ranks beat their minima, so $r_k(Y)\le\min_{h\in S}r_k(X^h)\le r_k(X^i)$. The points are distinct because $u_i$ increased. Hence $Y$ ranks strictly earlier in this tie. An arrow involving $k$ would rank later, as would another $i\to j$ because $u_i(Y)>u_i(X^i)$. This forces $j\to i$. Lemma~\ref{lem:three-cross} now improves $i$ over $X^i$ and $j$ over $Y$ while preserving the common lower bound for $k$. This contradicts our choice of $Y$ in \eqref{eq:three-neighbor}.

\lead{Opposite arrows}
Write $F_i=X^i_k$. Every improving part at $X^i$ is inadequate for $j$, since otherwise $i$ could take its partner and $k$ keep $F_i$, giving \eqref{eq:three-neighbor}. If $F_i$ is adequate for $j$, we may also use the arrow $i\to k$ obtained by giving $F_i$ to $j$ and $X^i_j$ to $k$. The source still compares the same two bundles, and her own utility is unchanged. The redirected allocation is used only as an input to Lemma~\ref{lem:three-cross}, which imposes no floor on the new target.

If $j\notin S$, redirection is always possible. A repair would give \eqref{eq:three-neighbor}, hence $t_j\le H_j$. Only $F_i$ can reach $H_j$ in a partition into two improving parts and $F_i$.

Opposite arrows would make both sources adequate by Lemma~\ref{lem:three-cross}. If the third agent is still inadequately served, take the input giving her the smaller utility. It must be an original arrow, since redirection gives the third agent an adequate bundle. The crossing therefore satisfies \eqref{eq:three-neighbor} at that point. This rules out $|S|=2$. Indeed each source already points to the other source or can redirect to her, because the only alternative target lies outside $S$.

\lead{A three-cycle}
Three sources without opposite arrows form a cycle $i\to j\to k\to i$. Redirecting any edge would create an opposite pair, so no redirection is possible. For each source $h$, write $F_h$ for the third bundle at its chosen arrow. In particular $F_i=X^i_k$ and $F_k=X^k_j$. Put $x_h=u_h(X^h)$ for each source. Since $k\to i$ cannot be redirected, $v_i(F_k)\le\ell_i\le x_i$. By Lemma~\ref{lem:three-extension} choose an improving split $B_i,W_i$ at $X^i$ with $B_i$ disjoint from $F_k$.

We use this split twice. First we show that $B_i$ is valuable to $k$. Then we give $i$ its partner and preserve at least the value of $B_i$ for $k$.

Give $B_i$ to $i$ and $F_k$ to $j$. Agent $i$ is adequately served and $j$ keeps her bundle at $X^k$. If the remainder improved $k$ over $x_k$, this would give \eqref{eq:three-neighbor} at $X^k$ with source $k$, target $i$ and third agent $j$. Hence at most $x_k$ remains for $k$. Thus
\[
 v_k(B_i)\ge v_k(M\setminus F_k)-x_k=v_k(X^k_i)>x_k\ge\ell_k .
\]
As $v_j(W_i)\le\ell_j\le x_j$, Lemma~\ref{lem:three-extension} gives an improving part $W_j$ at $X^j$ disjoint from $W_i$. Giving $W_i,W_j$ to $i,j$ leaves $k$ value
\[
 \underbrace{v_k(F_i)}_{\ge\ell_k}+v_k(B_i)-\underbrace{v_k(W_j)}_{\le\ell_k}\ge v_k(B_i)>\ell_k,
\]
since $W_j$ is inadequate for $k$. This serves all three adequately, a contradiction.

\lead{What the two remaining agents must reject}
We have proved (i). At the maximizing point $X$ with arrow $i\to j$, write $k$ for the third agent. Any repair would improve $i$ above her maximum, so $t_j\le H_j$. In any improving split, neither part reaches $t_j$ for $j$, or $i$ could take its partner and $k$ keep $X_k$. Thus in the partition into these two parts and $X_k$, only $X_k$ can reach $H_j$. Give $X_k$ to $j$. If either part reached $t_k$ for $k$, giving that part to $k$ and its partner to $i$ would again contradict maximality. This rejection holds even if $t_k>H_k$. For either $h$ with $t_h\le H_h$ we obtain $v_h(X_k)\ge H_h\ge T_h$. If $H_h=T_h$, both parts have value strictly below $T_h$, so $X_k$ has value strictly above it.
This proves (ii) and (iii).
\end{proof}
\section{Preserving maximin share guarantees}\label{sec:feasibility}

Suppose the three agents can meet given fractions of their maximin shares. Can imposing both EF1 and global PO force a loss? At the obstruction in Lemma~\ref{lem:three-frontier} the source improves by taking either side of an improving split. The issue is which side leaves enough for \emph{both} other agents. We answer this by protecting a part of an MMS partition.

\begin{theorem}[MMS feasibility preservation]\label{th:preservation}
Fix three agents with arbitrary nonnegative additive valuations. For every $(\beta_1,\beta_2,\beta_3)\in[0,1]^3$, if some complete integral allocation satisfies $u_i\ge\beta_i\mu_i$ for all $i$, then some EF1 and globally PO allocation satisfies the same inequalities.
\end{theorem}

The theorem is conditional on feasibility, even when all three fractions are one. The proof works without knowing which agent will be the source. For one of the other agents we identify two disjoint bundles, either of which would suffice. This gives us a choice of which bundle to keep intact when improving the source.

\begin{lemma}[Avoiding one of two bundles]\label{lem:avoid}
Given an arrow and two disjoint bundles, some improving part avoids at least one of them.
\end{lemma}
\begin{proof}
Intersect both bundles with $X_i\cup X_j$ at the arrow $i\to j$. If one intersection is worth at most $u_i(X)$ to $i$, apply Lemma~\ref{lem:three-extension} to avoid it. Otherwise the first intersection and its complement in $X_i\cup X_j$ form an improving split, since the complement contains the second intersection.
\end{proof}

\pagebreak[3]
Keeping $G$ intact does not mean that $b$ will receive it. If $c$ needs $G$, we must still be able to serve $b$ from the complement. This explains the second requirement below.

\begin{lemma}[Reallocation after a split]\label{lem:screen}
Consider an arrow with source $i$ at $X$, and denote the other two agents by $b,c$ in either order. Suppose every improving part is worth less than $H_c$ to $c$. Suppose $b$ has two disjoint bundles, each of which can serve as $G$ in
\begin{equation}\label{eq:reserve}
 v_b(G)\ge r,\qquad
 \max\{v_b(P),v_b(Q)\}\ge r\quad\text{for every }P\sqcup Q=M\setminus G.
\end{equation}
Some allocation then gives $u_i>u_i(X)$, $u_b\ge r$ and $u_c\ge H_c$.
\end{lemma}
\begin{proof}
Choose an improving part $W$ disjoint from one such $G$ by Lemma~\ref{lem:avoid}. If $v_b(W)\ge r$, give $W$ to $b$, its partner to $i$ and the untouched bundle to $c$. The latter reaches $H_c$ since neither improving part does.

Otherwise give $W$ to $i$ and put $Q=M\setminus(G\cup W)$. Since $W$ falls short for $b$, \eqref{eq:reserve} applied to the cut $W,Q$ forces $Q$ to reach $r$. Thus $b$ can take either $G$ or $Q$. At least one reaches $H_c$ for $c$, since $W$ does not. Let $c$ choose and give $b$ the other bundle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:preservation}]
Suppose no eligible allocation meets the feasible floors $t_i=\beta_i\mu_i$. Since $t\le H$, Lemma~\ref{lem:three-frontier} gives a maximizing source $i$. Write $b,c$ for the other agents. Every improving part falls below $t_c\le H_c$ for $c$. Any two parts of an MMS partition for $b$ satisfy \eqref{eq:reserve} with $r=\mu_b$, since the complement of either has value at least $2\mu_b$. Lemma~\ref{lem:screen} improves $i$ while giving both other agents at least full MMS. This contradicts maximality among all $t$-feasible allocations, regardless of whether the new allocation is eligible.
\end{proof}

\begin{corollary}[Deterministic guarantee]\label{cor:det}
The optimal uniform MMS fraction for three agents under EF1 and global PO is $39/40$.
\end{corollary}
\begin{proof}
\emph{Lower bound.} Choose an MMS partition for each agent $i$. Its least valuable part to $i$ is worth $\mu_i$. Applied to these three partitions, the computer-assisted result of \citet[Theorem~1, part~3]{LZH26} gives an allocation with $u_i\ge(39/40)\mu_i$ for every $i$. Theorem~\ref{th:preservation} now gives an EF1 and globally PO allocation with the same guarantees.

\emph{Upper bound.} In the nine-good instance of \citet{FST21}, each agent has MMS $40$, yet every allocation gives some agent at most $39$. This rules out every larger fraction even without EF1 or PO.
\end{proof}
Theorem~\ref{th:three-prop} does not use either external bound.

\subsection{Floors above the maximin share}\label{sec:higher}

To guarantee $\tau_h$ on average over two equally likely draws, it suffices to give $h$ at least her minimax share $H_h$ in one draw and at least the balance $L_h=2\tau_h-H_h$ in the other. The largest part of an MMS partition is worth at most $V_h-2\mu_h$, so $H_h\le V_h-2\mu_h$. Consequently
\begin{equation}\label{eq:bounds-L}
 L_h=V_h-\mu_h-H_h,\qquad
 \mu_h\le L_h\le\tau_h\le H_h,\qquad L_h+H_h=2\tau_h .
\end{equation}

The same argument needs a stronger reserve at $L_h$. A bound of $(V_h-H_h)/2$ from halving the complement can fall short of $L_h$. We can do better because the protected bundle and \emph{any} cut of its complement form a three-way partition, whose smallest part is worth at most $\mu_h$.

\begin{lemma}[Two bundles for the lower floor]\label{lem:reserves}
Each agent $h$ has two disjoint bundles satisfying \eqref{eq:reserve} with $b=h$ and $r=L_h$.
\end{lemma}
\begin{proof}
Take the two largest parts of a partition attaining $H_h$. The smallest part is worth at most $\mu_h$, so even the middle part reaches $V_h-\mu_h-H_h=L_h$. For either choice of $G$, suppose both parts of some cut of its complement fall below $L_h$. The smallest part of this new three-way partition lies in the cut, so it is worth at most $\mu_h$. Since $v_h(G)\le H_h$, the other part of the cut is worth at least $V_h-\mu_h-H_h=L_h$, a contradiction.
\end{proof}

\begin{proposition}[Two low floors]\label{prop:low}
If $t\le H$ is feasible and $t_h\le L_h$ for at least two agents $h$, some eligible allocation meets $t$.
\end{proposition}
\begin{proof}
Otherwise Lemma~\ref{lem:three-frontier} gives a maximizing source $i$. One of the other agents, say $b$, has $t_b\le L_b$. Let $c$ be the remaining agent. Every improving part falls below $t_c\le H_c$ for $c$. Apply Lemma~\ref{lem:screen} with $r=L_b$ using Lemma~\ref{lem:reserves}. This improves $i$ and preserves all floors, contradicting the maximality of $i$.
\end{proof}

\pagebreak[3]
For the lottery we need two allocations with the high and low floors exchanged. The next corollary explains when a single arrow supplies both.

\begin{corollary}[Two eligible allocations from one arrow]\label{cor:corners}
Suppose $i$ is the source of an arrow at $X$, $u_i(X)\ge\mu_i$, and every improving part is worth less than $H_h$ to each other agent $h$. In the order $i,b,c$, two eligible allocations, possibly identical, meet the respective floors
\begin{equation}\label{eq:corners}
 (\mu_i,L_b,H_c),\qquad(\mu_i,H_b,L_c).
\end{equation}
Both give everyone full MMS and their uniform mixture meets both $\tau$ targets.
\end{corollary}
\begin{proof}
Apply Lemmas~\ref{lem:screen} and~\ref{lem:reserves} to the same arrow, first with reserves for $b$ and then with reserves for $c$. This proves feasibility of both vectors. Each has two low floors, one of which is $\mu_i\le L_i$. By Proposition~\ref{prop:low}, choose an eligible allocation for each vector. Both give everyone full MMS since $\mu_h\le L_h\le H_h$. In the uniform mixture of these same two allocations, each $h\in\{b,c\}$ receives at least $(L_h+H_h)/2=\tau_h$ in expectation by \eqref{eq:bounds-L}.
\end{proof}

Appendix~\ref{sec:extended-floor} uses \eqref{eq:reserve} at the largest available level up to $H_h$. In particular it treats the case of a feasible deterministic proportional allocation.
\section{Proportional lotteries with sharp MMS guarantees}\label{sec:pair-proof}

Fix the designated agent $a$ and list utilities in order $a,b,c$. Recall that $\tau_h=(V_h-\mu_h)/2$.

We first construct a pair of allocations for this designation. The difficulty arises when no allocation reaches $(\mu_a,\tau_b,\tau_c)$. This failure itself imposes structure. Once we set aside a suitable bundle for $a$, agents $b,c$ must agree on which side of \emph{every} cut of the remainder they accept. We will use this agreement to choose one cut for $b$ and another for $c$, then show that the resulting floors admit eligible realizations.

\begin{lemma}[Two allocations for each designated agent]\label{lem:conditional}
For every choice of $a$, a uniform choice between two eligible allocations, possibly identical, gives
\begin{equation}\label{eq:pair}
 u_a\ge\mu_a,\qquad u_h\ge\tfrac9{10}\mu_h\quad(h=b,c)
 \quad\text{in each draw},\qquad \E u_h\ge\tau_h\quad(h=b,c).
\end{equation}
At least one of $b,c$ receives full MMS in each draw.
\end{lemma}

\subsection{When one allocation or one arrow suffices}\label{sec:pair-cases}
Agent $h\in\{b,c\}$ accepts $P$ if $v_h(P)\ge\tau_h$. Call $P$ \emph{low} if both reject it. The first case is independent of feasibility of \eqref{eq:baseline}. If at any allocation $X$ with $u_a(X)\ge\mu_a$ there is an arrow from $a$ whose improving parts are all low, Corollary~\ref{cor:corners} proves Lemma~\ref{lem:conditional}, since $\tau_h\le H_h$. For the remaining cases we may therefore suppose that
\begin{equation}\label{eq:nonlow}
 \text{at every arrow from $a$ with $u_a(X)\ge\mu_a$, some improving part meets at least one $\tau$ target.}
\end{equation}

Suppose $t=(\mu_a,\tau_b,\tau_c)$ is feasible but has no eligible realization. Lemma~\ref{lem:three-frontier} gives a maximizing source. Source $a$ contradicts \eqref{eq:nonlow}. For any other source, Lemma~\ref{lem:screen} with an MMS partition of $a$ gives $a$ her full share, the remaining agent her minimax share and the source a strict improvement, contradicting maximality. Thus under \eqref{eq:nonlow} a feasible $t$ has an eligible realization. Using it twice gives the desired pair, since $\tau_h\ge\mu_h$.

\subsection{Agreement on the better part}\label{sec:recut}

Suppose no allocation meets $(\mu_a,\tau_b,\tau_c)$. In any MMS partition of $a$, each of $b,c$ accepts at least one part, since $H_h\ge\tau_h$. If they accepted distinct parts, $a$ could take the third. Their two nonempty sets of accepted parts must therefore be the same singleton. The two others are low and each is worth at least $\mu_a$ to $a$.

Let $\mathcal P$ consist of the bundles that belong to a disjoint pair of low bundles both worth at least $\mu_a$ to $a$. As usual, two labeled parts may both be empty. For any $P\in\mathcal P$, set $P$ aside for $a$ and cut $M\setminus P$ in any way. In the partition formed by $P$ and the two sides, each of $b,c$ must accept some part and both reject $P$. Distinct choices would again be feasible. Hence exactly one side is accepted by both and the other is low. This argument applies even when the cut bears no relation to the MMS partition of $a$.

For $h=b,c$ take the best two-way maximin share after setting aside such a bundle.
\begin{equation}\label{eq:pz}
 p_h=\max_{P\in\mathcal P}\ \max_{W\sqcup W'=M\setminus P}
           \min\{v_h(W),v_h(W')\},\qquad
 z_h=V_h-p_h-\min\{p_h,\mu_h\}.
\end{equation}
We give $h$ her best low side in one draw. In the other draw she gets the accepted side of the other agent's cut. The maxima $p_b,p_c$ may come from different bundles $P$ as well as different cuts. We therefore need a lower bound $z_h$ on the accepted side that holds for \emph{every} cut in \eqref{eq:pz}.

The low side must also meet the ex post guarantee. If $p_h<9\mu_h/10$, removing either low part of an MMS partition of $a$ would destroy every two-way split reaching this threshold for $h$. The following fact will rule this out once we bound the values of the removed parts.

\begin{lemma}[Repartition after removing a small bundle]\label{lem:repart}
For a nonnegative additive valuation with three-way MMS $s$, let $P,Q$ be disjoint bundles each worth less than $9s/10$. At least one of $M\setminus P$ and $M\setminus Q$ splits into two parts each worth at least $9s/10$.
\end{lemma}

This follows from \citet[Lemma~F.2]{Zhou26} with rows $P,Q,M\setminus(P\cup Q)$ and MMS columns. Removing the third row cannot work since the first two together are worth less than $18s/10$. See also \citet[Theorem~17]{FN22} and \citet[Lemma~3.6]{BF26}. We give a short proof for these two rows.

\begin{proof}
The premise implies $s>0$. Scale to $s=10$. Use an MMS partition as three columns. Scale the goods in each column by a common factor at most one so that the column sums to ten. This preserves both strict upper bounds on the rows, and any successful split still works at the original values. Let $x_i,y_i$ be the values of $P,Q$ in column $i$. Each row sums to less than nine.

If both deletions fail, every entry exceeds one. Indeed, if $x_i\le1$, removing $P$ leaves at least nine in column $i$ and more than eleven in the other two together. Further,
\[
                 |x_i-y_j|>2\qquad (i\ne j).
\]
Otherwise, say $x_i\le y_j\le x_i+2$. Remove $P$ and add $Q$'s portion of column $j$ to the remainder of column $i$. The resulting bundle is worth $10-x_i+y_j\in[10,12]$, leaving more than nine since the complement of $P$ is worth more than $21$. The opposite order is symmetric.

Both row minima lie in $(1,3)$, so they must occur in the same column. Each entry outside that column exceeds the opposite minimum by more than two, so it exceeds three. It is also below five, since the other entries in its row exceed one and three and the row sums to less than nine. Two such entries in different rows and different columns contradict the displayed inequality.
\end{proof}

We can now bound both sides of every cut in one statement. The observation that makes the two cuts compatible is that the set-aside bundle can itself occur as the low side of another cut.

\begin{lemma}[Two ranges of values]\label{lem:gap}
For every $P\in\mathcal P$ and every cut of $M\setminus P$, the low side is worth at most $p_h$ and the accepted side at least $z_h$ to each $h=b,c$. Moreover,
\begin{equation}\label{eq:pz-bounds}
 \tfrac9{10}\mu_h\le p_h<\tau_h<z_h,\qquad p_h+z_h\ge2\tau_h\qquad(h=b,c).
\end{equation}
\end{lemma}
\begin{proof}
The low side is bounded by $p_h$ by definition. To bound $P$ itself, set aside its disjoint low partner instead. Cutting off $P$ makes it the low side of this new cut, so $v_h(P)\le p_h$ as well. In the original partition the smaller of the two rejected bundles is the smallest of all three, hence worth at most $\mu_h$. Together the rejected bundles cost at most $p_h+\min\{p_h,\mu_h\}$, leaving at least $z_h$. Finiteness gives $p_h<\tau_h$, while $p_h+z_h\ge V_h-\mu_h=2\tau_h$ yields $z_h>\tau_h$.

If $p_h<9\mu_h/10$, take the two low parts of an MMS partition of $a$. Both fall below $9\mu_h/10$ for $h$. Lemma~\ref{lem:repart} leaves a cut reaching this threshold on both sides after setting aside one of them, contrary to the definition of $p_h$.
\end{proof}

\subsection{Implementing the complementary guarantees}\label{sec:two-draws}

Take a cut attaining $p_b$. Give $P$ to $a$, the low side to $b$ and the accepted side to $c$. Repeating this with a cut attaining $p_c$ proves feasibility of
\begin{equation}\label{eq:skew}
 (\mu_a,p_b,z_c),\qquad(\mu_a,z_b,p_c).
\end{equation}
The higher floor $z_h$ may exceed $H_h$. To verify the repair condition in Lemma~\ref{lem:three-frontier}, call a bundle \emph{high} if it reaches $z_b,z_c$ for $b,c$, respectively.

\newpage
\begin{claim}\label{cl:high-part}
Suppose \eqref{eq:baseline} is infeasible. Consider an arrow with source $i$ at $X$ satisfying
\begin{equation}\label{eq:high-source}
 u_i(X)\ge\mu_a\ \text{ if }i=a,\qquad
 u_i(X)\ge p_i\ \text{ if }i\in\{b,c\}.
\end{equation}
There is a high improving part unless $i=a$ and every improving part is low.
\end{claim}
\begin{proof}
By Lemma~\ref{lem:avoid} choose an improving part $W$ disjoint from one of the two low parts $P$ of an MMS partition of $a$. Cut $M\setminus P$ at $W$. If $i=b$ or $c$, then $v_i(W)>p_i$, so $W$ is high by Lemma~\ref{lem:gap}.

For $i=a$, suppose $W$ is not high. Then it is low by Lemma~\ref{lem:gap}. Since $W$ avoids $P$ and $v_a(W)>\mu_a$, the pair $W,P$ certifies $W\in\mathcal P$. Cut $M\setminus W$ into the partner of $W$ and the untouched bundle $F$ at the arrow. The accepted side is high. If it is the partner, we are done.

Otherwise $F$ is high and stays fixed for \emph{every} improving split at this arrow. If either $b$ or $c$ accepted a part of any such split, give her that part, its partner to $a$ and $F$ to the other agent. This meets \eqref{eq:baseline}, a contradiction. Thus every improving part is low.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:conditional}]
Section~\ref{sec:pair-cases} settles the case of an arrow from $a$ with only low improving parts and the case of a feasible baseline. We are left with \eqref{eq:nonlow} and an infeasible baseline.
Fix either feasible vector $t$ in \eqref{eq:skew}. Since $z_h>\tau_h>p_h$, every source at a $t$-feasible allocation satisfies \eqref{eq:high-source}. At every $t$-feasible allocation, every arrow has a high improving part by Claim~\ref{cl:high-part} and \eqref{eq:nonlow}. For a target $j\in\{b,c\}$ give her that part, its partner to the source, and leave the third bundle in place. This is a repair since $t_j\le z_j$. A target $a$ needs no repair hypothesis since $t_a=\mu_a\le H_a$.

If no eligible allocation met $t$, Lemma~\ref{lem:three-frontier}(iii) would give an arrow whose improving parts miss both other floors. Even if the target is $a$, at least one of the two nonsources is in $\{b,c\}$ and the high part meets her floor. This contradicts (iii). Thus both vectors have eligible realizations. Each gives full MMS to $a$ and the high recipient. By \eqref{eq:pz-bounds} the remaining agent receives at least $9/10$ of MMS, and each $h=b,c$ averages at least $(p_h+z_h)/2\ge\tau_h$.
\end{proof}
\subsection{The cost of proportionality in expectation}\label{sec:upper}

The following upper bound uses the valuations and the bundle implication of \citet[Lemmas~1 and~2]{BFtruth}. We apply that implication at a single profile. The common valuation of $n-1$ agents lets us bound the value of the remaining bundle by summing their proportionality constraints.

\begin{proposition}[Upper bound under proportionality]\label{prop:upper}
For each fixed $n\ge3$ and each $\gamma>9/10$ there is a strictly positive additive instance with a designated agent $a$ on which the following requirements are incompatible. In every outcome $a$ gets strictly more than $8\mu_a/9$ and every other agent $h$ gets at least $\gamma\mu_h$. In expectation each $h\ne a$ gets at least her proportional share. This holds for arbitrary support and without EF1 or PO.
\end{proposition}
\begin{proof}
Choose $0<\delta<\min\{1,10-9/\gamma\}$. On eight goods and $n-3$ additional goods give $a$ valuation $w$ and all other agents the same valuation $v$,
\[
\begin{array}{c|rrrrrrrr|c}
 &1&2&3&4&5&6&7&8&\text{each additional good}\\ \hline
 w&3&3&3&7&1&1&5&4&9\\
 v&3&3&3&7&1&1&6&6-\delta&10
\end{array}
\]
Write $\bar v$ for $v$ with the eighth value restored to six. Since $w(M)=9n$, agent $a$ has MMS at most nine. She attains nine with $3+3+3$, $7+1+1$, $5+4$ and the additional singletons. The other MMS is $10-\delta$, attained by $7+3$, $6+3+1$, $(6-\delta)+3+1$ and the additional singletons. Indeed, if every part exceeded $10-\delta$, its integral $\bar v$-value would be at least ten. Their sum is $10n$, so each would equal ten, leaving the part containing good eight at precisely $10-\delta$ under $v$.

Let $Y$ be the bundle of $a$ in any admissible outcome. Since $w(Y)>8$ and $w$ is integral, $w(Y)\ge9$. Each other agent receives $v$-value at least $\gamma(10-\delta)>9$, hence $\bar v$-value at least ten. These are exactly the thresholds of \citet[Lemma~2]{BFtruth}, which imply $v(Y)\ge10$.

\newpage
We verify the implication directly. The perturbation $\delta$ makes the proportional share strictly less than ten while the strict inequality $\gamma>9/10$ still forces all other agents to reach ten in the integral valuation $\bar v$. Since $\bar v(M)=10n$,
\[
 9\le w(Y)\le\bar v(Y)\le10 .
\]
Good~8 loses two units from $\bar v$ to $w$, so it cannot lie in $Y$. If $\bar v(Y)=9$, good~7 is excluded too, as is every additional good. This leaves only $Y=\{1,2,3\}$ or $Y=\{4,5,6\}$.

Of the $n-1$ other agents, at least two receive none of the $n-3$ additional goods. Their disjoint bundles each require at least ten from the remaining core goods, whose total $\bar v$-value is $21$. Each must therefore be worth ten or eleven. The two possible lists are $(7,1,1,6,6)$ and $(3,3,3,6,6)$. In the first, two large entries already reach twelve and one with both ones gives at most nine. In the second every sum is divisible by three.

Thus $v(Y)=\bar v(Y)=10$ in every outcome. Summing proportionality for the other $n-1$ agents gives
\[
 10=\E v(Y)=v(M)-\sum_{h\ne a}\E u_h
 \le \frac{v(M)}n=10-\frac{\delta}{n}.
\]
This contradiction proves the proposition.
\end{proof}

\subsection{Averaging the roles and reducing the support}\label{sec:average-roles}
Averaging over designations will turn the conditional targets into proportional shares. We can then discard the designations. The requirement that at least two agents receive full MMS can be checked on each surviving allocation separately.

\begin{proof}[Proof of Theorem~\ref{th:three-prop}]
Choose $a$ uniformly, then draw uniformly from the pair in Lemma~\ref{lem:conditional}. For a fixed agent $i$, two of the six positions designate her and guarantee $\mu_i$ each. The other four come in two pairs, each with sum at least $2\tau_i$. Hence
\[
 \E u_i\ge\frac{2\mu_i+4\tau_i}{6}=T_i .
\]
Apply Claim~\ref{cl:support} to the three own utilities. It reduces the six equally likely positions to at most three outcomes without decreasing any expectation. The new weights need not preserve the conditional pairs, but every surviving outcome still satisfies all ex post guarantees.

To see that the support bound is tight, consider one good valued positively by all three agents. Each must win with probability at least $1/3$, so three outcomes are necessary. For the MMS bound, take $n=3$ in Proposition~\ref{prop:upper}. It rules out any fraction $\gamma>9/10$, since such a fraction for all agents entails strictly more than $8\mu_a/9$ on the positive instance there. This proves both sharpness statements.
\end{proof}

Appendix~\ref{app:fixedpair} considers the cost of prescribing the two full-MMS recipients in advance.
\clearpage
\section{Extensions and open questions}\label{sec:discussion}
\subsection{What changes when we vary the guarantee?}
\lead{The role of the efficiency benchmark}
Theorem~\ref{th:boundary} rules out a uniform coefficient below one on $D_i$ under integral PO. The market rounding satisfies $D_i\le d_i^{\rm out}$, so its upper bound passes to the best outside good. A bound in terms of a potentially larger allowance need not imply the shortfall bound. Theorem~\ref{th:outside-envy} gives sharp coefficients under fPO even after subtracting expected positive envy from $d_{ij}+d_i^{\rm out}$. Its lower bound uses a fractional trade. Under integral PO, can one guarantee $d_{ij}+\beta d_i^{\rm out}$ for a single $\beta<1$? Section~\ref{app:concave} gives an instance-dependent factor. Proposition~\ref{prop:tails} bounds the probability of large residual envy for the market rounding.

\lead{The cost of fractional efficiency}
Theorem~\ref{th:fpo-gap} gives two sharp comparisons. Requiring fPO in every EF1 outcome can cost $(n-1)/n$ of a largest good in expected utility relative to PROP. Even if agents share a strict order on all bundles, meeting PROP over $\F$ can require probability arbitrarily close to $(n-1)/n$ on outcomes that fail fPO.

\lead{Full maximin shares for designated agents}
In Theorem~\ref{th:three-prop}, the two agents who obtain full MMS can vary with the draw. If a deterministic proportional allocation exists, even without EF1 or PO, Corollary~\ref{cor:prop-mms} gives a lottery over at most two eligible allocations, each giving \emph{all three} agents their MMS, with proportional expectations. A different restriction arises in the conditional construction of Section~\ref{sec:pair-proof}. If we prescribe $b,c$ in advance, require full MMS for both in every draw and require $\E u_h\ge\tau_h$ for $h=b,c$, the best uniform guarantee for $a$ falls to $6/7$ of her MMS (Theorem~\ref{th:six-seven}).

\subsection{Two questions left by the three-agent theorem}
\lead{Stronger ex ante fairness at fixed population}
For each of three agents $i$, write $j,k$ for the others. Theorem~\ref{th:three-prop} controls the sum of $i$'s two expected comparisons. Write $U_i=\E_\mu u_i(A)$ for a lottery on $\F$ with proportional expectations. The additional requirement for ex ante EF is
\[
 3(U_i-T_i)\ \ge\
 \left|\E_\mu\big[v_i(A_j)-v_i(A_k)\big]\right|
 \qquad\text{for every }i .
\]
Indeed, two numbers are both nonnegative exactly when their sum is at least the absolute value of their difference. Apply this fact to $\E_\mu\Delta_{ij}$ and $\E_\mu\Delta_{ik}$, using \eqref{eq:row}. Under ex ante EF, an agent who obtains her share exactly must therefore value the other two bundles equally in expectation. Any surplus permits three times that surplus in imbalance. Differences of opposite signs across draws can cancel before we take the absolute value. Can one balance these comparisons over $\F$ for every three-agent instance, even without requiring any MMS floor? More generally, the two-agent result of \citet{Aziz26} and Theorem~\ref{th:main} place the smallest number of agents in a counterexample between three and five.

\lead{More agents at fixed ex ante fairness}
Join two agents if both value at least two of the same goods positively. Components of size at most three suffice for ex ante PROP with EF1 and global PO (Appendix~\ref{sec:prop-components}). A good can still be valued in several components. A random priority order assigns it to the first interested component and also certifies global PO. Local PO gives each contested good to an agent who values it. An agent in another component can value at most one good in that recipient's bundle, which gives EF1 across components. The MMS floors concern the goods received locally. Combining the lotteries may require more than three outcomes, but Proposition~\ref{prop:support-n} reduces the support to at most $n$ while preserving proportionality.\par

For unrestricted instances the proportionality question remains open from four agents onward. Consider the last step of Lemma~\ref{lem:three-cross} when both reservations need extending. Across the two candidates the remainders have total value $u_k(X)+u_k(Y)$ to the third agent, so one candidate protects her lower bound. With four agents, separate averages for the two remaining agents could favor different candidates. How can one protect both in the same allocation?\par

\lead{Formalization}
The accompanying Lean~4 files include a guide matching the numbered results to their formal statements. Three applications take a cited theorem as an explicit input. These are the lower bound in Corollary~\ref{cor:det}, the two-agent case of Corollary~\ref{cor:prop-components-three}, and the upper bounds in Theorem~\ref{th:fpo-gap}. The formalization checks the applications and verifies the nine-good instance for the upper bound in Corollary~\ref{cor:det} directly.
\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\raggedright

\endgroup
\clearpage
\appendix
\section{Further properties of the sixteen originals}\label{app:five}

The observer's purchases determine how small the original goods have to be. The welfare comparison then sets the bonuses. We derive these choices for the construction of Section~\ref{sec:negative}, using $A_*=59T$ throughout, and give three allocations that each pass two of its three tests.

\subsection{How the observer constrains the sizes}

Write $\sigma_q=\sigma(q)$. With five agents the purchase estimate uses $5\sigma_s\le4\sigma_b$ and
\[
 \sigma(G)+4.6\sigma_b-\sigma_s+4\xi<4 .
\]
The term $-\sigma_s$ credits the good that can be offered for $b$. Since $\sigma(gxs)=\sigma(B_0h)=\sigma(gYh)=1$, we have $\sigma(G)=2+8\sigma_b+\sigma_f+\sigma_z$ and $\sigma_Y=8\sigma_b-\sigma_g$. Combining the purchase estimate with $\sigma(fxY)>1$ gives
\[
 2\sigma_g-8\sigma_b<\sigma_f-\sigma_s<2-12.6\sigma_b-\sigma_z-4\xi .
\]
The displacement conditions $\sigma_g>1-4\sigma_b$ and $\sigma_z>1-5\sigma_b$ therefore require $8.4\sigma_b>1+4\xi$. We take the first multiple of $.001$ above this threshold, $.120$, and the smallest admissible $\sigma_g,\sigma_z$. The interval for $\sigma_f-\sigma_s$ is then $(.082,.0866)$. Taking $\sigma_s=.095$ and $\sigma_f=.178$ also leaves $\sigma(xz)=.785$, small enough for the joint placement.

\subsection{The capacity tests and their size version}\label{app:five-max}

To apply Lemma~\ref{lem:five} to the size constraints in Appendix~\ref{app:packing}, fix any set $J$ of agents. Allow sizes strictly below one for everyone and size exactly one only for agents in $J$. The rule of Lemma~\ref{lem:five} applies, with its top three tests replaced in order by $2\in J$, $3\in J$ and $1\in J$. Indeed, all strict size comparisons in the proof are unchanged. Its only substitutions at size one compare $gxs$ with $gYh$ at agent~3 and $gYh$ with $B_0h$ at agent~2. Each pair is admitted or excluded together, as required. For the utility version, the values of $gxs,gYh$ to~3 above $t$ are $R+Q-A_*-145$ and $R+T-3399$. Equating them gives $Q=A_*+T-3254$.

\lead{The bonus levels}
The values $60,125,185$ reflect two margins in the proof of Lemma~\ref{lem:five}. To see them, write $\alpha,\gamma,\alpha+\gamma$ for these three entries throughout the bonus table, including $D+\gamma$ at $a$. The cycle sums in order $R_0,R_-,R_1,R_2$ become
\[
  6-\alpha,\qquad 5,\qquad 2-\alpha,\qquad 2+2\gamma .
\]
Matching the low-utility gap to the increase $\alpha-1$ gives $Q=\alpha T+O(1)$ after adjusting the offsets. The leading bound on the weighted sum is then $6-\alpha+4\alpha/n$, negative for $n\ge5$ once $\alpha>30$. This sign test concerns the weighted sum alone. We use $\alpha=60$. In the $fxz$ case without $Y$ at~3 or $h$ at~2, the welfare bound is $2\alpha-\gamma-3$. Taking $\gamma=125$ puts this below $-1$. The maximum gain $\alpha+\gamma-2=183$ is smaller than either individual displacement cost below by more than one.

\lead{The split into eight copies}
If two substitutions separately displace $l_1,l_2$ copies of $b$ at~2 and together displace $l_{12}$, their separate losses sum to the joint loss plus $400(l_1+l_2-l_{12})$. Here $(l_1,l_2,l_{12})=(5,4,8)$. For a prescribed joint loss of one, splitting the separate losses as evenly as integrality permits gives $200,201$. This fixes the two net gains $5\cdot400-200=1800$ and $4\cdot400-201=1399$ used in Section~\ref{sec:five-proof}.

\subsection{Three allocations witnessing the three tests}\label{app:five-witness}
\begin{figure}[!ht]
\centering
\begin{minipage}{.42\linewidth}
\centering
\begin{tikzpicture}[every node/.style={font=\small},vertex/.style={circle,draw=ink,inner sep=1.7pt,minimum size=5.8mm},>={Stealth[length=2mm]}]
\node[vertex] (o) at (0,0) {$o$};
\node[vertex] (b) at (1.95,0) {$2$};
\node[vertex] (c) at (3.95,.75) {$3$};
\node[vertex] (a) at (3.95,-.75) {$1$};
\draw[->,plum,thick] (o) -- node[above] {$K$} (b);
\draw[->,sea,thick] (b) -- (c);
\draw[->,sea,thick] (c) -- (a);
\draw[->,sea,thick] (a) -- (b);
\node[sea] at (3.28,0) {$L$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.56\linewidth}
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Example draw & $L$ & $K$ & $P$\\
\midrule
Baseline & $-54$ & $+$ & $+$\\
High utility at 2 & $252$ & $-$ & $+$\\
Low utility at 1 & $5$ & $+$ & $-$\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{Any two tests can be met strictly by one EF1 and PO allocation of the same five-agent instance. The signs of $K,P$ refer to the particular allocations in the figure (proved below).}\label{fig:five}
\end{figure}
For $n=5$, choose the originals as in Table~\ref{tab:five}. Distribute the small goods to achieve the following utility vectors, given as deviations from $t$ in the order $(1,2,3,a,o)$. Write $\zeta=A_*+2$ and $b_*=(B-10199)/5$.
\begin{center}
\begin{tabular}{@{}llrrr@{}}
\toprule
Row & $u-t\one$ & $L$ & $K$ & $P$\\
\midrule
$R_0$ & $(-D,-D,-D,4D,-D)$ & $-54$ & $3696$ & $b_*-D$\\
$R_2$ & $(0,T,0,0,183-T)$ & $252$ & $4065-2T$ & $b_*+T$\\
$R_-$ & $(-\zeta,-\zeta,-\zeta,4\zeta-1,-\zeta)$ & $5$ & $3696$ & $b_*-\zeta$\\
\bottomrule
\end{tabular}
\end{center}
The deviation sums are $0,183,-1$, precisely the respective values of $W$. Each target covers its original bundle, and each shortfall is a multiple of $\delta$. Hence each allocation uses exactly the available supply. Formula~\eqref{eq:five-pi} gives $K=(183-T)-T+3882$ in the second row. By \eqref{eq:five-share} and $A_*=59T$, we have $T<b_*<\zeta-3696$. Thus the sign triples $(L,K,P)$ are $(-,+,+)$, $(+,-,+)$ and $(+,+,-)$, respectively. Replacing $P$ by $J$ preserves its signs in all three rows.

No one envies $o$, who receives only small goods and has minimum utility. Any other bundle is worth at most $9Q$ above its holder's utility to any agent, and the utility spread is at most $5\zeta$. Every original is worth more than $.031t$, so deleting one suffices.

For global PO, consider any dominating allocation. Its total gain is below $9Q+1$, so all new utilities remain in $I$. Its originals fit those utilities. Lemma~\ref{lem:five} gives $W\le183$, ruling out a strict improvement on $R_2$. Starting from $R_0$ or $R_-$, no agent can gain more than $184$. Thus neither of the two higher rows fits at the new utilities and $W\le0$. This settles $R_0$. Starting from $R_-$, the remaining possible gain is at most one, so agent~1 stays below $t-A_*$. Now even $R_0$ is unavailable, giving $W\le-1$. In particular any two of $\E L,\E K,\E P$ can be made strictly positive by an eligible allocation, although all three cannot be nonnegative even under a lottery.
\clearpage
\section{Two necessary packing conditions}\label{app:packing}
The sizes of the sixteen originals allow a strict packing into four bundles. In $R_-$ the nonempty bundles have sizes $.905,.960,.922,.752$. Giving some agents the option to reach size one increases the maximum welfare. We give two necessary conditions for such counterexamples in a general scaling regime.

\begin{proposition}[Packing conditions]\label{prop:packing}
Fix $n\ge2$, a finite set $G$ and sizes $\sigma_g>0$ with $\sigma(G)=\sum_{g\in G}\sigma_g<n$. As $t\to\infty$, suppose $v_i(g)=t\sigma_g+o(t)$ on $G$ and the remaining $k$ goods have common value $\delta>0$, where $\delta=o(t)$ and $k\delta=(n-\sigma(G))t+o(t)$. If arbitrarily large $t$ admit no ex ante EF lottery over EF1 and PO allocations, then $G$ packs into $n-1$ bundles of size strictly below one. If also $v_i(g)\in\delta\Z$ on $G$, some subset of $G$ has size exactly one.
\end{proposition}

We prove Proposition~\ref{prop:packing} by constructing an ex ante EF lottery over EF1 and PO allocations whenever either condition fails. Write
\[
 c_r=\min_{G=S_1\sqcup\cdots\sqcup S_r}\max_j\sigma(S_j),
 \qquad \sigma(S)=\sum_{g\in S}\sigma_g ,
\]
allowing empty parts. The first construction applies when $c_{n-1}\ge1$ and allows real values. The second uses the lattice assumption when $c_{n-1}<1$ and no subset has size one.

\subsection{Permuting capacities}
Fix positive capacities $a_1,\ldots,a_n$ summing to $n$, none equal to a subset size. Suppose some partition of $G$ satisfies $\sigma(S_i)<a_i$ for all $i$. Draw a uniform permutation $a^\omega$ of these capacities and choose a partition $S^\omega$ maximizing $\sum_i v_i(S_i^\omega)$ subject to $\sigma(S_i^\omega)<a_i^\omega$. Put
\[
 W_\omega=k\delta+\sum_i v_i(S_i^\omega),\qquad
 D_{ij}=\E_\omega\big[v_j(S_j^\omega)-v_i(S_j^\omega)\big].
\]
We have $W_\omega=nt+o(t)$ and $D_{ij}=o(t)$. All estimates are uniform since $G$ and $n$ are fixed.

\lead{Expected comparisons}
For any permutation $\pi$ of the agents, giving $i$ the bundle $S_{\pi(i)}^\omega$ is feasible under the permuted capacities $(a_{\pi(i)}^\omega)_i$. These have the same law as $a^\omega$. Comparing with the optimum under those capacities and averaging gives
\[
 \sum_i D_{i,\pi(i)}
 =\E_\omega\sum_i\big[v_i(S_i^\omega)-v_i(S_{\pi(i)}^\omega)\big]\ge0 .
\]
Taking $\pi$ to be a single cycle shows that the edge lengths $D_{ij}$ have no negative cycle. As in the standard potential argument for envy-free transfers \citep{HS19}, shortest distances $z_i$ from a fixed vertex satisfy
\[
 z_i-z_j+D_{ij}\ge0,\qquad z_i=o(t).
\]
Since small goods have a common value, $\E\Delta_{ij}=\E[u_i-u_j]+D_{ij}$. It therefore suffices to realize expected utility differences $z_i-z_j$ using the available small goods.

\lead{Global efficiency}
Any completion of $S^\omega$ with $u_i=ta_i^\omega+o(t)$ for every $i$ is PO for all sufficiently large $t$. Indeed, every allocation has total welfare $nt+o(t)$, so a dominating allocation could raise each utility by at most $o(t)$. Its original bundles would have sizes at most $a_i^\omega$, hence strictly below them since no capacity is a subset size. A strict welfare gain would then contradict the choice of $S^\omega$, as the small goods contribute $k\delta$ in every allocation.

\subsection{Unequal capacities and real values}
Let $s=\min_j a_j$. Suppose the capacities are not all equal and that in every feasible partition each position $j$ with $a_j>s$ receives a good of size greater than $a_j-s$. This good will cover the utility gap to the lowest position. The remaining issue is to realize the expected differences while keeping agents at the lowest positions within one small good of each other.

Center $z$ by subtracting its mean. Write $d_i^\omega=a_i^\omega-1$ and $R=\sum_i(a_i-1)^2>0$. Symmetry gives
\[
 \E d^\omega=0,\qquad
 \E\big[d^\omega(d^\omega)^\top\big]
 =\frac{R}{n-1}\left(I-\frac{\one\one^\top}{n}\right),
\]
since the second matrix has constant diagonal $R/n$, constant off-diagonal entries and zero row sums. Vary the scale of the capacity differences with the permutation, setting
\[
 b_i^\omega=\frac{W_\omega}{n}
   +\left(t+\frac{n-1}{R}\sum_j d_j^\omega z_j\right)d_i^\omega .
\]
These targets sum to $W_\omega$, agree at equal capacities and satisfy $b_i^\omega=ta_i^\omega+o(t)$. The matrix identity gives $\E b_i^\omega=\E W_\omega/n+z_i$.

Fix $\omega$ and omit superscripts. Each deficit $b_i-v_i(S_i)$ is positive and of order $t$ by strict feasibility. Write $x_i=(b_i-v_i(S_i))/\delta$, so $\sum_i x_i=k$. Choose $h$ with $a_h>s$ and draw a single uniform $U\in[0,1)$. Allocate the small goods in counts
\[
 q_i=\fl{x_i+U}\quad(i\ne h),\qquad q_h=k-\sum_{i\ne h}q_i .
\]
Each count has mean $x_i$ and error at most $n-1$, so all are positive for large $t$ since $\delta=o(t)$. Thus the lottery is ex ante EF and each outcome is PO by the preceding arguments.

Every agent values bundle $j$ at $ta_j+o(t)$. If $a_j>s$, deleting the stipulated good leaves value below $ts$ by a linear margin. The same holds upon deleting any original good at a lowest position. If a lowest position holds only small goods, higher positions do not envy it. All agents at lowest positions share a target $b$ and their utilities lie in
$(b+(U-1)\delta,b+U\delta]$.
They value a bundle of small goods exactly as its owner does, so one deletion suffices. This proves EF1.

\lead{Choosing the capacities when $c_{n-1}\ge1$}
If $c_n<1$, take one capacity $1+(n-1)\alpha$ and $n-1$ capacities $1-\alpha$. Choose $\alpha>0$ small enough that $1-\alpha>c_n$ and $n\alpha<\min_g\sigma_g$, avoiding the finitely many values that make a capacity a subset size. The high position cannot be empty, since otherwise $c_{n-1}<1$. Any good there suffices.

Suppose now that $c_n\ge1$. Among all partitions into $n$ parts choose one whose decreasingly sorted loads $(\ell_1,\ldots,\ell_n)$ are lexicographically least. Since $\sigma(G)<n$, there is a unique $\theta>\ell_n$ with
\[
 \sum_j\max\{\ell_j,\theta\}=n .
\]
We have $\theta\le1\le\ell_1$. Let $r$ count the loads at least $\theta$, so $1\le r<n$, and let $m_*$ be the largest subset size strictly below $\theta$. Set
\[
 a_j=\ell_j+\alpha\quad(j\le r),\qquad
 a_j=s=\theta-\frac{r\alpha}{n-r}\quad(j>r).
\]
By finiteness we may take $\alpha>0$ so small that $m_*+\alpha<s$ and no subset size lies in any $(\ell_j,\ell_j+\alpha]$ for $j\le r$. These capacities admit the chosen partition and avoid all subset sizes.

In any feasible partition each high load is at most its prescribed $\ell_j$ and every low load is below $\theta$. All high loads must attain their bounds. Otherwise the first $r$ sorted loads would be coordinatewise at most $(\ell_1,\ldots,\ell_r)$ with a strict decrease somewhere, contradicting lexicographic minimality. Let $d$ be the smallest low load. Every good $g$ in a high position $j$ satisfies $\sigma_g\ge\ell_j-d$. Indeed, moving a smaller good to the position of load $d$ would leave both loads below $\ell_j$, preserving all larger loads and reducing the multiplicity of $\ell_j$ in the original sorted vector. Hence
\[
 \sigma_g\ge\ell_j-d\ge\ell_j-m_*>\ell_j+\alpha-s=a_j-s .
\]
This gives the required deletion at every high position and proves the first condition.

\subsection{Equal capacities on the lattice}
Suppose $c_{n-1}<1$, no subset has size one and $v_i(g)\in\delta\Z$ for all original goods. Use $a_i=1$ throughout and fix a maximizing partition $S$. The shortest distances $z_i$ above, taken without centering, belong to $\delta\Z$. Write $W=k\delta+\sum_i v_i(S_i)$ and divide
\[
 (W-\textstyle\sum_i z_i)/\delta=nq+r,\qquad q,r\in\Z,\quad 0\le r<n .
\]
Choose a uniform $r$-element subset $J$ of agents and use small goods to reach
\[
 u_i=z_i+q\delta+\delta\one_{\{i\in J\}} .
\]
The targets sum to $W$ and equal $t+o(t)$. Strict feasibility and the lattice assumption ensure that each agent needs a positive integer number of small goods. Global PO follows as before. Finally,
\[
 \Delta_{ij}=z_i-z_j+D_{ij}
 +\delta\big(\one_{\{i\in J\}}-\one_{\{j\in J\}}\big).
\]
The first three terms sum to a nonnegative number and the last term has mean zero and magnitude at most $\delta$. The lottery is therefore ex ante EF, and removing one small good suffices in every realized comparison. This completes the proof of Proposition~\ref{prop:packing}.

\subsection{Which comparisons must a separator use?}\label{app:forced-path}

A cycle cancels all common values. We now show when any proof by a weighted sum of comparisons must also use a path, and how to identify its endpoints from a welfare maximum. Use the scaling assumptions of Proposition~\ref{prop:packing}, without the lattice assumption. Call an agent's original bundle \emph{empty} if it has size zero and \emph{full} if it has size one.

\begin{claim}[A necessary path]\label{cl:forced-path}
For all sufficiently large $t$, consider any welfare-maximizing partition of the originals subject to size at most one per bundle. Suppose it has both empty and full bundles. Any nonnegative weighting of comparisons that is strictly negative on every EF1 and PO allocation has a directed path of positive-weight edges from an agent with an empty bundle to one with a full bundle. In fact, for every set containing all agents with full bundles and none with empty bundles, strictly more weight enters the set than leaves it.
\end{claim}

\begin{proof}
Let $S$ be a maximizing partition under the size bound one. Fix a set $H$ containing all agents with full bundles and none with empty bundles. In particular $0<|H|<n$. We construct a lottery over EF1 and globally PO completions of $S$ with
\begin{equation}\label{eq:forced-cut}
 \E\Delta_{ij}\ \ge\ h(\one_{\{i\in H\}}-\one_{\{j\in H\}})\qquad(i,j\in N)
\end{equation}
for some $h>0$. The same construction works for real values, without a common lattice for originals.

\lead{Utility differences}
Put $D_{ij}=v_j(S_j)-v_i(S_j)$. Then $\Delta_{ij}=u_i-u_j+D_{ij}$. Permuting the bundles preserves the size bound. Thus no directed cycle has negative $D$-length, since rotating along it would raise welfare. Shortest distances $z_i$ from a fixed vertex satisfy $D_{ij}+z_i-z_j\ge0$ \citep{HS19}. All $z_i=o(t)$ because there are finitely many vertices and $D_{ij}=o(t)$. If $S_j$ is empty then $D_{ij}=0$ for every $i$, so $z_i\ge z_j$.

\lead{Fitting the originals}
Write $W=k\delta+\sum_i v_i(S_i)=nt+o(t)$ and $\bar z=n^{-1}\sum_i z_i$. Choose $h>0$ with $h=o(t)$ large enough that
\[
 |W-nt|+\max_i\bigl(|z_i|+|v_i(S_i)-t\sigma(S_i)|\bigr)+n\delta=o(h).
\]
For instance, if the left side is $r_t$, take $h=\sqrt{tr_t}$. Give each agent the target
\[
 b_i=\frac{W}{n}+z_i-\bar z+h\left(\one_{\{i\in H\}}-\frac{|H|}{n}\right).
\]
These targets sum to $W$. Each agent with a full bundle has slack at least $h/n-o(h)$, and every other owner has slack of order $t$. Thus $x_i=(b_i-v_i(S_i))/\delta$ are positive, sum to $k$ and tend to infinity.

\lead{Rounding and fairness}
Fix $a\in H$ and draw $U$ uniformly on $[0,1)$. Give each $i\ne a$ exactly $\fl{x_i+U}$ small goods and give the rest to $a$. Counts have means $x_i$ and errors at most $n-1$, so all are nonnegative for large $t$. Hence $\E u_i=b_i$, proving \eqref{eq:forced-cut}. Every realized utility is $t+o(t)$. If $S_j$ is nonempty, deleting any original from $A_j$ suffices for EF1 because its size is positive. Otherwise $j\notin H$. Every member of $H$ is above $j$ by at least $h-n\delta>0$. For $i\notin H$ we have $b_i\ge b_j$ since $z_i\ge z_j$. The two rounding errors both lie in $((U-1)\delta,U\delta]$, so $u_i>u_j-\delta$. This proves EF1 also against a bundle of small goods alone.

\lead{Global efficiency}
Any dominating allocation would have every utility at least $t+o(t)$ and total utility $nt+o(t)$. Thus each new utility would be $t+o(t)$. Since only finitely many subset sizes occur, all new original bundles would have size at most one for large $t$. A strict increase in total welfare would contradict maximality of $S$. All estimates are uniform over the finitely many possible partitions and sets $H$.

\lead{The cut}
Multiply \eqref{eq:forced-cut} by the weights in \eqref{eq:test} and sum. The right side is $h$ times the weight leaving $H$ minus $h$ times the weight entering $H$. The left side is strictly negative. If no agent with a full bundle were reachable from one with an empty bundle along positive-weight edges, the set of all unreachable vertices would violate this inequality.
\end{proof}

\lead{The endpoints in the five-agent instance}
The size version of Lemma~\ref{lem:five} in Appendix~\ref{app:five-max} gives the welfare maximum $R_2$ when everyone may take size one. For $n=5$ only $o$ has no originals and only agent~2 has a full bundle. Thus Claim~\ref{cl:forced-path} forces a positive-weight path from $o$ to~2 in every strict separator for sufficiently large $t$. The comparison $K=\Delta_{o2}$ in Section~\ref{sec:five-design} uses this path as a single edge.
\clearpage
\section{Further bounds on realized envy}\label{app:realized}
Section~\ref{sec:rounding} constructs one lottery and compares its outcomes by price. We first distinguish the resulting guarantees on a fixed lottery. We then quantify two features of the same rounding, the expected amount of positive envy and the probability of a large residual after deletion.
\subsection{What can replace a missing good?}\label{sec:example}
EF1 and Transfer EF1 correspond to $(C,\beta)=(1,0)$ and $(2,0)$, respectively. For a given pair, \eqref{eq:benchmark} implies the transfer comparison whenever $D_i\le d_{ij}$.

\begin{example}[Many small goods and one large good]\label{ex:rounding}
Three agents value each of $r\ge3$ small goods at one and a large good at $2r$. Give all small goods to agent~2 and toss a fair coin between agents~1 and~3 for the large good. Everyone's expected value is $r$. The lottery is ex ante EF, and every outcome is fPO since total utility is constant. This is a possible rounding of a fractional maximum Nash welfare allocation. Splitting the large good equally between agents~1 and~3 equalizes utilities at fixed total value.

Consider the empty-handed agent's comparison with agent~2. Her envy is $r$. A transfer of one small good reduces the difference by just two. Under $\mathrm{EF}_1^1$, she can instead add the large good held by the winner of the coin toss. The shortfall bound explains how much help she needs. After one deletion the remaining value is $r-1$, below her expected utility $r$. For this lottery \eqref{eq:hybrid} requires $\beta\ge1-C/r$.

The instance itself admits a better lottery. Split the small goods as evenly as possible between two bundles and put the large good alone in a third. Rotating the bundles uniformly gives ex ante EF and ex post EF1 and fPO. Proving necessity takes a different instance on which \emph{every} lottery fails.
\end{example}

\lead{Logical implications for a given lottery}
Definition~\ref{def:onegood} bounds envy under $\mathrm{EF}_1^1$ by $d_{ij}+d_i^{\rm out}$. In \eqref{eq:benchmark} the corresponding bound is $d_{ij}+D_i$. Neither $D_i$ nor $d_i^{\rm out}$ always dominates the other. In fact, the requirement in \eqref{eq:benchmark} is incomparable with each of Transfer EF1 and $\mathrm{EF}_1^1$, even under ex ante EF and ex post fPO.

To see both directions, give three agents identical unit values and rotate three bundles uniformly. With bundle sizes $(1,1,3)$, Transfer EF1 holds and hence so does $\mathrm{EF}_1^1$. Yet a one-good recipient values the largest bundle after deletion at $2>5/3=U_i$. With sizes $(0,3,3)$, the remaining value is at most $2=U_i$ for every pair. The empty-handed agent still envies a three-good bundle after one addition and one deletion. Both lotteries are ex ante EF and ex post fPO by symmetry and constant total value.


\subsection{Expected envy and the value of an outside good}
\label{sec:expected-positive-envy}

For a lottery $\mu$, write
\[
 e_{ij}(\mu)=\E_{B\sim\mu}\pos{v_i(B_j)-u_i(B)}.
\]
Taking the positive part before averaging captures envy even under ex ante EF.
The shortfall in Theorem~\ref{th:boundary} concerns one agent's own utility on a particular draw. Here we average the positive difference between two bundles across draws. Comparing two outcomes of the rounding in \citet[Theorem~7]{AFSV24} lets us subtract $e_{ij}(\mu)$ from $d_{ij}(A)+d_i^{\rm out}(A)$.

\begin{theorem}\label{th:outside-envy}
Every nonnegative additive instance admits an ex ante EF lottery $\mu$
over fPO allocations such that, for every $i\ne j$ and every $A$ in its support,
\begin{equation}\label{eq:outside-envy}
 v_i(A_j)-u_i(A)-d_{ij}(A)+e_{ij}(\mu)
 \le d_i^{\rm out}(A).
\end{equation}
Among ex ante EF lotteries over fPO allocations, the coefficient of
$e_{ij}(\mu)$ cannot be increased above one with the right-hand side fixed.
Nor can the coefficient of $d_i^{\rm out}(A)$ be decreased below one
with the left-hand side fixed. Both assertions hold even for two agents
and two goods.
\end{theorem}

\begin{proof}
Use the rounding in Section~\ref{app:prices}. Comparisons involving an inactive agent are immediate. For active $i,j$, fix $A$ and draw $B$ from the same lottery. Both bundles have expected price one. As $v_i(B_j)\le U_i p(B_j)$ and $u_i(B)=U_i p(B_i)$,
\[
 \frac{e_{ij}(\mu)}{U_i}
 \le \E\pos{p(B_j)-p(B_i)}
 = \E\pos{p(B_i)-p(B_j)}
 \le \overline p_i-\underline p_j .
\]
The equality is the balance of positive and negative parts of a mean-zero random variable. For the fixed draw $A$, \eqref{eq:dag} bounds $U_i(\overline p_i-\underline p_j)$ by $u_i(A)+d_i^{\rm out}(A)-v_i(A_j)+d_{ij}(A)$. This proves \eqref{eq:outside-envy}.

For sharpness, parameterize the two-good example of
\citet[Theorem~5]{AFSV24}. Agents 1 and 2 value the goods at $(1,a)$
and $(1,b)$, respectively, where $b=1+\varepsilon$ and
$a=b+\varepsilon^2$ for $\varepsilon>0$.
In any ex ante EF lottery over fPO allocations, let $q$ be the probability
that agent 2 receives the second good. Her expected utility is at least
$(1+b)/2$ and at most $1+bq$, so $q\ge(b-1)/(2b)>0$.
Whenever she receives the second good, she must receive both. Otherwise
agent 1 could trade the first good for a $1/b$ share of the second,
improving her utility while leaving agent 2 indifferent.

In that outcome the residual envy of agent 1 after one deletion is one,
$d_1^{\rm out}=a$, and $e_{12}(\mu)\ge q(1+a)$.
If the coefficient of $e_{12}$ were $\lambda\ge0$ and that of
$d_1^{\rm out}$ remained one, we would need
\[
 \lambda\le\frac{2b(a-1)}{(b-1)(1+a)}
 \longrightarrow 1\qquad(\varepsilon\downarrow0).
\]
Likewise, with $\lambda=1$ the coefficient on the right must be at least
$1/a$, which tends to one.
\end{proof}

Even omitting $e_{12}$, the same outcome forces the outside-good coefficient to be at least $1/a$ under fPO. The lower bound uses a fractional trade. With integral PO alone, the same
instance admits the uniform lottery over the two ways of giving each agent
one good. Both allocations are PO and EF1, and the lottery is ex ante EF.
Thus the argument leaves open whether a universal coefficient below one
on $d_i^{\rm out}$ suffices under integral PO when the term $e_{ij}$ is omitted.
\subsection{Residual envy after one deletion}\label{sec:tails}
Here is a quantitative counterpart to Example~\ref{ex:twogood}. For $n\ge2$ write
\[
 R_i(A)=\frac{\max_{j\ne i}\pos{v_i(A_j)-u_i(A)-d_{ij}(A)}}{d_i^{\rm out}(A)},
\]
with zero ratio when the denominator vanishes. The maximum over rivals is taken before expectation.

\begin{proposition}\label{prop:tails}
The market rounding used to prove Theorem~\ref{th:outside-envy} satisfies, for every $i$ and every nondecreasing $\phi\colon[0,\infty)\to[0,\infty)$ with $\phi(0)=0$,
\begin{equation}\label{eq:tail-bound}
 \E\phi(R_i)\le\sup_{0\le s<1}(1-s)\phi(s).
\end{equation}
In particular $\Pr(R_i>b)\le1-b$ for $0\le b\le1$, and $\E R_i\le1/4$. The bound in \eqref{eq:tail-bound} is sharp over all populations under ex ante EF and ex post fPO. Even for each fixed $n\ge2$, no constant below one bounds $R_i$ in every outcome under these requirements.
\end{proposition}
\begin{proof}
Write $Z=\max_{B\in\operatorname{supp}\mu}u_i(B)-u_i(A)$ and $\bar Z=\E Z$. Claim~\ref{cl:price} applied to a maximizing draw and $A$ gives $Z\le d_i^{\rm out}(A)$ for an active agent, and this is immediate for an inactive one. By \eqref{eq:sandwich} the numerator of $R_i$ is at most $[Z-\bar Z]_+$. If $\bar Z=0$ the claim follows. Otherwise only $Z>\bar Z$ contributes, and there $R_i\le s=1-\bar Z/Z$. Thus $\phi(R_i)$ is bounded by $Z/\bar Z$ times the right side of \eqref{eq:tail-bound}. Take expectations and specialize to an indicator and the identity.

Fix $s\in(0,1)$ and choose $1<b<a<1/s$. One good is worth $a$ to agent 1 and $b$ to everyone else. The remaining goods have common value $\eta$ each and total value $n-1$, with $\eta$ small enough that $(1-\eta)/a>s$. Let $P$ be the probability that agent 1 misses the large good, and $Y$ her expected value from small goods. Summing the other agents' EF comparisons against her gives
\[
 (n-1)\big[b(1-P)+Y\big]\le bP+n-1-Y,
 \qquad P\ge\frac{n-1}{n}(1-1/b).
\]
Whenever she misses the large good, fPO leaves her empty-handed. Otherwise she could trade one small good for a fraction $\eta/b$ of the large one. Some rival then holds small goods worth at least one, so $R_1\ge(1-\eta)/a>s$. This proves the fixed-$n$ claim. Taking $a,b$ up to $1/s$ and $n$ to infinity gives the lower bound $(1-s)\phi(s)$ for the worst case. Take the supremum over $s$.
\end{proof}
The upper bounds apply under integral PO as well. The fractional exchange used for sharpness is unavailable there.
\clearpage
\section{Further guarantees for three agents}\label{app:floor}
First we strengthen the floors of Section~\ref{sec:higher} and isolate the two allocations available from a single arrow. We then ask how the guarantee changes when the same two agents must always receive full MMS.

\subsection{The role of each agent's threshold}\label{sec:extended-floor}
The floor $L_h$ in Lemma~\ref{lem:reserves} is a convenient explicit choice. The best level up to $H_h$ certified by two disjoint bundles can be larger. For this subsection set
\[
 b_h(G)=\min_{P\sqcup Q=M\setminus G}\max\{v_h(P),v_h(Q)\},\qquad
 q_h=\min\left\{H_h,\ \max_{G_1\cap G_2=\varnothing}
 \min_{s=1,2}\min\{v_h(G_s),b_h(G_s)\}\right\}.
\]
The sets in the maximum are subsets of $M$. By Lemma~\ref{lem:reserves}, $L_h\le q_h\le H_h$. All extrema are over finite nonempty families. In particular $q_h$ is a bundle value and depends continuously on the singleton values. A maximizing pair satisfies \eqref{eq:reserve} at $q_h$. Thus Lemma~\ref{lem:screen} proves Proposition~\ref{prop:low} with $q_h$ in place of $L_h$.

We need a consequence of a single arrow that imposes a floor only on its source.

\begin{claim}[Two orders from a single arrow]\label{cl:arrow-orders}
Let $0\le t_i\le H_i$. Suppose an arrow from $i$ at an allocation with $u_i\ge t_i$ has every improving part worth less than $H_b$ to $b$ and less than $H_c$ to $c$, the other two agents. There are eligible allocations attaining, respectively, $(t_i,q_b,H_c)$ and $(t_i,H_b,q_c)$ in order $i,b,c$. If $t_i<H_i$, both can give $i$ strictly more than $t_i$.
\end{claim}
\begin{proof}
Among all arrows with this source, source value at least $t_i$ and every improving part below both other minimax shares, maximize the source value $x$. The given arrow makes this set nonempty. No floor on the other agents is imposed in this maximization. The untouched bundle reaches both of their $H$ levels, since neither side of an improving split does.

Apply Lemma~\ref{lem:screen} to this maximizing arrow with the protected levels $q_b,q_c$ in turn. This makes both displayed vectors feasible with the first coordinate strictly above $x$. Let $x^+$ be the least attainable $i$-utility strictly above $x$, and set $s_i=\min\{H_i,x^+\}\ge t_i$. This inequality is strict if $t_i<H_i$. Suppose the vector $(s_i,q_b,H_c)$ lacks an eligible allocation. The new maximizing source given by Lemma~\ref{lem:three-frontier} cannot be $i$, since its maximum is at least $x^+$ and its arrow belongs to the family defining $x$.

If the new source is $h\ne i$, let $r$ be the remaining agent. Orient the old arrow toward $h$ and the new one toward $i$, assigning each untouched bundle to $r$. Agent $r$ reaches $H_r$ in each. Crossing strictly improves both sources above their respective starting levels. In particular $i$ obtains at least $x^+$, and $h$ strictly improves her new conditional maximum while all floors hold, a contradiction. The other order is identical.
\end{proof}

\begin{proposition}[Two outcomes for feasible targets]\label{prop:two-floor}
If $0\le t\le H$ is feasible but no eligible allocation meets it, there is a permutation $i,b,c$ with $t_b>q_b$ and $t_c>q_c$. Two eligible allocations respectively meet the floors
\[
 (t_i,q_b,H_c),\qquad (t_i,H_b,q_c)
\]
in that order of agents. If $t_i<H_i$, both can give $i$ strictly more than $t_i$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:three-frontier} gives a maximizing source $i$. If either of the other floors were at most the corresponding $q$, Lemma~\ref{lem:screen} would contradict maximality.

The arrow supplied by Lemma~\ref{lem:three-frontier}(iii) meets the hypotheses of Claim~\ref{cl:arrow-orders}, since $t_b\le H_b$ and $t_c\le H_c$. Apply the claim in the two orders.
\end{proof}

For feasible $0\le t\le H$, set $\alpha_h=[t_h-q_h]_+/(H_h-q_h)$, with $0/0=0$. If $\alpha_b+\alpha_c\le1$ for every pair, at most two eligible outcomes suffice to attain $t$ in expectation. If no single outcome suffices, give the second outcome of Proposition~\ref{prop:two-floor} any probability in $[\alpha_b,1-\alpha_c]$. In particular, feasible floors $t\le\tau$ can be met in expectation with equal probabilities since $q_h+H_h\ge2\tau_h$.

\begin{corollary}[When deterministic proportionality is feasible]\label{cor:prop-mms}
If a proportional allocation exists for three agents, ex ante PROP is attainable with at most two outcomes, each EF1, globally PO and giving everyone full MMS.
\end{corollary}
\begin{proof}
Apply the preceding result to $t=T\le\tau$. A single eligible realization of $T$ suffices if one exists. Otherwise the two allocations give each agent at least her MMS since $q_h\ge L_h\ge\mu_h$, and the uniform lottery meets $T$ in expectation.
\end{proof}
\subsection{When the same two agents must always get full MMS}\label{app:fixedpair}
In Lemma~\ref{lem:conditional} the designated agent receives full MMS and the second full share may go to a different agent in the other outcome. If the same two agents must receive full MMS in every outcome and meet their respective $\tau$ targets in expectation, the third agent's best uniform fraction falls to $6/7$.

\begin{lemma}[Three prescribed roles]\label{lem:roles}
For any ordering $a,b,c$, an eligible allocation attains
$(9\mu_a/10,\mu_b,H_c)$.
\end{lemma}
\begin{proof}
Take a maximin partition for $b$. Agents $a,c$ each have a qualifying part. If distinct qualifying parts are available, assign them and give $b$ the remainder. Otherwise the other two parts are each below $9\mu_a/10$ for $a$ and below $H_c$ for $c$. By Lemma~\ref{lem:repart} give one of these parts to $b$ so that the complement splits into two qualifying parts for $a$. One must reach $H_c$ for $c$ by the definition of $H_c$. This proves feasibility. Proposition~\ref{prop:low} now gives eligibility.
\end{proof}

\begin{theorem}[Fixed full-share recipients]\label{th:six-seven}
For any prescribed $a,b,c$, at most two eligible outcomes suffice for
\[
 u_a\ge r=\tfrac67\mu_a,\qquad u_b\ge\mu_b,\qquad u_c\ge\mu_c
 \quad\text{in every outcome},\qquad
 \E u_b\ge\tau_b,\quad \E u_c\ge\tau_c .
\]
For every $\gamma>6/7$, there is an instance in which no lottery satisfies $u_a\ge\gamma\mu_a$, $u_b\ge\mu_b$ and $u_c\ge\mu_c$ in every outcome together with $\E u_b\ge T_b$ and $\E u_c\ge T_c$. This impossibility holds without EF1, PO or any restriction on support size.
\end{theorem}
\begin{proof}
Restrict $\F$ to allocations meeting the three ex post floors. This finite family is nonempty by Lemma~\ref{lem:roles}. By Claim~\ref{cl:support} in two dimensions it suffices, for each nonnegative weighting of $b,c$, to reach the weighted sum of their two targets in some member of the family. The claim also gives the support bound.

Claim~\ref{cl:arrow-orders} applies with $t_a=r\le\mu_a$. Its two orders meet our expectations since $q_h+H_h\ge2\tau_h$ for $h=b,c$. Thus we may assume that at every arrow from $a$ with $u_a\ge r$, some improving part meets at least one of the two $\tau$ targets. Otherwise the two outcomes in the claim suffice.

Take positive weights and absorb them into the valuations and shares of $b,c$. In these units we seek $u_b+u_c\ge\tau_b+\tau_c$. Assume the two deficits $\tau_b-u_b,\tau_c-u_c$ never coincide at a positive value at the same allocation. This excludes only finitely many proper lines in weight space. Continuity of the maximum of finitely many linear functions over the fixed family will extend the result to all nonnegative weights.

Put
\[
 d=\max\left\{0,\min_{X:\,u_a(X)\ge r}
 \max\{\tau_b-u_b(X),\tau_c-u_c(X)\}\right\}.
\]
If $d=0$, the feasible vector $(r,\tau_b,\tau_c)$ has an eligible realization by the feasible case of Section~\ref{sec:pair-proof}. Indeed, a maximizing source $a$ contradicts the preceding reduction for her arrows, and any other source can improve by Lemma~\ref{lem:screen} with an MMS partition for $a$.

\lead{When the conditional targets are infeasible}
Let $d>0$. Lemma~\ref{lem:roles} in both orders gives
\[
 \mu_b\le B=\tau_b-d<H_b,\qquad
 \mu_c\le C=\tau_c-d<H_c .
\]
A bundle \emph{qualifies} for $a,b,c$ at levels $\ge r,>B,>C$, respectively. No allocation gives all three qualifying bundles. Exactly one of the two deficits binds at a minimizer, so after relabeling we have an allocation
\[
 (L,F,Y)\quad\text{with}\quad v_a(L)\ge r,\quad v_b(F)=B,\quad v_c(Y)>C .
\]
We will keep $F$ with $b$ and raise $c$'s utility to $Z=\tau_c+d$. This pays for $b$'s entire deficit.

\lead{The two thresholds}
Call a bundle high if it is worth at least $\tau_h+d$ to both $h=b,c$, each in her own units. If two parts of a three-way partition fail to qualify for $h$, the third is worth at least $\tau_h+d$ to her. Indeed, the largest part qualifies by $H_h\ge\tau_h$, and the smallest is worth at most $\mu_h$, so the third part is worth at least $V_h-\mu_h-(\tau_h-d)$. We use two consequences.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $P$ qualifies for $a$ alone, then in every cut of $M\setminus P$, the same unique side qualifies for $b$ and $c$, and it is high. Distinct choices would give all three qualifying bundles.
\item If $U$ qualifies for $c$ and its complement splits into two parts qualifying for $a$, then $v_c(U)\ge Z$. Neither part can qualify for $b$, or $c$ could take $U$. Hence $U$ qualifies for $b$ as well. Now neither part can qualify for $c$.
\end{enumerate}

We first show $v_c(F)\le C$. Otherwise $v_b(Y)\le B$ by swapping $F,Y$, so $L$ qualifies for $b$. Neither $F$ nor $Y$ can then qualify for $a$, since $c$ could take the other. Lemma~\ref{lem:repart} lets us give one of $F,Y$ to $c$ and split its complement into two parts qualifying for $a$. One qualifies for $b$ by the minimax bound, a contradiction.

\lead{Feasibility of $(r,B,Z)$}
If $F$ qualifies for $a$, (i) gives $v_c(Y)\ge Z$. Otherwise $\mu_a>0$. Suppose no division of $M\setminus F$ gives $a,c$ at least $r,Z$. Every subset of $M\setminus F$ qualifying for $a$ must qualify for $c$ as well, since otherwise it and $F$ leave value at least $Z$ for $c$.

Take the three columns $P_1,P_2,P_3$ of an MMS partition of $a$. Two qualify for $a$ alone, since the same unique column must qualify for $b$ and $c$. In any split of $M\setminus F$ into two parts qualifying for $a$, \emph{each part must meet both of these columns}. Indeed, it qualifies for $c$, so missing one such column would make it high by (i), leaving the other part for $a$.

Scale $a$'s values within each column proportionally to weight seven and denote the weights by $w$. Then $w(F)<6$, and weight six suffices for $a$. Write $F_i=F\cap P_i$, $R_i=P_i\setminus F$. Every $w(F_i)>1$, since otherwise $R_i$ weighs at least six and the other two remainders together weigh more than eight, giving the forbidden split. Thus
\[
 \ell_i=w(F_i)-1>0,\qquad \sum_i\ell_i<3,\qquad w(R_i)=6-\ell_i .
\]

For any $i$, order the other two indices $j,k$ so that $\ell_j\le\ell_k$. We cannot split $R_i$ into parts of weights at least $\ell_j,\ell_k$, respectively. Adding them to $R_j,R_k$ would bring both sides up to six, and one side would miss one of the two specified columns. Since $w(R_i)>3+\ell_j+\ell_k$, some good $g_i\in R_i$ weighs more than three. Otherwise accumulating goods up to the first crossing of $\ell_j$ would leave more than $\ell_k$. The goods left after removing $g_i$ weigh
\[
 s_i<\min\{\ell_j,\ell_k\},
\]
since $g_i$ alone covers the larger requirement.

One of $L,Y$, say $J$, contains two of the three goods $g_i$, so it qualifies for $a$. Moreover, $F\cup J$ splits into two parts qualifying for $a$. Start each of the two goods with its own $F_i$, giving weight $7-s_i$. At most one $s_i$ exceeds one, since two such indices would force all three $\ell_i>1$. The unused $F$-piece has weight larger than either $s_i$ and covers any deficit. Distribute remaining goods arbitrarily. The other bundle in $\{L,Y\}$ qualifies for $c$ and hence reaches $Z$ by (ii), a contradiction.

\lead{Eligibility}
We apply the argument of Claim~\ref{cl:high-part} with the strict thresholds $B,C$. At any arrow in an allocation meeting $(r,B,Z)$, choose an improving part $W$ avoiding one of the two columns qualifying for $a$ alone, by Lemma~\ref{lem:avoid}. If $W$ qualifies for $b$ or $c$, it is high by (i). This covers every source other than $a$. Otherwise $W$ qualifies for $a$ alone. Cut its complement into its partner and the untouched bundle. By (i) one is high. If the untouched bundle were high, use the improving part meeting a $\tau$ target from our initial assumption. Giving this part to an agent whose target it meets, its partner to $a$ and the untouched bundle to the remaining agent would make all three qualify. Hence the partner of $W$ is high.

Giving a high improving part to target $c$ repairs every arrow toward her. Only her floor can exceed $H$. Lemma~\ref{lem:three-frontier} now gives an eligible realization, since a high improving part contradicts (iii) of that lemma. Finally $B+Z=\tau_b+\tau_c$, proving the weighted inequality. The ex post family is fixed under positive row scaling. Its maximum weighted surplus is continuous as a finite maximum of linear functions, so the inequality extends from the dense set of positive weights used above to all nonnegative weights, including zero coordinates. Claim~\ref{cl:support} now yields the common lottery with support at most two.

\lead{Sharpness}
Fix $\gamma>6/7$. We retain the full MMS guarantees for $b,c$ in every outcome and weaken their expected guarantees to proportionality. Take $0<\eps<1/10$ and give the three agents values $v_a,w,w$ on eight goods, where
\[
 \begin{aligned}
 v_a&=(5,4,4,1,1,2,2,2),\\
 w&=(10+2\eps,6+2\eps,6+2\eps,1+\eps,1+\eps,4,4,4).
 \end{aligned}
\]
Agent $a$ has MMS seven by $5+2,4+1+2,4+1+2$ and the total value of $21$. Agents $b,c$ each have MMS at least twelve by grouping the first good with the two smallest, the two goods worth $6+2\eps$ together, and the three fours together.

Suppose such a lottery exists. Since $b,c$ have the same valuation $w$ and each receives at least $w(M)/3$ in expectation, $\E w(X_a)\le w(M)/3$. Fix a support point with $w(X_a)\le w(M)/3=12+8\eps/3$. At this same point $v_a(X_a)\ge 7\gamma>6$, so $a$ must receive at least seven in integer value.

Under this budget $X_a$ must consist of one good worth $6+2\eps$, one worth $1+\eps$ and one four under $w$. Indeed, including the first good leaves room for at most one small good. Two middle goods already cost $12+4\eps$. With neither the first nor a middle good, reaching seven requires all three fours and a small good. With one middle good the additional three units of $a$-value require a four and a small good or two fours, and only the first option fits.

The remaining values are $10+2\eps,6+2\eps,1+\eps,4,4$. Both $b$ and $c$ must receive at least twelve in this outcome by their full MMS guarantees. The recipient of $10+2\eps$ cannot reach twelve with just the small good. Adding a four or more leaves at most $11+3\eps<12$ for the other agent, a contradiction.
\end{proof}
\par\medskip

\section{A reduction for ex ante proportionality}
\label{sec:prop-components}

The proportionality question of \citet[Section~6]{AFSV24} has a useful
decomposition. Write $S_i=\{g\in M:v_i(g)>0\}$ and form a graph on $N$
by joining $i$ and $j$ whenever $|S_i\cap S_j|\ge2$.
For a component $C$, write $S_C=\bigcup_{i\in C} S_i$. A good may be valued in several components. Our order will assign that good to only one component, with a probability proportional to the component's population among the interested components. The same order will certify global PO.

\begin{lemma}\label{lem:prop-components}
Suppose that for each component $C$ and every subset $W\subseteq S_C$,
the instance restricted to $C$ and $W$ admits an ex ante proportional
lottery over EF1 and PO allocations. Then the original instance admits
such a lottery.
\end{lemma}

\begin{proof}
Set aside goods valued by nobody and distribute them arbitrarily at the end.
Order the agents uniformly at random, and order the components by the first
appearance of any of their members. Give each good to the first component
with a member who values it positively. Within each component $C$, apply
the hypothesized lottery to the resulting set $W_C$.

For $g\in S_i$ and $i\in C$, the earliest agent among the members of
components interested in $g$ is uniformly distributed over their union.
Thus $\Pr(g\in W_C)=|C|/\sum_{C':g\in S_{C'}} |C'|\ge |C|/n$.
Conditional proportionality gives
\[
 \E u_i(A)\ge \frac{\E v_i(W_C)}{|C|}\ge\frac{v_i(M)}n.
\]
Local PO implies that each good is assigned to an agent who values it
positively. For agents in different components, at most one good in the
other agent's bundle has positive value to the observer. This gives EF1
across components, and local EF1 handles all other pairs.

For global PO, consider any reassignment that weakly improves every agent.
Members of the first component value no goods assigned to later components.
If a good leaves the first component, return every such good to a member
who values it positively. This produces a local Pareto improvement, since
the members had already weakly improved and at least one now gains strictly.
Thus no good leaves the first component, and local PO prevents a strict
utility gain there. Proceeding in order gives the same conclusion for
every component. Hence there is no global Pareto improvement.
\end{proof}

\begin{corollary}\label{cor:prop-components-three}
If each component has at most three agents, there exists an ex ante
proportional lottery over EF1 and PO allocations.
\end{corollary}

\begin{proof}
Singleton components are immediate. For two agents,
\citet[Theorem~4]{Aziz26} gives ex ante EF and ex post EFX and PO
on every subset of the goods. Ex ante EF implies proportionality in expectation, and EFX implies EF1. For three agents use Theorem~\ref{th:three-prop} on each subset. These results imply the hypotheses of
Lemma~\ref{lem:prop-components}.
\end{proof}

In particular, a counterexample minimizing the sum of the numbers of agents
and goods must have a connected graph. Otherwise every component subproblem
has fewer agents and at most as many goods, so the lemma applies.
\subsection{Support and a second decomposition}
Combining many local lotteries can create a large support. The following observation bounds its size using only the number of expected inequalities.
\begin{proposition}\label{prop:support-n}
Whenever ex ante PROP is feasible over any nonempty finite family of allocations for $n$ agents, it is feasible over at most $n$ of them.
\end{proposition}
\begin{proof}
Apply Claim~\ref{cl:support} to the $n$ utilities of the given lottery. It only changes probabilities on the original family. One commonly valued good requires all $n$ winners. Appendix~\ref{app:fpo} gives examples with arbitrarily small goods.
\end{proof}

The preceding construction separates groups of agents first. One can also start with two groups of goods when only one agent values goods on both sides.

\begin{lemma}[Splitting goods at one shared agent]\label{lem:split-goods}
Suppose $M=M_1\sqcup M_2$ and $N_s$ is the set of agents valuing some good of $M_s$ positively. If $|N_1\cap N_2|\le1$ and each nonempty side admits an ex ante PROP lottery over its own EF1 and PO allocations, then the combined instance admits such a lottery.
\end{lemma}
\begin{proof}
Ignore goods valued by nobody. Couple the two local lotteries arbitrarily and unite each agent's bundles. Each local denominator is at most $n$, so the expected lower bounds add to at least the global share. Two distinct agents occur together on at most one side. Only there can the observer value the other agent's goods positively. Thus local EF1 suffices.

In any global Pareto improvement reassign each good held by a zero valuer to a positive valuer, retaining every strict gain. If the two sides are disjoint, local PO suffices. Otherwise let $x$ be the shared agent. On each side everyone else has weakly improved. By local PO agent $x$ cannot strictly gain on either side, and must lose on any side where somebody else strictly gains. This contradicts a global improvement.
\end{proof}

\begin{corollary}\label{cor:minimal}
In a counterexample to ex ante PROP over $\F$ minimizing $n+|M|$, each good has at least two positive valuers. The graph of Lemma~\ref{lem:prop-components} is connected, and the bipartite graph of positive agent--good incidences has no cut vertex.
\end{corollary}
\begin{proof}
A worthless good or a zero agent can be removed and restored. A privately valued good can be removed and returned to its sole positive valuer. This preserves EF1 and the expected lower bounds. In a proposed improvement such a good may always be returned to its owner before deleting it from the comparison. The connectedness claim follows from Lemma~\ref{lem:prop-components}. A cut agent would split the goods into two smaller subinstances sharing at most that agent, contrary to Lemma~\ref{lem:split-goods}. Deleting a cut good would separate nonempty groups of agents sharing at most that good across groups, contrary to connectedness of the agent graph.
\end{proof}
\clearpage
\section{Two sharp costs of fractional efficiency}\label{app:fpo}
The difference between PO and fPO persists when agents rank \emph{all bundles} in precisely the same way. Here every outcome remains integral. Only the set of possible Pareto improvements changes. The qualitative obstruction for ex ante PROP under ex post EF1 and fPO is due to \citet[Theorem~5]{AFSV24}.

\begin{theorem}\label{th:fpo-gap}
Fix $n\ge2$ and put $M_i^{\max}=\max_{g\in M}v_i(g)$, with the empty maximum equal to zero.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The least $c$ for which every instance admits a lottery over EF1 and fPO allocations satisfying
$\E u_i\ge T_i-cM_i^{\max}$ for every $i$ is $(n-1)/n$.
\item On instances $I$ where all agents have a common weak order on bundles, let $\theta(I)$ be the least probability of a non-fPO outcome among ex ante PROP lotteries over $\F$. Then $\sup_I\theta(I)=(n-1)/n$.
\end{enumerate}
Both lower bounds hold with strictly positive values, a common strict order on all bundles, arbitrarily small $M_i^{\max}/v_i(M)$, and each agent's largest and smallest singleton values arbitrarily close in ratio. Some such instances require at least $n$ outcomes for ex ante PROP over $\F$.
\end{theorem}

\begin{proof}
\lead{Upper bounds}
For rational valuations, \citet[Theorem~1]{DIMMSV26} provide an EF1 and fPO allocation. We first extend this existence statement to real valuations. Fix a nonnegative profile $v$ and consider nearby nonnegative profiles that keep every zero entry of $v$ equal to zero. For a fixed allocation $A$, failure of EF1 persists in a neighborhood of $v$, since every pairwise comparison involves only finitely many possible deletions.

Failure of fPO also persists under these perturbations. Indeed, suppose $A$ is not fPO at $v$. Among the fractional Pareto improvements on $A$, choose $x$ maximizing the number of agents who gain strictly, and let $R$ be their set. If $g\in A_i$ for $i\notin R$ and $x_{jg}>0$ for some $j\in R$, then $v_i(g)=0$. Otherwise, returning a sufficiently small positive fraction of $g$ from $j$ to $i$ would make $i$ strictly better off while keeping every agent in $R$ strictly better off.

Keep the fractions assigned by $x$ to agents in $R$ and return the rest of each good to its owner under $A$. Every agent outside $R$ retains every original good of positive value. This remains true after perturbation because zero entries are preserved. Every agent in $R$ gains strictly from her retained fractions alone at $v$, and these finitely many strict gains persist in a neighborhood of $v$.

If no allocation were both EF1 and fPO at $v$, intersecting the resulting neighborhoods over the finitely many allocations would give a neighborhood in which every admissible perturbation still has no such allocation. Approximating each positive entry by a positive rational gives a contradiction to the cited theorem.

Take such an EF1 and fPO allocation. Summing the EF1 inequalities of agent $i$ gives $nu_i\ge v_i(M)-(n-1)M_i^{\max}$. For part (ii), fix one agent's valuation as a common representative. Every complete allocation is integrally PO, since a strict Pareto improvement would raise the sum measured by this one additive valuation. Each ordered pair of the original bundles satisfies the one-deletion comparison under the common order. Hence EF1 survives every permutation of these bundles. Mix the $n$ cyclic permutations uniformly, including the original allocation. The lottery is ex ante EF and places probability at least $1/n$ on an fPO allocation.

\lead{A profile with a unique EF1 and fPO allocation}
Fix an integer $s\ge2$ and a nonempty proper subset $J\subset N$. Partition the goods into groups $G_i$ of size $s+1$ for $i\in J$ and size $s$ otherwise. A good in a larger group has base price $1-\eps$ and any other good has base price one, with $0<\eps<1/(s+1)$. Perturb each base price by less than $\eps^2$ to obtain $p_g$ such that all distinct bundles have distinct total prices. This avoids finitely many proper hyperplanes. Take $1-\eps^2<r<1$ sufficiently close to one and set
\[
 v_i(g)=p_g\ \text{if }g\in G_i,\qquad
 v_i(g)=rp_g\ \text{otherwise}.
\]
By finiteness every agent strictly ranks bundles by total price. All estimates below are for fixed $n,s$ and sufficiently small $\eps$.

The allocation $X_i=G_i$ maximizes total welfare even against fractional allocations. It is EFX. Each whole group has price at least $s-O(\eps^2)$, whereas after any deletion its price is at most $\max\{s-1,s(1-\eps)\}+O(\eps^2)$.

In any fPO allocation suppose $i$ holds a good $g\in G_j$, $i\ne j$. Agent $j$ cannot hold a good $g'\notin G_j$. Otherwise send from $i$ to $j$ a fraction of $g$ of price $d$ and back a fraction of $g'$ of price $d'$ with $d<d'<d/r$, choosing both small enough. The gains are at least $r(d'-d)>0$ for $i$ and $d-rd'>0$ for $j$. Thus anyone who loses an own-group good receives no outside good. In particular $i$ retains all of $G_i$.

Agent $j$ now has value at most $s(1-\eps)+O(\eps^2)$, by considering separately groups of size $s$ and $s+1$. Agent $i$ holds at least $G_i\cup\{g\}$. Even after one deletion this is worth at least $s-\eps-O(\eps^2)$ to $j$. The difference is at least $(s-1)\eps-O(\eps^2)>0$. Hence EF1 fails, proving uniqueness of $X$ among EF1 and fPO allocations.

\lead{The shortfall in part (i)}
Take $|J|=n-1$. The unique $i\notin J$ receives $s+O(\eps^2)$ under $X$ and $M_i^{\max}\to1$, whereas
\[
 T_i=s+\frac{n-1}{n}\big(1-(s+1)\eps\big)+O(\eps^2).
\]
No lottery over the singleton family can reduce this loss.

\lead{The probability in part (ii)}
Take $|J|=1$. Now $T_i\to s+1/n$ for every agent. Every EF1 allocation gives exactly one agent $s+1$ goods and all others $s$. Otherwise someone holds at most $s-1$ while someone else holds at least $s+1$, contradicting EF1 for sufficiently small $\eps$. If $P_i$ denotes the probability that $i$ receives the extra good, proportionality implies
\[
 (s+P_i)(1+\eps^2)\ge T_i,\qquad P_i\ge 1/n-o(1).
\]
Each agent must receive the extra good somewhere, so at least $n$ outcomes are necessary. The events for agents outside $J$ are disjoint and each requires a non-fPO allocation by uniqueness. Their total probability is at least $(n-1)/n-o(1)$. The cyclic lottery from the upper bound even satisfies ex post EFX here. Taking $s$ large before taking $\eps$ small yields the claimed size and ratio restrictions.
\end{proof}
\clearpage
\section{Further comparisons and related results}\label{app:landscape}
This appendix gives the definitions and references for Table~\ref{tab:landscape}.

\begin{definition}[Other comparisons in Table~\ref{tab:landscape}]
EFX requires the EF1 inequality for every pair $i\ne j$ and every $g\in A_j$ with $v_i(g)>0$. Under epistemic EFX (EEFX), each agent can repartition the other goods so that her own bundle satisfies all her EFX comparisons. Ex ante SD-EF requires $\sum_{g:v_i(g)\ge z}x_{ig}\ge\sum_{g:v_i(g)\ge z}x_{jg}$ for every $i,j$ and value threshold $z$. Ex ante group fairness rules out any nonempty $S,T\subseteq N$ for which the fractional bundles of $T$ can be redistributed among $S$ as $(y_i)_{i\in S}$ with $|S|v_i(y_i)\ge |T|v_i(x_i)$ for every $i\in S$ and a strict inequality for some $i$ \citep[Definition~10]{AFSV24}.
\end{definition}

\lead{Transfers and outside goods}
\citet{AGM23} and \citet{HSV24} study transfer EF1 under unequal entitlements. In the equal case, \citet[Theorem~2]{HSV24} achieve ex ante SD-EF and ex post transfer EF1 without imposing PO. Their Proposition~7 rules out the stronger ex ante group fairness condition even without an ex post efficiency test. Our negative result retains ordinary ex ante EF and requires PO of each realization. In the positive result of \citet[Theorems~7--8]{AFSV24}, the good added to the observer's bundle under $\mathrm{EF}_1^1$ may come from a third agent. Transfer EF1 requires the same good to be removed from the other bundle and added to the observer's. This difference matters when the other bundle consists of many small goods.

\lead{Utility guarantees}
\citet[Theorem~9]{BCKM13} bound the variation in an agent's utility across outcomes of a randomized implementation. \citet[Lemma~3]{AFSV24} bound the loss relative to her expectation by the value of a good she could have received. Their proof of Theorem~7 uses that expectation as an intermediate comparison in establishing $\mathrm{EF}_1^1$. We ask how much of the loss has to be allowed \emph{even if we can choose any lottery}. Theorem~\ref{th:boundary} gives the exact coefficients.

\lead{Restricted domains}
For common bivalued utilities \citet{Bu24} achieve ex ante EF with ex post EFX and fPO. Our ratio bound restricts disagreement about each single good while allowing values to differ widely across goods. For lexicographic valuations, \citet{Kavitha25} obtain approximate ex ante EF with EFX and PO, and \citet[Theorem~4.4]{PV26} obtain exact ex ante EF with both properties for three agents. \citet[Theorem~4.3]{ALMS26} obtain ex ante EF with EF1 and PO for strictly increasing transformations of matroid ranks.

\lead{Other valuation domains}
Without an efficiency requirement, \citet[Theorem~1]{FMNP24} obtain ex ante $1/2$-EF together with ex post EF1 and $1/2$-EFX for subadditive valuations. For additive mixtures of goods and chores, \citet[Theorem~1.1]{ABLMSTW26} achieve ex ante EF and ex post EF1. Allowing removal of an item from either bundle in a comparison, deterministic EF1 is possible even for three agents with arbitrary set valuations \citep{AMS26,EF1Arbitrary26}. Adding efficiency poses a separate difficulty. For two agents with submodular valuations, EF1 can conflict with PO \citep{CN26} and even with weak PO \citep{MS26}.

\lead{Proportionality and incentives}
\citet[Corollary~9]{BEF22} achieve ex ante PROP and ex post PO with at least half the truncated proportional share in each outcome. \citet[Theorem~1.1]{MTW26} obtain ex ante EF and one sixth of that share with truthfulness in expectation. Neither share condition requires EF1. For three agents, the lottery of \citet[Theorem~1.1]{BF26} uses at most six allocations. Each agent gets her MMS or satisfies EFX in the realized allocation, and every agent satisfies EEFX.
\end{document}